\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\PP}{\mathbb P}\newcommand{\CH}{\mathrm{CH}}
\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}
\newcommand{\figlegend}{\par\smallskip{\footnotesize Thin borders indicate internal steps, dashed borders external inputs, double borders hypotheses and shaded boxes main results. Arrows run from premises to conclusions.\par}}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{17 December 2026}

\hypersetup{pdftitle={Hodge groups and Yukawa values for mirror quintics},pdfauthor={Santiago Pineda Montoya}}
\title[Hodge groups and Yukawa values]{Hodge groups and Yukawa values\\for mirror quintics}
\begin{document}
\begin{abstract}
For each fixed finite set of distinct rational translates of a large
positive integer, at most one mirror quintic can have exceptional
Hodge group. For $r$ translates and rational polynomial relations
among six values per translate, including the Yukawa coupling and
its first derivative, the total degree is bounded below by a positive
multiple of $(\log n/\log\log n)^{1/(6r)}$. We also treat certain
polynomial sequences. For distinct rational functions with
positive leading terms and poles at infinity we bound the number of
exceptional indices by two, allowing shared conifold loci.
For distinct smooth nonzero rational parameters, assuming full
joint dyadic monodromy and the period orbit implication for the
mirrors and Tate line, we compute the field of all derivatives of the fundamental period
and the Yukawa coupling. Its transcendence degree over the field of
algebraic numbers and the Tate period is six per parameter. The proof
uses a rational lift under local monodromy to recover the relevant
logarithmic minors. With the orbit implication also assumed for finite direct sums
with the cohomology of specified affine surfaces, conifold
monodromy identifies a further independent coordinate, the logarithm
of the mirror map. Under these hypotheses the mirror maps are
multiplicatively independent modulo algebraic numbers.
With the additional relative period bound of Long and Le Blanc
they are algebraically independent over the iterated fields of
ordinary periods. We determine the relations between arbitrary
finite sets of continuations.
In the algebraic coordinate the Yukawa coupling
alone has minimal differential order five, with a cubic equation for
its fifth derivative. This functional assertion is unconditional.
We give two tensor tests for Hodge classes on all powers and prove
integral Hodge surjectivity with one original or mirror per translate
for all sufficiently large integers, without any period input.
Using integer Hodge specialization of Baldi, Binyamini and Urbanik,
we obtain joint Hodge groups on a density-one set of integer tuples
for rational functions of integral linear forms over a number field.
The forms may be dependent. On the same set potential Tate classes
at any prescribed finite list of primes are algebraic. For the
consecutive-sum mirror, excluding reciprocal fifth powers among
the original labels, the integral conclusions allow two originals
per label with arbitrary mirror powers, or three without a mirror
at that label. We transport the lattices of explicit graph classes.
With three originals and a mirror, integral Hodge surjectivity
reduces to one divided class per such label. Its realization is open.
A separate argument assumes a truncated Vojta inequality and uses
specialization on curves to treat arbitrary finite lists over a fixed
number field away from a finite set of parameters.
For separated auxiliary surfaces, full arithmetic monodromy
at one target prime suffices to bound geometric Hodge torsion at
all primes by transport of the graph lattices.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
A full symplectic group gives algebraic pairings on a mirror
quintic. At an individual rational parameter a comparison between
arithmetic and Hodge groups is still needed. At varying integer
parameters a different question can be attacked by heights. How many
nearby fibres can have smaller Hodge group at the same time?
The logarithmic solutions used to separate the fibres also control
the values of the genus-zero Yukawa coupling.

There are two distinct reasons to keep track of the rows of a period
matrix. The Hodge filtration remembers the flag of column spaces.
A change of Betti marking moves this flag and obscures the rational
Taylor coefficients to which a height theorem applies. The normalized
coupling remembers a vector and a two by two minor.
The ambiguity from a logarithmic solution cancels in the minor.
To recover the logarithm itself, we identify the unique lift
fixed by a conifold loop. This gives access to multiplicative
relations between the exponentials. Keeping the two arguments separate identifies exactly
where an orbit assertion for periods is needed.

\subsection{Notation and main results}

Let $D_t\subset\PP^4$ be $\sum_{i=0}^4 x_i^5=5t\prod_{i=0}^4x_i$,
where $t^5\ne1$. Write $W_t$ for the split resolved mirror in
\cite{Pineda}, a fixed smooth projective crepant toric resolution of the
diagonal quotient. The diagonal group consists of fifth roots acting
on the coordinates with product one, modulo common scalars.
Write $V_t=H^3(W_t(\C),\Q)$ with its alternating cup product. Its
Hodge numbers are $(1,1,1,1)$ in order of decreasing first index.
For $t\ne0$ put $z=t^{-5}$, $q=z/5^5$, $\theta=z\,d/dz$ and
$\tau=2\pi i$. The functions at the large complex structure limit are
\[
 F=\sum_{k\ge0}\frac{(5k)!}{(k!)^5}q^k,\qquad
 F_1=\sum_{k\ge1}5(H_{5k}-H_k)\frac{(5k)!}{(k!)^5}q^k,
 \qquad H_m=\sum_{j=1}^m j^{-1}.
\]
Use $Q_{\rm mir}=q\exp(F_1/F)$, $D=\theta\log Q_{\rm mir}$ and
\[
 Y=\frac{5}{(1-z)F^2 D^3},\qquad
 \mathcal L=(F,\theta F,\theta^2 F,\theta^3 F,Y,\theta Y).
\]
Here $D$ without a subscript is a function. We continue the underlying
solutions along a common path for each parameter from small positive $z$
in $\C\setminus\{0,1\}$. Equivalently one can work in the parameter
$u=t^{-1}$ from a sector near zero, using $z=u^5$. When specifying a
fibre $t$ the latter convention fixes the endpoint $u=t^{-1}$.
The functions $D,Y$ are taken meromorphically, by the formulas below.
In particular, writing $y=F\log z+F_1$ with the initial real branch,
we use the holomorphic minor
\[
 M_1=F\theta y-y\theta F=F^2+F\theta F_1-F_1\theta F.
\]
It equals $F^2D$ on $F\ne0$, since $\log q=\log z-5\log 5$ there
on the initial sector. This convention defines the minor even at zeros
of a continued $F$.
At a zero of $F$ we make no assertion that the exponential in
$Q_{\rm mir}$ extends meromorphically. For the varying positive
parameters we always take the power series branches. Put
\[
        H(n)=\frac{\log n}{\log\log n}\qquad(n>e).
\]

Our first bound concerns relations at a single integer, with the
polynomial allowed to change at every integer. Even when its
coefficients have arbitrarily large height, its degree and their
field of definition cannot both remain small.

\begin{introtheorem}[Degree of relations]\label{main:deg}
Let $r\ge1$ and let $c_1,\ldots,c_r\in\Q$ be pairwise distinct.
Set $z_i(n)=(n+c_i)^{-5}$ and $L_n=(\mathcal L(z_i(n)))_{i=1}^r$.
There exist constants $b>0$ and $n_0>e$, depending only on the
offsets, such that $0<z_i(n)<1$ for every $n\ge n_0$ and
\[
 f(L_n)=0\quad\Longrightarrow\quad
 [E:\Q]\deg f\ \ge\ b\left(\frac{\log n}{\log\log n}\right)^{1/(6r)}
\]
for every integer $n\ge n_0$, every number field $E\subset\C$ and
every nonzero $f\in E[X_1,\ldots,X_{6r}]$. Degree means total degree.
Each coordinate $\xi$ of $L_n$ that is algebraic thus satisfies
$[\Q(\xi):\Q]\ge bH(n)^{1/(6r)}$. In particular all coordinates
are irrational for every sufficiently large $n$.
\end{introtheorem}
\noindent\hyperref[proof:deg]{Proof in Section~\ref{sec:yuk}}.
The constants may depend on the offsets. They are independent of
the field and the heights of the coefficients. For rational coefficients
this gives a bound by a multiple of $(\log n)^\eta$ for every fixed
$0<\eta<1/(6r)$.

Passing from numbers to flags loses the choice of a basis, but
imposes symplectic incidence conditions. The effect is particularly
strong for several nearby fibres because they share the same
logarithmic term.

\begin{introtheorem}[Hodge groups along translates]\label{main:gap}
Fix $r\ge1$ and pairwise distinct $c_i\in\Q$. For each sufficiently
large integer $n$ let $t_i=n+c_i$ and define
\[
 I_n=\{i\in\{1,\ldots,r\}\mid
       \operatorname{Hg}(V_{t_i})=\Sp(V_{t_i})\}.
\]
Then $|I_n|\ge r-1$, no $V_{t_i}$ is of CM type and
\[
 \operatorname{Hom}_{\rm HS}(V_{t_i},V_{t_j})=0\quad(i\ne j),
 \qquad
 \operatorname{Hg}\left(\bigoplus_{i\in I_n}V_{t_i}\right)
       =\prod_{i\in I_n}\Sp(V_{t_i}).
\]
The threshold depends only on the offsets.
\end{introtheorem}
\noindent\hyperref[proof:gap]{Proof in Section~\ref{hd:gapsection}}.
The two theorems use geometric monodromy and specializations of
$G$-functions. A height bound at each fixed degree suffices for
Theorem~\ref{main:gap}. The exponent in Theorem~\ref{main:deg}
requires a bound uniform in the degree. It controls the rate at
which the minimum possible product $[E:\Q]d$ grows as $n$ increases.
It leaves open the existence of a relation at any one integer.
Neither theorem assumes arithmetic monodromy or a conjecture on
periods. Section~\ref{sec:poly} extends both statements beyond
translations.

At a prescribed small parameter the height argument gives no
such information. For this different question we isolate an
arithmetic group calculation and a period orbit hypothesis. For a
finite list $S$ defined over a number field $k\subset\C$,
$\mathsf A_\ell(S)$ means that the joint arithmetic Zariski closure
on $V_{t,\ell}=H^3_{\mathrm{\acute et}}(W_{t,\bar k},\Q_\ell)$
is the full common-multiplier group. The multiplier $\nu(g)$ is
defined by $\langle gx,gy\rangle=\nu(g)\langle x,y\rangle$.
The hypothesis $\mathsf P$ for a specified finite system means that
the connected dyadic group descends to $\Q$ in Betti coordinates and
all polynomial relations over $\overline\Q$ on its comparison matrix
hold on its orbit, as detailed in Section~\ref{sec:inputs}.
We abbreviate $\mathsf A_\ell(S)$ to $\mathsf A_\ell$ for a fixed
list. The group assertion alone does not give the orbit implication
in our argument.

\begin{introtheorem}[All derivatives at prescribed points]\label{main:field}
Let $r\ge1$, fix distinct $t_1,\ldots,t_r\in\Q\setminus\{0,1\}$
and set $z_i=t_i^{-5}$. Fix one continuation path for each label
as above. Let $K$ be the algebraic closure of $\Q(2\pi i)$ in $\C$.
Assume $\mathsf A_2$ for the list and $\mathsf P$ for its direct
sum with the Tate line as specified in Section~\ref{sec:inputs}.
Then $F(z_i)M_1(z_i)\ne0$ for every $i$, where $M_1=F^2D$.
The field
\[
 \begin{aligned}
 K_{\rm jets}
   &=K\big((\theta^j F)(z_i),(\theta^j Y)(z_i)
                                  \mid j\ge0,\ 1\le i\le r\big)\\
   &=K\big(\mathcal L(z_i)\mid 1\le i\le r\big)
 \end{aligned}
\]
is purely transcendental of transcendence degree $6r$ over $K$.
In particular the $2r$ values $F(z_i),Y(z_i)$ are algebraically
independent over $K$.

The displayed field equality alone holds without either hypothesis
for any finite list of regular algebraic arguments $z_i$ on branches
with $z_i(1-z_i)F(z_i)M_1(z_i)\ne0$.
\end{introtheorem}
\noindent\hyperref[proof:field]{Proof in Section~\ref{sec:field}}.
An arbitrary change from Betti periods to Frobenius solutions may
have transcendental entries. We recover just the minors needed for $Y$.

Eliminating $F$ gives a second description that depends on the
independent variable. With $z$ as above, $Y,\ldots,\theta^4Y$
are algebraically independent over $\C(z)$ and $\theta^5Y$ has
degree three over their field. Theorem~\ref{thm:Yonly} gives an
explicit resultant and proves the analogous assertion for values
under the hypotheses of Theorem~\ref{main:field}. In particular the
passage to the coupling alone loses one transcendence degree.

The next theorem asks which part of a period comparison
is needed for cycles on arbitrarily high powers. The tests involve at
most four middle slots even though the powers are unbounded.

\begin{introtheorem}[Hodge tests for powers]\label{main:test}
Let $S\subset\Q\setminus\{0,1\}$ be finite and suppose
$\mathsf A_\ell$ holds at one prime $\ell$. For a smooth projective
complex variety $X$ and $R=\Q$ or $\Z$ write
\[
 \begin{aligned}
 \operatorname{Hdg}^a(X,R)
    &=\{v\in H^{2a}(X,R(a))\mid v_\C\text{ has type }(0,0)\},\\
 \operatorname{cl}^a_{X,R}
    &:\CH^a(X)\otimes_\Z R\longrightarrow\operatorname{Hdg}^a(X,R).
 \end{aligned}
\]
For $R=\Z$ the target includes torsion. These two conditions are
equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every $(m_t)_{t\in S}\in\Z_{\ge0}^S$, every
$X=\prod_{t\in S}W_t^{m_t}$ and every $0\le a\le\dim X$,
the cycle map $\operatorname{cl}^a_{X,\Q}$ is surjective.
\item Every rational tensor of type $(0,0)$ in each of
\[
 (V_s\otimes V_t)(3)\quad(s,t\in S,\ \text{including }s=t),
 \qquad (\operatorname{Sym}^4V_t)(6)\quad(t\in S)
\]
has an $\ell$-adic realization fixed by the Galois group of some
finite extension of $\Q$.
\end{enumerate}
In \textup{(i)} one may use integral coefficients for the indicated
split mirrors, or retain rational coefficients and allow arbitrary
products also involving the $D_t$ and the two Fermat fibres.
Under $\mathsf A_2$ and $\mathsf P$ both conditions hold at $\ell=2$.
\end{introtheorem}
\noindent\hyperref[proof:test]{Proof in Section~\ref{hd:section}}.
For a single product a fourth-order obstruction can also be supplied
by auxiliary weight-one factors. We describe precisely when this occurs
if the mirror endomorphisms are scalar.

\subsection{Logarithms, original fibres and number fields}

One can retain the missing coordinate of the second row. In the
initial sector put
\[
 \lambda(z)=\log q+F_1(z)/F(z),
 \qquad Q_{\rm mir}(z)=\exp\lambda(z).
\]
Continue the logarithm and the solutions from that sector. We use
the field
\[
 K_{\log}=\overline{\Q(2\pi i,\{\beta\in\C:
                       \exp\beta\in\overline{\Q}^{\,\times}\})}
                    \ \subset\C .
\]

\begin{introtheorem}[Logarithms of mirror maps]\label{main:logs}
Use the parameters, paths and $\mathsf A_2$ of
Theorem~\ref{main:field}. For every finite set
$A\subset\overline{\Q}^{\,\times}\setminus\{1\}$, including the empty
set, assume $\mathsf P$ in the form attributed to
\cite[Theorem~7.3]{P} for
\[
 \bigoplus_i H^3(W_{t_i})\oplus\Q(-1)\oplus
 \bigoplus_{\alpha\in A} H^2(S_\alpha),\qquad
 S_\alpha=\{uv=(x-1)(x-\alpha)\}\subset\mathbf G_m\times\mathbb A^2 .
\]
Denote this collection of hypotheses by $\mathsf P_{\log}$. Then
\[
 \operatorname{trdeg}_{K_{\log}}
 K_{\log}\big((\mathcal L(z_i),\lambda(z_i))_{i=1}^r\big)=7r.
\]
In particular for $m\in\Z^r$ one has
\[
     \prod_{i=1}^r Q_{\rm mir}(z_i)^{m_i}
            \in\overline{\Q}^{\,\times}
       \quad\Longleftrightarrow\quad m=0 .
\]
\end{introtheorem}
\noindent\hyperref[proof:logs]{Proof in Section~\ref*{sec:field}.}
For arbitrary polynomial relations among the exponentials we
use a further input in Theorem~\ref{main:exp}.

\begin{introtheorem}[Integral Hodge classes along translates]\label{main:mixed}
Take the offsets and full index set $I_n$ of Theorem~\ref{main:gap}.
For every sufficiently large integer $n$ and every product
\[
 X=\prod_{i=1}^r\bigl(D_{n+c_i}^{e_i}\times W_{n+c_i}^{m_i}\bigr),
 \quad e_i\in\{0,1\},\quad m_i\ge0,\quad
 e_i+m_i\le1\ \text{if }i\notin I_n ,
\]
the integral Hodge cycle map is onto in every codimension. The
threshold is independent of the exponents. With $e_i$ arbitrary
nonnegative integers subject to the same bound at exceptional
indices, the rational Hodge cycle map is onto.
\end{introtheorem}
\noindent\hyperref[proof:mix]{Proof in Section~\ref*{hd:gapsection}.}
Neither an arithmetic monodromy hypothesis nor the period theorem
enters this assertion. In particular any choice of one original
or one mirror per translate is allowed.
Corollary~\ref{intro:transport} below enlarges the integral range
on the full indices using a separate calculation of the graph lattice.

\begin{introtheorem}[Number-field parameters]\label{main:nf}
Fix a number field $k\subset\C$ and a finite nonempty set of primes
$\Lambda$. Let $U=\mathbb A^1\setminus(\{0\}\cup\mu_5)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Let $C/k$ be a smooth geometrically connected curve,
$t_1,\ldots,t_r\in k(C)$ nonconstant with pairwise distinct fifth
powers, and $d\ge1$. At all but finitely many closed points $x$ of
degree at most $d$ the values lie in $U$ and the connected arithmetic
group of the mirror summands at $t_i(x)$ is, for each $\ell\in\Lambda$,
\[
 \left\{(g_i)_i\in\prod_i\operatorname{GSp}(V_{t_i(x),\Q_\ell}):
                    \nu(g_i)=\nu(g_1)\right\}.
\]
\item Assume the rational-point case of the truncated Vojta
inequality \cite[Theorem~A]{Vojta} over $k(\mu_5)$ on the product
of two projective lines, for the reduced divisor pulled back from
$\mu_5\cup\{\infty\}$ on both factors, with error parameter $1/2$
and the finite sets of places used in the proof. There is a finite $B_{k,\Lambda}\subset U(k)$
such that the same assertion holds for \emph{every} finite list
in $U(k)\setminus B_{k,\Lambda}$ with distinct fifth powers.
\end{enumerate}
In either case take $2\in\Lambda$ and fix an embedding into $\C$
of the field of the specialized list extending that of $k$.
Assume $\mathsf P$ for its mirror sum with the Tate line.
Then Theorem~\ref{main:field} holds for this list, the joint Hodge
group is the full symplectic product, and Hodge surjectivity holds
integrally for arbitrary powers of the split mirrors and rationally
also with arbitrary powers of the originals and the Fermat fibres.
Under $\mathsf P_{\log}$ the conclusions of Theorem~\ref{main:logs}
hold as well.
\end{introtheorem}
\noindent\hyperref[proof:nf]{Proof in Section~\ref*{sec:poly}.}
Part \textup{(i)} for arithmetic groups is unconditional. We do not
take a union of exceptional sets over infinitely many primes.
Neither part requires the arithmetic theorem for prescribed rational
lists. That theorem has the advantage of giving every prime and no
exceptional set for the rational parameters in its range.

\subsection{Exponentiating the mirror coordinate}

A different comparison theorem permits an algebraic independence
statement for the exponentials. Following Long and Le Blanc
\cite[\S1]{LL}, put $\mathcal P_0=\overline{\Q}$ and, for $j\ge0$,
let $\mathcal P_{j+1}$ be the algebraic closure in $\C$ of
$\mathcal P_j$ with the entries of all ordinary comparison matrices
of rational mixed Nori motives over $\mathcal P_j$ adjoined.
Put $\mathcal P_\infty=\bigcup_{j\ge0}\mathcal P_j$.
In particular $\mathcal P_1$ contains the fraction field of the
ordinary periods over $\overline{\Q}$.

\begin{introtheorem}[Exponentials and simultaneous continuations]\label{main:exp}
Use the hypotheses of Theorem~\ref{main:logs}. For the assertions
on exponentials in this theorem use in addition the relative
comparison bound \cite[Theorem~A]{LL}, including its input
\cite[Theorem~7.6(ii)]{ZP}. For the logarithmic conclusions only $\mathsf A_2$ and
$\mathsf P_{\log}$ are needed. For any choice of one continuation
per label,
\[
 \begin{aligned}
 \operatorname{trdeg}_{\mathcal P_\infty}
    \mathcal P_\infty\big((Q_{\rm mir}(z_i))_i\big)&=r,\\
 \operatorname{trdeg}_{K_{\log}}
 K_{\log}\big((\mathcal L(z_i),\lambda(z_i),Q_{\rm mir}(z_i))_i\big)
   &=8r.
 \end{aligned}
\]
Even at one prescribed parameter, the set of all continuations of
the mirror map contains an infinite algebraically independent
subset over $\mathcal P_\infty$. For finitely many continuations
the complete ideal of algebraic relations over $\mathcal P_\infty$
in the Laurent polynomial ring is given by the binomials described
in Section~\ref{sec:exp}. The field of \emph{all logarithmic}
continuations at $r$ parameters has transcendence degree exactly
$3r$ over $K_{\log}$, without the relative comparison bound.
\end{introtheorem}
\noindent\hyperref[proof:exp]{Proof in Section~\ref*{sec:exp}.}
These conclusions also apply to the algebraic parameters covered
by Theorem~\ref{main:nf} when $2\in\Lambda$, with the same additional
inputs. The distinction between two period results matters here.
The first controls polynomials in a comparison matrix at a
number-field point. The second counts transcendence of parameters
jointly with periods of a family over a function field.

\subsection{Relation to earlier results}
Pineda Montoya \cite[Theorem A]{Pineda} states the simultaneous arithmetic
monodromy theorem for this rational family. We take that theorem as
an external input for the prescribed rational lists. For the
lists in Theorem~\ref{main:nf} we obtain the needed arithmetic
groups by a separate argument.
The same preprint gives the period locus, partial frames and
continued jets under an independent period hypothesis
\cite[Proposition~17.1, Theorem~18.1 and Corollaries~18.6--18.7]{Pineda}.
In particular, the same author already gives the
mirror pairings and, conditionally, rational Hodge surjectivity for
these powers \cite[Theorems~B and~E]{Pineda}. Here the geometric issue is to isolate finite tensor
tests and to prove integral surjectivity in a varying family without
a period assumption. We use the period theorem of OpenAI \cite{P}
as stated, with its scope specified in Section~\ref{sec:inputs}. Passing from a rationally marked frame to
the first logarithmic solution requires controlling a change of
basis with potentially transcendental entries. Our construction
isolates the minor on which the unknown entry disappears.
For the logarithm we additionally use the Frobenius monodromy
of Chen, Yang and Yui \cite[Theorem~1]{CYY}. The dimension seven of
a two-row orbit already follows from \cite[Theorem~18.1]{Pineda}.
Long \cite[Lemma~6.1 and \S7.4]{Long} already gives the
single-logarithm cycle, in a full computation of Frobenius
periods. We give a direct proof of rationality and uniqueness of the
conifold-fixed lift. We use it to find explicit independent
coordinates on the two-row orbit and compare them to logarithms
of algebraic numbers. The subsequent passage to exponentials
applies \cite[Theorem~A]{LL} to the actual loci of their values.

Long \cite[Lemma~7.1]{Long} proves full joint geometric monodromy
for distinct nonconstant maps to the mirror line. We use that result
and give a second proof by a fourth-order differential invariant.
For the use of Schwarzian conditions to study pullbacks and gauge
changes of Calabi--Yau operators see Abdelaziz and Maillard
\cite{AM}. The application to freely chosen number-field points
also uses the truncated inequality of OpenAI \cite{Vojta} and
the open image theorem of Cadoret and Tamagawa \cite{CT}.
For the integral result on original fibres we use specialization
of geometric endomorphisms \cite[Theorem~A.2]{OSZ} and a
coefficient in Pham's intersection form \cite[Corollary~2.2]{Loo}.
These arithmetic applications are distinct from Long's
transcendence results for attractor parameters.

Baldi, Binyamini and Urbanik \cite[Theorems~3.13 and~4.2]{BBU}
use simultaneous translates, global relations and a dimension
estimate to obtain algebraic Hodge generic points. We use their
method. Their Theorem~4.2 supplies the precedent for studying
several translates simultaneously. For the quantitative step we
apply their Theorem~3.13 directly to the smaller differential
systems below. The rank-four symplectic calculation here bounds the common
projective ambiguity by three. A drop of the Hodge group costs at
least two dimensions in the flag variety, so two such drops in a
fixed list are excluded. We also project the system before applying
the height bound. This replaces the dimension ten of the group by
six for the values involving the coupling.

Functional algebraic independence for the quintic has a substantial
history. Zudilin \cite[Theorems~2--4]{Zud} computes differential
fields in the flat coordinate, including order seven for the
coupling over the rational functions in that coordinate.
Movasati \cite[pp.~2--3]{Mov} studies seven algebraically independent
functions associated to the mirror quintic. Here the independent
variable is the algebraic parameter $z$, and we evaluate the
flat-coordinate coupling at $Q_{\rm mir}(z)$. Changing independent
variable in this way changes the base differential field. The cubic
in Theorem~\ref{thm:Yonly} concerns precisely this composite function.
The equation, with denominators cleared, specializes wherever the
jets are finite. At a prescribed rational label the independence
of the lower jets and the irreducibility of the specialized cubic
over the field in that theorem use the separate period hypothesis.

The generic group calculation in this Hodge diamond is related to
Rohde \cite{Rohde}. We treat individual Hodge structures, including
the descent of the twisted cubic. For integral classes we separate
the topology of the mirror and the saturation of its matching
lattice from a general comparison of two torsion groups in
Corollary~\ref{hd:intorig}. The latter uses neither monodromy nor
a conjecture on the ranks of the two cycle maps.

\begin{introtheorem}[Rational functions of linear forms]\label{intro:blocks}
Fix a number field $k\subset\C$, a finite set $\Lambda$ of primes,
and nonzero integral linear forms $L_j$ in $s\ge1$ variables.
Fix $r\ge1$ and choose nonconstant $f_j\in k(x)$ for $1\le j\le r$.
Assume the functions $T_j=f_j(L_j)$ have pairwise distinct fifth powers.
Write $t_j=T_j(\mathbf n)$. For a set of density one in positive integer boxes, the products
\[
          \prod_{j=1}^r (D_{t_j}^{e_j}\times W_{t_j}^{m_j})
\]
satisfy rational Hodge surjectivity and rational potential Tate surjectivity at every $\ell\in\Lambda$, simultaneously for all $e_j,m_j\ge0$ in all codimensions. Both conclusions hold integrally if $e_j\le1$ and $(T_i T_j)^5\ne1$ as functions whenever $i\ne j$ and $e_i=e_j=1$. Here potential means fixed by some open Galois subgroup, and cycles
may be defined over finite extensions. The set of tuples may depend
on $\Lambda$, which is fixed before the limit in the box size.
The Hodge assertion uses \cite[Theorem~6.6]{BBU}. The Tate assertion
alone is independent of that input.
\end{introtheorem}
\noindent\hyperref[blocks:thm]{Group statements, conventions and proof in Section~\ref*{blocks:section}.}
For example $L_1=n_1$, $L_2=n_2$ and $L_3=n_1+n_2$ need not give independent variables. Only the ranks of pairs of forms enter the count. The counting argument uses neither the period-orbit hypothesis nor a separate height estimate.

For the next application we use the split model of
\cite[\S\S4--7]{Series03} with the consecutive-sum subdivision.
It is essential here to use the integral lattice of that model.
\begin{introcorollary}[Repeated originals]\label{intro:transport}
Take either of the following settings.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Use the fixed translates of Theorem~\ref{main:mixed}
and retain $e_i+m_i\le1$ outside $I_n$.
\item Use the number field, functions, forms and fixed finite set
of primes in Theorem~\ref{intro:blocks}. Whenever $e_i,e_j>0$
and $i\ne j$, require $(T_iT_j)^5\ne1$ as functions.
\end{enumerate}
For all sufficiently large integers in \textup{(i)} and on a set
of density one in \textup{(ii)}, the integral Hodge cycle maps on
the indicated products are surjective in all codimensions if
\[
 (e_i,m_i)\in
 \bigl(\{0,1,2\}\times\Z_{\ge0}\bigr)\cup\{(3,0)\}
 \qquad\text{for every }i .
\]
In \textup{(ii)} the same holds for the integral potential Tate
maps at every $\ell\in\Lambda$. The Hodge part of \textup{(ii)}
uses the specialization input of Theorem~\ref{intro:blocks}.
The arithmetic part can be taken separately without that input.
The threshold and the density-one sets are independent of the
multiplicities within these ranges.
\end{introcorollary}
\noindent\hyperref[proof:transportapp]{Proof and the test for three
originals with mirrors in Section~\ref*{sec:transport}.}

For geometric torsion alone, the target needs arithmetic
monodromy at only one coefficient prime, which need not be five.
Corollary~\ref{transport:oneprime} proves this under the stated
separation condition by transporting integral matrices from
reference fibres. It also isolates a sufficient rank equality
for complex parameters.

\subsection*{Related results}
The integral mirror cycle lattice is treated in \cite[Theorems~A and D]{Series02}, where containment of the Hodge and arithmetic invariant spaces has distinct consequences. Compare the arithmetic study of separation between the auxiliary surfaces in \cite[Theorems~A--B]{Series05}. The finite reduction for class and geometric support tests in \cite[Theorems~A--C]{Series09} gives a broader setting for these product questions. Our period estimates and specialization results keep the precise assumptions on their respective inputs.

\section{Proof strategy and dependencies}\label{sec:inputs}
The upper two rows of the diagram separate an argument along a
varying sequence from one at fixed arguments. In the lower row the
arithmetic group supplies an obstruction to algebraicity. The
Hodge-theoretic classification then determines which tensors can
detect that obstruction.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=48mm,y=18mm]
\node[outside] (k) at (0,0) {Geometric group\\Katz \cite{Katz}};
\node[outside] (h) at (1,0) {Height bound\\\cite{BBU,And}};
\node[assume] (p) at (2,0) {$\mathsf A_2,\mathsf P$\\\cite{Pineda,P}};
\node[inside] (t) at (0.5,-1) {Specialization\\\eqref{hd:BA}};
\node[inside] (b) at (2,-1) {Rational rows\\Lemma~\ref{lem:rows}};
\node[result] (g) at (0,-2) {Hodge separation\\Theorem~\ref{main:gap}};
\node[result] (d) at (1,-2) {Degree bound\\Theorem~\ref{main:deg}};
\node[result] (f) at (2,-2) {All derivatives\\Theorem~\ref{main:field}};
\node[assume] (a) at (0,-3.1) {$\mathsf A_\ell$\\\cite{Pineda}};
\node[inside] (c) at (1,-3.1) {Cubic criterion\\Lemma~\ref{hd:cubic}};
\node[result] (w) at (2,-3.1) {Hodge tests\\Theorem~\ref{main:test}};
\draw[arr] (k)--(t);\draw[arr] (h)--(t);
\draw[arr] (t)--(g);\draw[arr] (t)--(d);
\draw[arr] (b)--(f);\draw[arr] (p.east)--++(0.085,0)|-(f.east);
\draw[arr] (c)--(w);\draw[arr] (c.north west)--(g.south east);
\draw[arr] (a.south)--++(0,-.52)-|(w.south);
\end{tikzpicture}
\caption{Principal inputs for the nonzero mirror fibres. For the tests,
the upper right assumptions also give a sufficient condition.}
\figlegend
\end{figure}
\begin{figure}[H]
\centering
\begin{tikzpicture}[x=47mm,y=18mm]
\node[outside] (l) at (0,0) {Specialization\\\cite{OSZ}, Pham \cite{Loo}};
\node[outside] (h) at (1,0) {Rigidity \cite{Long}\\Proposition~\ref{prop:rigid}};
\node[outside] (s) at (2,0) {Open image\\\cite{CT}};
\node[inside] (t) at (0,-1) {Full indices\\Theorem~\ref{main:gap}};
\node[assume] (v) at (1,-1) {Truncated heights\\\cite{Vojta}};
\node[inside] (b) at (2,-1) {Moving labels\\Theorem~\ref{main:nf}(i)};
\node[result] (a) at (0,-2) {Mixed products\\Theorem~\ref{main:mixed}};
\node[assume] (p) at (1,-2) {$\mathsf P_{\log}$\\\cite{P}};
\node[result] (d) at (2,-2) {Fixed field\\Theorem~\ref{main:nf}(ii)};
\node[inside] (c) at (1,-3) {Conifold lift\\Lemma~\ref{lem:loglift}};
\node[result] (w) at (2,-3) {Logarithms\\Theorem~\ref{main:logs}};
\node[assume] (r) at (1,-4) {Relative periods\\\cite{LL,ZP}};
\node[result] (e) at (2,-4) {Exponentials\\Theorem~\ref{main:exp}};
\draw[arr] (r)--(e);\draw[arr] (w)--(e);
\draw[arr] (l.west)--++(-0.08,0)|-(a.west);
\draw[arr] (t)--(a);\draw[arr] (h)--(b);\draw[arr] (s)--(b);
\draw[arr] (v)--(d);\draw[arr] (b)--(d);
\draw[arr] (p)--(w);\draw[arr] (c)--(w);\draw[arr] (d)--(w);
\end{tikzpicture}
\caption{The logarithm theorem uses a dyadic arithmetic group.
For prescribed rational labels it is supplied directly by
\cite[Theorem~A]{Pineda}. For a moving list the arrow from
Theorem~\ref{main:nf}(i) suffices without truncated heights.
The relative comparison is used for the exponential assertions only.}
\figlegend
\end{figure}
The specialization argument first removes the logarithms while
preserving geometric monodromy. For flags it eliminates a common
projective ambiguity of dimension at most three. For numerical values
the first two rows suffice and the unknown projective matrix never
enters the height estimate.

\paragraph{Arithmetic and period inputs.}
For the nonempty list $S$ over $k$, the equality in
$\mathsf A_\ell(S)$ is
\[
 \overline{\rho_{S,\ell}(\operatorname{Gal}(\bar k/k))}^{\,\mathrm{Zar}}
 =\{(g_t)\in\prod_{t\in S}\operatorname{GSp}(V_{t,\ell})
             \mid \nu(g_s)=\nu(g_t)\text{ for all }s,t\in S\}.
\]
Here $\rho_{S,\ell}$ is the direct sum representation. The target is
connected, since its multiplier has connected kernel
$\prod_t\Sp(V_{t,\ell})$ and admits a section in symplectic bases.
A finite extension of $k$ leaves the equality unchanged by finite
index. For $S=\varnothing$ the group on the empty sum is trivial. We use comparison to write $V_t$
for either realization with coefficients understood. We take this
assertion for distinct nonzero smooth rational labels from
\cite[Theorem A]{Pineda} as an input. We do not reprove it.
We formulate $\mathsf P$ explicitly as a hypothesis, motivated by
\cite[Theorem~7.3]{P}. Its rational-coefficient part supplies
\cite[Hypothesis~1.1]{Pineda} on the specified systems.
The arguments using this hypothesis or \cite[Theorem A]{Vojta}
are conditional. We do not verify those preprint proofs here.
For the basic orbit hypothesis use the finite comparison system
\[
 U_*=\bigoplus_{t\in S}H^3(W_t)\oplus\Q(-1).
\]
In the terminology of \cite[\S8.1]{P} the three realizations are
compatibly presented. Each summand comes directly from a smooth
quasi-projective variety over the same number field, with the
last summand realized by $H^1(\mathbf G_m)$. Finite direct sums
are allowed, so no projector onto a conjectural subobject is
needed. The matrix used below is $c_{U_*}^{-1}$ in the notation
of that preprint. We use the following instance. Fix rational Betti
bases and the algebraic de Rham
bases specified here. Write $P_*$ for the comparison \emph{from de
Rham to Betti}, including the entry $\tau$ on that line. The connected
dyadic arithmetic group in the Betti marking descends to a rational
group $G^\circ$ by hypothesis. The second part of $\mathsf P$ is
\[
    f\in\overline{\Q}[Z_{ab}],\qquad f(P_*)=0
       \ \Longrightarrow\ f(gP_*)=0\quad(g\in G^\circ(\C)).
\]
Here $Z=(Z_{ab})$ is a formal matrix of the size of $P_*$.
For $\mathsf P_{\log}$ one uses the same implication with the
augmented matrix and its own connected group for each finite $A$.
An assertion about the projection to the mirror entries alone would
leave relations involving the new entries uncontrolled.
For rational parameters the basic argument needs only rational
coefficients. The algebraic-coefficient version also applies to
number-field parameters, since the de Rham Euler frames are then
algebraic and the finite system is defined over a common number field.
The Euler frames at
rational parameters are defined over $\Q$. Any changes of flat integral
marking along the chosen paths act by rational matrices on the left.
Explicitly, if $P_*'=CP_*$ with $C$ rational and invertible, a
relation $f(P_*')=0$ is the relation $(f\circ C)(P_*)=0$ where
$(f\circ C)(Z)=f(CZ)$. Applying the orbit implication gives
$f((CgC^{-1})P_*')=0$. Thus the same hypothesis covers every
continued marking of this fixed system.

Under $\mathsf A_2$ the group on the augmented sum projects onto the
simultaneous similitude group, as passage to the identity component
preserves surjectivity onto a connected image. Its commutator group
projects onto the product of symplectic groups and acts trivially on
the Tate line, which is a character. Inside the block diagonal group
this puts the full product with identity Tate component in the dyadic
group. The containment descends by faithful extension of the defining
ideals from $\Q$ to $\Q_2$, then holds over $\C$. Thus $\mathsf P$
allows independent symplectic actions with $\tau$ fixed.
This is how the period theorem enters the two main arguments. In
Section~\ref{hd:comparison} the polynomials to which it is applied
are quadratic. In Theorem~\ref{main:field} they have arbitrary
degree. The equivalence in Theorem~\ref{main:test} uses
$\mathsf A_\ell$ alone, whereas the verification of both tests
by this orbit argument uses $\mathsf A_2$ and $\mathsf P$.
The relative assertion in Section~\ref{sec:field} requires the same
implication for each enlarged finite system and a separate group
calculation for the auxiliary entries. The functional statements
use none of these period assumptions.

\paragraph{Geometric and auxiliary inputs for extensions.}
On either threefold $H^1,H^5$ vanish and $H^{2,0}=0$ by the
Calabi--Yau Hodge numbers. Thus $H^2$ is algebraic over $\Q$ by
Lefschetz $(1,1)$, and multiplication by an ample class maps it
isomorphically to $H^4$ by hard Lefschetz. The remaining even groups
are generated by the unit and a point. Rational generators and duals
can be chosen over finite extensions for arithmetic fibres by spreading
as in Proposition~\ref{hd:absolute}.
We record three geometric facts needed for the extensions.
The first is proved separately in Section~\ref{sec:incidence} by
a specialization of line incidences and a comparison of first
cohomologies. Its proof is independent of the Hodge and period
theorems. The next two facts are proved in this section.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item\label{in:geom} For every smooth nonzero original there is a splitting by algebraic
correspondences with rational coefficients, admitting an
algebraic inverse on the displayed summands,
\[
 H^3(D_t)=V_t\oplus M_t,\quad
 M_t(1)=H^1(C_{3,t})^{\oplus10}\oplus H^1(C_{4,t})^{\oplus15}.
\]
Here $C_{v,t}$ is the smooth model of
$y^5=x^2(1-x)^v(1-x/t^5)^{5-v}$, of genus four. Each Jacobian is isogenous to the square of an
abelian surface admitting real multiplication by $E=\Q(\sqrt5)$.
The dimensions are $4+80+120=204$. For algebraic labels the
correspondences and isogenies exist over finite extensions.
A comparison of traces alone would give no inverse by cycles.
\item\label{in:aux} For the abelian sources in \ref{in:geom} and
the two Fermat fibres, rational Hodge tensors of weight zero on
their products are algebraic. Over a number field the same holds
for rational potential Tate tensors, meaning the span of classes
of cycles over finite extensions, and the connected arithmetic
group on the abelian sources is reductive.
\item\label{in:int} For each split mirror the following integral
facts will be used.
Cohomology is torsion free, the even groups have dual integral
algebraic bases, and in tensor powers of the middle lattice the span
of complete symplectic matchings is saturated. Thus any integral class
in their rational span is a sum of integral matchings. The middle
diagonal is algebraic over $\Z$, by subtracting the exterior products
of the even dual bases from the diagonal. On the smooth original the
even bases are the unit, hyperplane, line and point. A line is given by
$x_0+x_1=x_2+x_3=x_4=0$. Integral Lefschetz and duality give
torsion freeness, including in degree three since $H_2=\Z$.
\end{enumerate}

\subsection{The mirror correspondence and the integral lattice}

On the dense torus the map
$y_i=x_i^5/\prod_jx_j$ has $\prod_i y_i=1$ and
$\sum_i y_i=5t$. It is a torsor under the diagonal group of
order $125$. The graph closure restricts to that graph over either
open part, by finiteness over the quotient torus. In degree three
restriction to each open part is injective. Indeed the boundary
is a divisor with simple normal crossings in the chosen smooth
model. On the original its components are smooth Fermat surfaces
with zero $H^1$ by weak Lefschetz. On the mirror one can also see
this directly from the toric model of \cite[\S2 and Lemma~8.2]{Pineda}.
On a nonzero cone divide the terms of minimal order by one of
them. The remaining ratios form part of a basis of the orbit
character lattice. In $\Z^5/\Z(1,\ldots,1)$ omit an index outside
the minimum set and subtract the chosen basis vector from the other
minimizers. This gives a primitive independent set, still primitive
in the annihilator of the cone. The resulting equation
$1+\sum z_j=0$ is smooth and rational when nonempty. It gives
transversality to all orbits and rational boundary surfaces, since
smaller orbits contribute at most curves. Thus each component has
zero $H^1$. In the weight spectral sequence \cite[\S3.2]{Del},
the incoming differential to $H^3$ has source a sum of
$H^1(-1)$ of the components at the first page. Higher incoming
terms have weight $2+r$ at page $r>1$ and cannot map to weight
three. The edge map is therefore injective.

Write $u$ for graph pullback and $v$ for trace. Restriction to the
open parts, followed by this injectivity, gives
\[
 vu=125\,\mathrm{id}_{H^3(W_t)},\qquad
 uv=\sum_h h^*\quad\text{on }H^3(D_t).
\]
The second equality follows by decomposing the fibre square of the
torsor into graphs. These maps commute with transport. Indeed the relative closed
graph lies in the fibre product of the two compactifications over
the singular quotient, hence is finite over the mirror. Its part
over the boundary in each fibre has dimension at most two. Thus
refined restriction has only the graph as a three-dimensional
component, with multiplicity one by restriction to the torus.
The resulting family of correspondences acts on local systems. Thus the invariant summand, including at $t=0$, is
identified with the mirror independently of the complement calculation.

For \ref{in:int} let
$N=\{u\in\Z^5:\sum u_i=0\}$ be the cocharacter lattice of
$\prod y_i=1$. The polar simplex is $u_i\ge-1$, since the Newton
vertices are the five coordinate characters. All proper face
equations are nondegenerate by the ratio calculation, and on the
torus a singular point would have all $y_i=t$ and $t^5=1$.
The hypersurface has a crepant resolution in dimension three.
By Batyrev--Kreuzer \cite[Corollaries~1.9 and~3.9]{BK} one has
\[
 \pi_1(W_t)=N/N_1,\qquad
 \operatorname{Br}(W_t)=
 \operatorname{Hom}\big(\textstyle\bigwedge^2 N/(N\wedge N_2),\Q/\Z\big),
\]
where $N_1,N_2$ are generated by the lattice points on faces of
the polar simplex of codimension respectively at least two and
at least three. Both contain the edge points. In the translated
coordinates $b=u+\mathbf 1$ the differences
$(4e_5+e_i)-5e_5=e_i-e_5$, $1\le i\le4$, form a basis of $N$
(numbering coordinates here from one). Thus both quotients vanish.
The exponential sequence identifies the Brauer group with torsion
in $H^3$ because $H^2(\mathcal O)=0$ and torsion maps to zero
in $H^3(\mathcal O)$. The universal coefficient theorem and integral
Poincar\'e duality now exclude torsion in every degree. In detail
$H_1=0$ gives free $H^2$, vanishing torsion in $H^3$ gives free
$H_2$, and duality handles $H^4,H^5$.

All of $H^2$ is algebraic integrally by Lefschetz $(1,1)$.
The middle of the even duality pairing requires more than rational
hard Lefschetz. All of $H^4$ has type $(2,2)$, and Voisin's integral
theorem \cite[Theorem~2]{Vo} applies because $K_{W_t}$ is trivial
and $H^2(\mathcal O)=0$. This supplies integral algebraic duals,
without a claim that the individual curves are rational over the
initial number field.

Here is a direct verification of the remaining saturation. In a
symplectic basis of the middle lattice put
$\omega=\sum_{c=1}^2(e_c\otimes f_c-f_c\otimes e_c)$.
For a matching $M$ of ordered slots let $T_M$ place $\omega$ along
each edge in increasing order. A simultaneous reordering of odd
cohomology slots only contributes an overall sign. On six slots the
Pfaffian of the matrix of pairings of six covectors vanishes by rank.
Expanding gives a signed sum of the fifteen matchings with coefficients
$\pm1$, hence a relation of tensors by testing basis covectors.
In the weight $w(M)=\sum_{(i,j)\in M}(j-i)^2$ the fully nested
matching is the unique maximum. Indeed on $a<b<c<d$ the nested
pair exceeds the crossing and disjoint pairs by
$2(b-a)(d-c)$ and $2(c-a)(d-b)$, respectively. Thus any three
nested edges can be eliminated integrally by decreasing this weight.

For a matching with no such triple colour each edge by the length
of a longest chain of nested edges starting with it as the outer
edge. The colours are $1,2$, and equally coloured edges never nest.
Read the coefficient of the word with $e_c$ on the left endpoint
and $f_c$ on the right of every edge of colour $c$. This coefficient
is one on $T_M$. For any other tensor with nonzero coefficient
each colour pairs the same lists of letter positions. Matching the
lists in increasing order minimizes the sum of squared distances
uniquely, since removing an inversion saves twice the product of
the two gaps. The increasing pairing is precisely that of $M$ in
each colour. Consequently the matrix of these coefficient functionals
on the retained tensors is upper unitriangular in increasing weight.
Its integral inverse gives a retraction, so the span is saturated.
This proves \ref{in:int}, including at two and five.

\subsection{Why the auxiliary summands cause no further comparison problem}

We prove \ref{in:aux} in two steps. First the Fermat case adds
abelian varieties of precisely the same dimensions and with the
same real multiplication field. Then one has to check that the
different abelian varieties act independently, up to isogeny. It
would be insufficient to check generation of Hodge classes on
powers of one surface at a time.

Write $Z_m$ for the Fermat quintic of dimension $m$. For $m=2,3$
the Shioda--Katsura map \cite[Theorem~1.7]{SK} is
\[
 Z_1\times Z_{m-1}\dashrightarrow Z_m,\quad
 (x,y)\longmapsto(x_0y_m:x_1y_m:-x_2y_0:\cdots:-x_2y_{m-1}).
\]
The base ideal is $(x_2,y_m)$ since at its zero locus some
$x_i$ with $i<2$ and some $y_j$ with $j<m$ are units in local
coordinates. Blowing up this smooth codimension two centre
$Z_0\times Z_{m-2}$ resolves the map. In the chart $x_2=y_m=1$
a general target $z$ lifts to $x_i=z_i/\alpha$ and
$y_j=-z_{2+j}/\alpha$ with $\alpha^5=-z_0^5-z_1^5$.
Hence pushforward after pullback is multiplication by five. The
extra summand in the blow-up formula \cite[\S6.7]{Ful} is the
cohomology of the centre twisted by $-1$ and shifted by two.
Its maps $j_*p^*$ and $-p_*j^*$, for the inclusion and projection
of the exceptional divisor, compose to the identity on the centre
by the degree $-1$ of the normal bundle on each exceptional line.
Iteration therefore realizes $D_0$, and by the graph calculation
also $W_0$, as cohomological summands by rational correspondences
of sums of twisted tensor powers of the cohomology of $Z_1$.

On $H^1(Z_1)$ the diagonal characters are the triples modulo five
with nonzero entries and zero sum, each once. Adjunction identifies
the holomorphic forms with conics, giving positive triples of sum
five after adding one to each exponent. Their negatives supply
the conjugate forms. The three orbits under scalar multiplication
by $\F_5^\times$ give rational idempotents in the diagonal group
algebra by summing the character idempotents in each orbit. Each
image has rank four. On it an individual coordinate rotation has
minimal polynomial $\Phi_5$, so the abelian surface cut out on the
Jacobian admits $\Q(\zeta_5)$ and in particular $E$. The maps
between the curve and its Jacobian on first cohomology are induced
by the Abel map and the Poincar\'e line bundle using the principal
polarization. Idempotents up to isogeny give summands by algebraic
maps after clearing denominators.

Discard repetitions among the simple isogeny factors of all these
abelian sources. The factors are elliptic curves and simple surfaces
admitting $E$. By Moonen--Zarhin
\cite[Theorem~0.1(iv), \S2.4, Theorem~2.7 and \S4]{MZ}, all Hodge
classes on powers of an individual factor are generated by divisors.
For each pair the Hodge group is the full symplectic centralizer of
the endomorphisms, hence the product of the two Hodge groups since
there are no homomorphisms between the factors. The exceptions of
dimension four in that result require a simple factor of dimension
at least three. For non-CM factors the groups are semisimple.
The elliptic group is $\mathrm{SL}_2$, and the surface cases here
are $\operatorname{Res}_{E/\Q}\mathrm{SL}_2$ and a norm-one
quaternion group. Over $\C$ the simple ideals are all
$\mathfrak{sl}_2$. The joint Lie algebra projects onto each factor
by minimality of the Hodge group. Its radical thus projects to
zero in each and vanishes. Each target simple ideal must receive
one simple source ideal isomorphically. A repeated source would
contradict surjectivity on one factor or on one of the pairs.
This proves independence on the non-CM part.

For a CM elliptic curve the rational character module of the
Hodge torus is the quadratic character of the endomorphism field,
which determines the geometric isogeny class. For a simple CM
surface let $P$ be its quartic CM field and $N'$ its normal closure.
The real quadratic subfield is $E$. The characters of the norm-one
torus of $P/E$ form, over $\Q$, the signed permutation representation
on the two conjugate pairs of embeddings. It is faithful on
$\operatorname{Gal}(N'/\Q)$ as fixing both signed basis vectors fixes
every embedding. The Galois group is transitive and commutes with
conjugation, hence is cyclic of order four or dihedral of order
eight, apart from the biquadratic possibility. The latter would
make a CM type a coset of an order-two subgroup distinct from
conjugation, inducing the type from an elliptic curve and contradicting
simplicity. In the other two cases a rotation of order four squares
to $-1$ on the characters, proving irreducibility over $\Q$.

Isomorphic such modules have the same normal closure by faithfulness.
For a cyclic field all four types are translates. For the dihedral
group write $r$ for a rotation and $u$ for a reflection. The quartic
field is fixed by a reflection $r^j u$, and its real subfield by
$\langle r^2,r^j u\rangle$. Fixing $E$ fixes the parity of $j$, so
the reflections are conjugate and the fields isomorphic. The four
types are paired by complex conjugation. Isomorphic types give
isomorphic rational weight-one structures, hence isogenous varieties
by clearing the lattice denominators. Each rational character type
thus occurs for at most two distinct factors. Restriction from
the product torus to the joint torus is surjective on rational
characters. Its kernel decomposes into isotypic parts for the finite
Galois group of a common splitting field. Each part vanishes by
the one- or two-factor result. This gives independence also for
the tori. The derived Lie algebra projects onto the semisimple
product and kills the tori, so the two products act independently.

Reinstate the repeated factors with the same group acting diagonally.
K\"unneth now reduces Hodge invariants to products of those on powers
of single factors. For number fields, after a finite extension
realizing the isogenies, the Mumford--Tate conjecture for these
products follows from the elliptic and prime-dimensional simple
cases and the product theorem of Commelin
\cite[Remark~10.4 and Theorem~10.5 in the published version]{Com}.
Here an abelian surface that is not geometrically simple contributes
only elliptic factors up to isogeny, and a geometrically simple
surface has prime dimension. The product theorem applies to this
finite collection over a common number field. Thus the
connected arithmetic group is reductive and its invariants in
weight zero are extensions of the rational Hodge invariants.
These are exactly the potential Tate vectors, since an open
subgroup has closure containing the identity component and some
open subgroup maps into it. Divisor classes descend after finite
extension by the spreading argument in Proposition~\ref{hd:absolute}.
Projection and inclusion by the algebraic correspondences already
constructed preserve algebraicity. This proves \ref{in:aux}.

\subsection{The generic group before specialization}

For independent complex parameters each mirror can move around its
own punctures. This immediately separates the simple monodromy
groups. Later all parameters will vary along a single curve, where
this argument has to be replaced by a calculation of local loops.

\begin{prop}[Very general tuples]\label{prop:vg}
Let $U=\{t\in\mathbb A^1_\C\mid t(t^5-1)\ne0\}$. For each
$r\ge1$ there is a countable union $Z_r$ of proper closed algebraic
subsets of $U^r$ such that every $(t_1,\ldots,t_r)\in U^r\setminus Z_r$
satisfies
\[
 \operatorname{Hg}\left(\bigoplus_{i=1}^r V_{t_i}\right)
          =\prod_{i=1}^r\Sp(V_{t_i}).
\]
For the same tuple, all $m_i,n_i\ge0$ and every codimension $a$,
the rational cycle map $\operatorname{cl}^a_{X,\Q}$ is surjective for
$X=\prod_i(W_{t_i}^{m_i}\times D_{t_i}^{n_i})$.
\end{prop}
\begin{proof}\label{proof:loc1}\phantomsection\label{idx:st1}
Use the $r$-fold product of the smooth parameter curve, with each
summand pulled back from its own factor. By
\cite[Theorem~8.6]{Katz} with $n=d=5$ and
$W=(1,1,1,1,1)$, geometric monodromy on the diagonal invariants has
connected group $\Sp_4$. Here we use the identification of those
invariants with the mirror variation by the quotient correspondence
proved above. The fundamental group of one factor acts trivially on
the other summands. The connected joint group is therefore their full
product. Andr\'e's fixed part theorem \cite[Theorem 1]{Fixed} applies
to this polarizable geometric variation over a smooth connected base.
It places the connected monodromy in the derived generic Mumford--Tate
group. The rational projections commute with the circle and the
polarizations are circle invariant. They put the Hodge group in the
product of the symplectic groups. As the derived Mumford--Tate group
is contained in the Hodge group, both inclusions are equalities.

Here is the comparison of groups in a common fibre. Let $U$ be
the open curve on which the identified variations are smooth, let
$b=(b_i)_i\in U^r$ be Hodge generic, and use a marking there.
Writing $\rho_i$ for the monodromy of the $i$th summand gives
\[
 \rho(\gamma_1,\ldots,\gamma_r)=
 \operatorname{diag}(\rho_1(\gamma_1),\ldots,\rho_r(\gamma_r)),
 \qquad (\gamma_i)_i\in\prod_i\pi_1(U,b_i).
\]
Katz computes the differential Galois group, identified in his
theorem with the Zariski closure of this single-factor monodromy.
The invariant primitive part is the required summand since the
ambient projective space contributes nothing in degree three.
Consequently, with $V=\bigoplus_i V_{b_i}$,
\[
 \prod_i\Sp(V_{b_i})
  =\overline{\rho(\pi_1(U^r,b))}^{\,\mathrm{Zar},\circ}
  \subseteq \operatorname{MT}(V)^{\mathrm{der}}
  \subseteq \operatorname{Hg}(V)
  \subseteq \prod_i\Sp(V_{b_i}).
\]
The middle inclusion follows since the quotient by the circle
envelope is generated by the weight homotheties. Passing to a
connected finite cover if required to define a correspondence has
no effect on this calculation. A finite-index subgroup has closure
with the same identity component, by the finite coset covering.

For the very general qualifier, apply \cite[Theorem 1.1]{CDK} to
all tensor constructions with duals and Tate twists of weight zero,
using the torsion-free integral lattices. A rational Hodge tensor can
be scaled into its lattice. There are countably many constructions and
norm bounds. For each bound the locus of pairs consisting
of a base point and a bounded integral Hodge class is finite over
the base by that theorem. Components dominating the base contribute
only generic tensors. Indeed on a simply connected ball in the
base the local system is constant, and a flat section of type
$(0,0)$ on a nonempty open set has that type everywhere on the
ball by the identity theorem for its projection modulo $F^0$ and
complex conjugation. Continuing along paths gives the same assertion
on the universal cover. The remaining components have proper
closed algebraic image by finiteness. Their countable union suffices. These tensors detect a
drop of group since the stabilizer of all Hodge tensors is the
Mumford--Tate group. Alternatively any drop here gives one of the
explicit tensors of Lemma~\ref{hd:cubic} or
Theorem~\ref{hd:all}. For the cycle assertions use the argument for
$(1)\Rightarrow(4)$ there, which needs only complex Hodge
structures and algebraic correspondences. This argument
does not locate a prescribed rational tuple outside the exceptional set.

To make the uniformity in the powers explicit, remove the diagonals
$t_i=t_j$ as well. On any remaining tuple the same group acts on
all copies of a given $V_{t_i}$. In a tensor component with $k_i$
such copies the mirror contribution is
\[
 \bigotimes_i\big(V_{t_i}^{\otimes k_i}\big)^{\Sp(V_{t_i})}.
\]
It vanishes if any $k_i$ is odd and is generated by complete
matchings otherwise. The weight argument in Step~3 of
Theorem~\ref{hd:all} separates the abelian sources from these
groups. Thus one countable exceptional set works for every choice
of multiplicities and every codimension.
\label{idx:en1}\end{proof}

\section{Hodge classes at prescribed parameters}\label{hd:section}

Let $S\subset\Q\setminus\{0,1\}$ be finite. For $t\in S$ write
\[
 V_t=H^3(W_t(\C),\Q),\qquad
 H^3(D_t(\C),\Q)=V_t\oplus M_t ,
\]
using the splitting \ref{in:geom} for the originals. We may include
the Fermat fibres $D_0,W_0$ separately. In this section a \emph{product}
is any finite product of these threefolds. A slot is one factor of that
product. A non-Fermat slot has one copy of $V_t$ in its middle degree.
The other possible middle summands are the $M_t$ and the middle groups
of the Fermat fibres. We call these the auxiliary summands. The $M_t(1)$
are sums of weight-one Hodge structures of abelian varieties. The Fermat
summands are of CM type. Whenever auxiliary summands
occur, we use \ref{in:aux} in the appropriate realization.
The nonzero mirror assertions need no such inputs.

Write $\operatorname{Hg}$ for the smallest rational algebraic group
containing the simultaneous Hodge circle, acting by $z^{p-q}$ on type
$(p,q)$. It is connected and reductive by polarizability. A Hodge morphism
between two structures of the same weight is a rational linear map preserving
the Hodge filtration, equivalently an intertwiner for this circle.
Set
\[
 D_S=\prod_{t\in S}\Sp(V_t),\qquad
 \mathcal H_S=\operatorname{Hg}\Bigl(\bigoplus_{t\in S}V_t\Bigr)
 \ \subseteq\ D_S .
\]
We first describe the arithmetic input that makes the Hodge question
particularly sharp.

\begin{prop}[Algebraic and absolute classes]\label{hd:absolute}
Fix the finite set $S$ and a prime $\ell$ for which
$\mathsf A_\ell$ holds. Let $X$ be any product as above, defined
over a number field $k$, and let $0\le a\le\dim X$. Put
$H_B=H^{2a}(X(\C),\Q(a))$ and identify $H_B\otimes\Q_\ell$ with
$H^{2a}_{\rm et}(X_{\overline\Q},\Q_\ell(a))$ by comparison.
For every finite $K/k$ in $\overline\Q$ write
$G_K=\operatorname{Gal}(\overline\Q/K)$. Then
\[
 \begin{aligned}
 A_B:=\operatorname{im}\operatorname{cl}^a_{X_\C,\Q}
 &=\{v\in H_B\mid v\text{ is absolutely Hodge}\}\\
 &=\{v\in H_B\mid v_\ell\in (H_B\otimes\Q_\ell)^{G_K}
                                \text{ for some }K/k\},\\
 A_B\otimes\Q_\ell
 &=\bigcup_{[K:k]<\infty}(H_B\otimes\Q_\ell)^{G_K}.
 \end{aligned}
\]
In particular every projection of an algebraic class to the indicated
tensor summands is invariant under $D_S$ acting trivially on the
auxiliary summands.
\end{prop}

\begin{proof}\label{proof:loc2}\phantomsection\label{idx:st2}
\emph{Step 1. From cycles to finite orbits.}
Use absolute Hodge classes with compatible realizations in the sense
of \cite[definitions after Remark 2.10]{Deligne}. The comparison
with the Betti realization fixes the meaning of $v_\ell$ and includes
the twist. Cycle classes are absolute by functoriality of the cycle
maps under change of field. To obtain finite orbit, the definition
for arbitrary algebraically closed fields first places a given
absolute class over an algebraically closed subfield of $\C$ of
finite transcendence degree containing $\overline\Q$.
Proposition~2.9(a) of \cite{Deligne} descends the class on the fixed
variety to $\overline\Q$. Apply Proposition~2.9(b) there with
$k=\overline\Q$ and $k_0$ a number field of definition of the
variety. The action on these absolute classes factors through a
finite quotient, hence so does the action on the indicated
$\ell$-adic vector. More explicitly, with $k'$ the algebraically
closed field of finite transcendence degree and $X_0$ the model
over $k_0$, the base-change isomorphism of absolute classes is
\[
 C^a_{\rm AH}(X_{0,\overline\Q})\xrightarrow{\;\sim\;}
 C^a_{\rm AH}(X_{0,k'}).
\]
Take the inverse image of the given compatible class here.
If $\Gamma'$ is the kernel of the finite action on the left, the
$\ell$-adic projection of that inverse image is fixed by $\Gamma'$.
The projection agrees with $v_\ell$ under base change because
comparison and the projection to a realization commute with the
chosen inclusions of fields. In particular no action on a
transcendental field of coefficients is needed.

For later integral applications one can also descend the class of
a complex cycle directly. For each component choose a finitely
generated $\overline\Q$-subalgebra of $\C$ carrying its equations in
the fixed projective variety. After localization the base is smooth
and geometrically integral, and the closure is flat of the prescribed
relative dimension. Its base change to $\C$ is connected and the
relative cycle class restricts on every fibre to the class of the
corresponding cycle by compatibility of cycle classes with the fibre
Gysin map. In the constant family these restrictions are equal,
because inclusions at two points joined by a path are homotopic.
Indeed write $S'$ for this smooth complex base, $\mathcal Z$ for
the relative cycle and $\iota_b:X_\C\to X_\C\times S'$ for the
inclusion at $b$. The constant family gives
\[
 \operatorname{cl}_{\Z}(\mathcal Z_b)
  =\iota_b^*\operatorname{cl}_{\Z}(\mathcal Z)
  =\iota_{b'}^*\operatorname{cl}_{\Z}(\mathcal Z)
  =\operatorname{cl}_{\Z}(\mathcal Z_{b'})
       \quad\text{in }H^{2a}(X(\C),\Z(a)).
\]
The outer equalities use compatibility with the regular fibre
embedding \cite[Chs.~6 and~19]{Ful}. Flatness over $S'$ identifies
the refined intersection with the ordinary fibre cycle.
One point is the original complex point and another can be taken over
$\overline\Q$ by the Nullstellensatz. Its cycle is defined over a
finite extension. This argument preserves integral coefficients.

\emph{Step 2. Isolating the independent symplectic actions.}
Conversely suppose $v_\ell$ has finite orbit. Its stabilizer is closed,
and finite index makes it open. Its Zariski closure contains the identity
component of the arithmetic group, since finitely many translates
cover the group and this component is irreducible. Adjoin the abelian
sources and the Tate
line and pass to a finite extension over which all the correspondences
and endomorphisms used are defined. The connected arithmetic group is
reductive, since it projects onto reductive groups on either side
and its unipotent radical has trivial image in each. Each simple ideal
mapping onto a mirror $\mathfrak{sp}_4$ acts trivially on the abelian
sources. Indeed the CM sources have commutative connected image and
the real multiplication action splits each surface into two planes over
$\overline{\Q}_\ell$. The two idempotents of
$E\otimes\overline{\Q}_\ell$ have equal rank two, computed in Betti
cohomology and transported by comparison. Each acts on a stable
subspace. A nonzero homomorphism from $\mathfrak{sp}_4$ to
$\mathfrak{gl}_2$ would be injective by simplicity, impossible by
dimensions $10>4$. To see why this gives simultaneous independent actions, write
$\mathfrak g$ for the Lie algebra of the connected joint closure
over $\overline{\Q}_\ell$. The projections give a surjection
\[
 [\mathfrak g,\mathfrak g]=\bigoplus_\alpha\mathfrak s_\alpha
 \ \longrightarrow\ \bigoplus_{t\in S}\mathfrak{sp}(V_{t,\overline\Q_\ell})
\]
by $\mathsf A_\ell$, with $\mathfrak s_\alpha$ simple.
The image of any one ideal is an ideal of the full target by
surjectivity. If nonzero it is simple and equals one summand.
Two distinct ideals cannot have the same nonzero image, since
they commute. Each target summand therefore comes from its own
ideal, which acts trivially on the auxiliary representations by
the preceding argument and on the Tate line by perfectness.
Thus the Lie algebra contains their direct sum with zero
projection on the remaining factors. In characteristic
zero the corresponding connected product $D_S$ lies in the group,
as can be checked on its intersection with $D_S$ by dimension.
These inclusions descend to $\Q_\ell$. This proves the last assertion
since the K\"unneth projections and the displayed direct summands
commute with the action after finite extension.

\emph{Step 3. Algebraic generators and descent of coefficients.}
By the first fundamental theorem for the symplectic group
\cite[Theorem 2.2]{RW}, invariants in powers of the standard modules are spanned
by pairings. These are the middle components of diagonals, obtained
by subtracting exterior products of dual rational even bases.
The inverse pairing is a tensor in $V_t^{\otimes2}(3)$ after the
twist. The sign depends only on the order of the two odd factors
in the K\"unneth identification. Thus its algebraicity follows from
that of the middle diagonal, also on original factors by
\ref{in:geom}. Arrange the tensor coordinates by label and select a
basis from the spanning matchings at each label. Each basis element
is fixed after finite extension, with its twist, and so are the
chosen even basis classes. Uniqueness of coefficients in this basis
forces each remaining coefficient of a fixed vector to be fixed by
the same open group. These are precisely auxiliary potential Tate
tensors with the remaining twists. They are algebraic by
\ref{in:aux}.
To specify the coefficient argument, fix a K\"unneth summand with
even positions of degrees $2e_i$, with $m_t$ middle positions of
label $t$ assigned to $V_t$, and with $j$ auxiliary middle positions.
Then $2a=2\sum_i e_i+3(\sum_t m_t+j)$. If some $m_t$ is odd,
$-1$ on that factor forces the component to vanish. Otherwise $j$
is even, and after extracting the even basis coefficients the
invariant part is
\[
 \bigotimes_{t\in S}
 \left(V_{t,\ell}^{\otimes m_t}(3m_t/2)\right)^{\Sp(V_{t,\ell})}
       \ \otimes\ 
 \left(\bigotimes_{\nu=1}^j A_{\nu,\ell}\right)(3j/2)
\]
for auxiliary summands $A_{\nu,\ell}$. If $b_\alpha$ is a basis of
the first tensor product consisting of products of chosen matchings
and $v=\sum_\alpha b_\alpha\otimes w_\alpha$, choose an open subgroup
fixing $v$ and all $b_\alpha$. Applying the coordinate functional
$b_\beta^\vee$ to
$\sum_\alpha b_\alpha\otimes(\sigma w_\alpha-w_\alpha)=0$
gives $\sigma w_\beta=w_\beta$. This computation is made after the
twists are distributed, so no residual cyclotomic character remains.
The remaining coefficients belong to the auxiliary cycle image.
Indeed choose a common field of definition for the finitely many
correspondences in \ref{in:geom}. The inclusion and retraction on
the auxiliary summands are then equivariant over that field. By
\ref{in:aux}, each $w_\beta$ lifts to a linear combination of
algebraic classes on the sources. Applying the retraction and taking
exterior products with the classes $b_\beta$ and the even classes
places $v$ in $A_B\otimes\Q_\ell$.
This procedure uses only finitely many extensions since the sum is
finite. In particular it applies before imposing any rationality on
the coordinates of $v$.
Conversely, any linear combination of algebraic classes is fixed
by a common open subgroup by Step~1. This proves the equality
over $\Q_\ell$. To recover the rational assertion, tensor the
inclusion $A_B\subset H_B$ with $\Q_\ell$. Exactness gives
\[
 0\longrightarrow A_B\otimes\Q_\ell
 \longrightarrow H_B\otimes\Q_\ell
 \longrightarrow (H_B/A_B)\otimes\Q_\ell\longrightarrow0.
\]
A rational vector of finite orbit maps to zero in the last term.
Since $H_B/A_B$ injects into its scalar extension, the original
vector belongs to $A_B$.
\label{idx:en2}\end{proof}

\subsection{Three obstructions in rank four}

For a rational polarized Hodge structure $V$ with successive Hodge numbers
$(1,1,1,1)$ in weight three, let $\mathcal F(V)$ denote the complete
flag $F^3\subset F^2\subset F^1$ in $V_\C$. A twisted cubic in
$\mathbf P(V)$ is the projective image of the degree-three Veronese map
up to a change of coordinates over $\C$. Its osculating flag at a point
consists of the point, its tangent line and its osculating plane, expressed
as vector subspaces of dimensions $1,2,3$.

\begin{lem}[The exceptional case with scalar endomorphisms]\label{hd:cubic}
Let $V$ be a polarizable rational Hodge structure of weight three
with $h^{3-j,j}=1$ for $0\le j\le3$ and with no other Hodge numbers.
Fix a polarization and assume $\operatorname{End}_{\rm HS}(V)=\Q$.
Exactly one of the following alternatives occurs.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\operatorname{Hg}(V)=\Sp(V)$.
\item There is a complex elliptic curve $A$ without CM and an
isomorphism $V\simeq\operatorname{Sym}^3 U$ of rational Hodge
structures, with $U=H^1(A,\Q)$. Under this identification
$\operatorname{Hg}(V)=\operatorname{Sym}^3(\mathrm{SL}(U))$.
\end{enumerate}
Alternative \textup{(ii)} holds precisely when $\mathcal F(V)$
is the osculating flag at a complex point of a twisted cubic
defined over $\Q$. Moreover
\[
 \dim_\Q\big((\operatorname{Sym}^4 V)(6)\big)_{\Q}^{(0,0)}
   =\begin{cases}0&\text{in case \textup{(i)}},\\
                   1&\text{in case \textup{(ii)}}.
     \end{cases}
\]
In case \textup{(ii)} the polarized discriminant spans this line.
\end{lem}

\begin{proof}\label{proof:loc3}\phantomsection\label{idx:st3}
A rational endomorphism commutes with the Hodge circle if and only
if it commutes with its rational algebraic envelope. Commutants
commute with extension of scalars by linear equations. Complete
reducibility therefore implies absolute irreducibility, since any
proper summand over $\C$ would give a nonscalar projection.
The connected centre acts by scalars, and scalar symplectic matrices
are finite. Hence the group is semisimple.

Apply the classification of complex simple Lie algebras and
highest-weight theory to its faithful Lie algebra action, as in
\cite[Lectures 11--16 and 21--24]{FH}. Every
simple ideal acts nontrivially and the dimensions of its irreducible
tensor factors multiply to four. Two ideals would have to act by
two-dimensional representations, necessarily the standards of
$\mathfrak{sl}_2$ since each embeds into the traceless endomorphisms
of its plane. The product of the two invariant alternating forms is
symmetric, and by Schur's lemma spans all invariant bilinear forms,
contrary to polarization. For one simple ideal the rank is at most
two by inclusion of maximal tori in $\Sp_4$. In type $A_2$ the Weyl
dimension formula $(a+1)(b+1)(a+b+2)/2$ omits four for
$a,b\ge0$. The dimension of $G_2$ is $14>10$. Type $B_2=C_2$ gives
all of $\mathfrak{sp}_4$ by dimension, hence all of $\Sp_4$ by
connectedness. Type $A_1$ acts by the third symmetric power.

In the last case the unique closed orbit on $\mathbf P(V_\C)$ consists
of the cubes of linear forms. This orbit is closed as the image
of the projective line. Given any nonzero cubic, choose coordinates
so that the coefficient of $X^3$ is nonzero and apply
$\mathrm{diag}(a,a^{-1})$ as $a\to\infty$ to obtain $[X^3]$ in its
orbit closure. Every automorphism of $\C$ over $\Q$ preserves the
group and hence the unique closed orbit. Its homogeneous ideal in
each degree is invariant, so row reduction in the monomial basis
descends that ideal to $\Q$. Denote the resulting curve by $C$.
The line bundle $\mathcal O_C(1)\otimes\omega_C$ has degree one.
The space of global sections over $\Q$ has dimension two by Riemann--Roch, since
the Serre dual bundle has negative degree. A nonzero section has a
rational effective divisor of degree one, a rational point.
Consequently $C\simeq\PP^1_\Q$. The restriction of linear forms to
$C$ is injective by nondegeneracy and hence bijective since both
spaces have dimension four. Dualizing this rational complete cubic
system gives $V=\operatorname{Sym}^3 U$ over $\Q$ for a rational
two-space $U$.

The identity component of the projective stabilizer of $C$ is
$\mathrm{PGL}(U)$, since every automorphism of $\PP^1$ acts on the
complete system and a projective map fixing $C$ pointwise fixes
a projective frame. The derived group of the linear stabilizer is
therefore the image of $\mathrm{SL}(U)$ under the cubic. The Hodge
group, semisimple of dimension three, is that image. The central
element $-1$ acts by $-1$, so this is a faithful copy of
$\mathrm{SL}(U)$. The lifted circle has weights $m,-m$ and its
cube has weights $3m,m,-m,-3m$, forcing $|m|=1$. This defines
a weight-one structure, polarized by choosing the sign of a rational
area form. A lattice gives an elliptic curve up to isogeny. CM would
make the group a torus.

The flag on the cube at $[u^3]$ is given by
$\langle u^3\rangle\subset u^2U_\C\subset u\operatorname{Sym}^2 U_\C$.
For an independent vector $w$, the derivatives of
$c(x)=(u+xw)^3$ at zero are
\[
 c(0)=u^3,\qquad c'(0)=3u^2w,\qquad
 c''(0)=6uw^2,\qquad c^{(3)}(0)=6w^3.
\]
The determinant of these four columns in the ordered monomial
basis is $108$. Their first three successive spans therefore give
the indicated osculation, with no inflectional degeneracy.
Conversely any rational twisted cubic has the rational parametrization
just proved. The given flag and its conjugate are opposite, so their
points arise from distinct conjugate lines $L,\overline L$ in
$U_\C$. Taking $U^{1,0}=L$ gives the $(3-j,j)$ line
$L^{3-j}\overline L^{\,j}$ for each $j$, as read from the intersections
of opposite flags. This proves the converse since the resulting Hodge
group is contained in the cubic image and the scalar commutant
excludes CM.

More explicitly, in the basis $u^{3-i}\bar u^i$ with $u$ a
generator of $L$, the two filtrations give
\[
 F^{3-j}=\langle u^{3-i}\bar u^i\mid i\le j\rangle,\qquad
 \overline{F^j}=\langle u^{3-i}\bar u^i\mid i\ge j\rangle.
\]
Their intersection is precisely the single monomial line already
specified. Its weight is $3-2j$. Thus the reconstructed circle on
the rational cube agrees with the original circle on all of $V$.

Finally for the cubic $aX^3+bX^2Y+cXY^2+dY^3$ the discriminant is
\[
 b^2c^2-4ac^3-4b^3d-27a^2d^2+18abcd .
\]
It is a nonzero invariant quartic since on a product of three linear
forms it is the product of the squared pairwise determinants.
The symmetric multilinear form obtained from it gives, via cup duality, a class in
$\operatorname{Sym}^4 V(6)$. The Clebsch--Gordan decomposition of
$V^{\otimes 2}$ has the four distinct summands
$\operatorname{Sym}^j U$ for $j=0,2,4,6$ as $\mathrm{SL}_2$-modules.
Indeed the square of $x^3+x+x^{-1}+x^{-3}$ equals the sum of their
characters $\sum_{i=0}^j x^{j-2i}$. By self-duality and Schur's lemma
the fourth tensor therefore has four invariants. Three independent
pairings
already occur for $\Sp_4$, as one sees by evaluating on two symplectic
pairs in the three orders corresponding to the matchings. All three
vanish upon full symmetrization. This leaves exactly the discriminant
line in the exceptional case.

To track the twist, write $\mathcal D$ for the discriminant and
polarize by
\[
 d(v_1,\ldots,v_4)=\frac1{4!}[x_1x_2x_3x_4]\,
                 \mathcal D\left(\sum_i x_i v_i\right).
\]
This rational form is symmetric and $d(v,v,v,v)=\mathcal D(v)$.
It is circle invariant. As an element of $(\operatorname{Sym}^4
V^\vee)(-6)$ it has weight zero, hence type $(0,0)$. The
polarization $V^\vee\simeq V(3)$ turns the twist into $12-6=6$,
as asserted.
\label{idx:en3}\end{proof}

\begin{thm}[All powers at a fixed list of parameters]\label{hd:all}
Let $S\subset\Q\setminus\{0,1\}$ be finite. The following two
conditions are equivalent without any arithmetic assumption.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item The joint Hodge group is $\mathcal H_S=D_S$.
\item For each $t\in S$ the flag $\mathcal F(V_t)$ is not the
osculating flag of any twisted cubic over $\Q$, and
\[
  \operatorname{End}_{\rm HS}(V_t)=\Q\,\mathrm{id}\quad(t\in S),
  \qquad \operatorname{Hom}_{\rm HS}(V_s,V_t)=0\quad(s\ne t).
\]
\end{enumerate}
Assume now $\mathsf A_\ell$ for one prime $\ell$. Each of the next
four conditions is equivalent to \textup{(1)}.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*,start=3]
\item For all $m_t\ge0$ and all $a$, the map
$\operatorname{cl}^a_{X,\Q}$ is onto for $X=\prod_{t\in S} W_t^{m_t}$.
\item The same surjectivity holds for every product
\[
 X=D_0^{u}\times W_0^{v}\times
          \prod_{t\in S}(W_t^{m_t}\times D_t^{n_t}),
 \qquad u,v,m_t,n_t\in\Z_{\ge0}.
\]
It suffices to require this only for $u=v=0$ and all $m_t=0$.
\item For each rational tensor of type $(0,0)$ in any of the spaces
\[
 (V_s\otimes V_t)(3)\quad(s,t\in S,\ \text{including }s=t),
 \qquad(\operatorname{Sym}^4 V_t)(6)\quad(t\in S),
\]
its $\ell$-adic realization has finite Galois orbit.
\item For $V_S=\bigoplus_{t\in S}V_t$, let $\rho_{S,\ell}$ denote
the Galois representation on its $\ell$-adic realization. Under
comparison the following equality holds for a number field $k$ of
definition and therefore for every such $k$.
\[
 \overline{\rho_{S,\ell}(G_k)}^{\,\mathrm{Zar},\circ}
       =\operatorname{MT}(V_S)_{\Q_\ell}.
\]
\end{enumerate}
For the split non-Fermat mirrors one can replace $\Q$ by $\Z$
in \textup{(3)}. If $\mathsf A_\ell$ holds at every prime,
\textup{(6)} at one prime is equivalent to \textup{(6)} at every
prime.
\end{thm}

\begin{proof}\label{proof:loc4}\phantomsection\label{idx:st4}
\label{proof:test}
We prove $(2)\Rightarrow(1)\Rightarrow(2)$ by Hodge theory, then
$(1)\Rightarrow(4)\Rightarrow(3)$ without the arithmetic input, then
$(3)\Rightarrow(5)$, $(4)\Rightarrow(5)$ and $(5)\Rightarrow(2)$ with
Proposition~\ref{hd:absolute}, and finally $(1)\Leftrightarrow(6)$ and
the integral statement. Write
$\mathfrak h=\operatorname{Lie}(\mathcal H_S)\subseteq
\bigoplus_{t\in S}\mathfrak{sp}(V_t)$.

\emph{Step 1. $(2)\Rightarrow(1)$.}
By Lemma~\ref{hd:cubic}, (2) gives surjectivity of $\mathfrak h$ onto
each $\mathfrak{sp}(V_t)$. The radical of $\mathfrak h$ maps to zero
in every simple projection, and $\mathfrak h$ acts faithfully, so
$\mathfrak h$ is semisimple. Decompose
$\mathfrak h\otimes\C=\bigoplus_\beta\mathfrak a_\beta$ into simple
ideals. The images of the $\mathfrak a_\beta$ in
$\mathfrak{sp}(V_t)\otimes\C$ are commuting ideals whose sum is the
whole simple algebra. Exactly one is nonzero, it fills the target,
and the kernel of the projection on that $\mathfrak a_\beta$ is zero.
Every $\mathfrak a_\beta$ has a nonzero projection somewhere by
faithfulness. Hence
\[
 \mathfrak h=\bigoplus_{t\in S}\mathfrak{sp}(V_t)
 \quad\Longleftrightarrow\quad
 \text{no }\mathfrak a_\beta\text{ projects isomorphically to two
 distinct factors }s\ne t .
\]
Suppose $\mathfrak a_\beta$ does, giving an isomorphism
$\mathfrak{sp}(V_s)\otimes\C\simeq\mathfrak{sp}(V_t)\otimes\C$
compatible with the two projections of $\mathfrak h\otimes\C$. In
type $C_2$ the Dynkin diagram has no automorphism, so every complex
Lie algebra automorphism is inner. The isomorphism therefore
identifies the two standard representations: there is a nonzero
$T\colon V_s\otimes\C\to V_t\otimes\C$ with $TX_s=X_tT$ for all
$X=(X_v)_{v\in S}\in\mathfrak h\otimes\C$. For a rational basis
$X^{(i)}$ of $\mathfrak h$ this is the rational linear system
\[
 \left((X_s^{(i)})^{\mathsf t}\otimes I_4-
               I_4\otimes X_t^{(i)}\right)\operatorname{vec}(T)=0
                 \quad\text{for every } i ,
\]
where $\operatorname{vec}(T)$ stacks the columns of $T$. The rank of
the concatenated matrix is unchanged by extension from $\Q$ to $\C$,
as it is detected by minors. Thus there is a nonzero rational
solution $T$. It is invertible, since its kernel and image are stable
for the two surjective projections. By connectedness $T$ commutes
with $\mathcal H_S$, hence with the Hodge circle. It is a nonzero
element of $\operatorname{Hom}_{\rm HS}(V_s,V_t)$, contrary to (2).

\emph{Step 2. $(1)\Rightarrow(2)$.}
On the standard representation of $\Sp(V_t)$ Schur's lemma
gives the scalar commutant. For $s\ne t$ the element acting by
$-I$ on $V_s$ and $I$ on all other factors carries every
intertwiner $T:V_s\to V_t$ to $-T$. Hence an invariant $T$ is zero.
Lemma~\ref{hd:cubic} now excludes the osculating flag in each factor.

\emph{Step 3. $(1)\Rightarrow(4)\Rightarrow(3)$.}
Adjoin to $\bigoplus_tV_t$ the weight-one abelian sources of the
auxiliary summands and the CM sources of the Fermat pieces, and let
$\mathfrak g$ be the Lie algebra of the joint circle envelope. It is
reductive, as for any direct sum of polarizable pure structures:
a rational circle-stable subspace has a circle-stable complement,
namely its orthogonal for the sum of the polarization forms, with
signs chosen so that pairing against the Weil operator is positive
definite. This works for weights one and three since both forms are
alternating. The adjoint action of the circle preserves each simple
ideal of $\mathfrak g$. Let $\mathfrak a$ be a simple ideal mapping
onto $\mathfrak{sp}(V_t)$. If $\mathfrak a$ acted nontrivially on a
weight-one source $U$, it would embed the adjoint module of that
mirror in $\operatorname{End}(U)$ equivariantly for the circle. But
\begin{align*}
 \mathfrak{sp}(V_t)\simeq\operatorname{Sym}^2V_t(3)
 &\ \text{ has circle weight }6\text{ on }(V_t^{3,0})^{\otimes2},\\
 \operatorname{End}(U)&\ \text{ has only the circle weights }0,\ 2,\ -2 .
\end{align*}
Tori admit no such ideal either. Hence $\mathfrak g$ contains
$\bigoplus_t\mathfrak{sp}(V_t)$ acting on the mirror summands and
trivially on the auxiliary ones. The first fundamental theorem for
the symplectic group now pairs equal mirror labels, leaving only
Hodge classes on the auxiliary part. The pairings are middle
diagonals transported by the given correspondences, and the
auxiliary and even classes are algebraic by \ref{in:aux} and
\ref{in:geom}. This proves (4), and (3) is a special case. The
arithmetic input has not been used.

\emph{Step 4. $(3)\Rightarrow(5)$ and $(4)\Rightarrow(5)$.}
The test spaces in (5) occur in degree six on products of two slots
and in degree twelve on fourth powers. They occur equally in
products of originals by the algebraic splitting \ref{in:geom}.
More explicitly, let $u_t:V_t\to H^3(D_t)$ be graph pullback
and $r_t=125^{-1}v_t$ the normalized trace, in the notation of
Section~\ref{sec:inputs}. For a tensor $w$ on $k=2$ or $4$ positions,
the two exterior products of these maps satisfy
\[
 \left(\bigotimes_{j=1}^k r_{t_j}\right)
 \left(\bigotimes_{j=1}^k u_{t_j}\right) w=w.
\]
The maps preserve Hodge type. Surjectivity for originals alone
therefore gives an algebraic representative for $w$ by pushing
the representative of its image back through the retraction.
Surjectivity for mirrors gives this directly. In both cases
Proposition~\ref{hd:absolute} gives the required finite orbit.

\emph{Step 5. $(5)\Rightarrow(2)$.}
Cup duality gives
$(V_s\otimes V_t)(3)=\operatorname{Hom}(V_s,V_t)$, taking rational
vectors of type $(0,0)$ to Hodge morphisms. By
Proposition~\ref{hd:absolute} a finite-orbit vector is invariant
under $D_S$, which allows only the scalar pairing for equal labels
and zero for distinct labels. This gives the first and third
conditions in (2). For the cubic condition consider the correspondence
on $W_t^4$
\[
 e=\frac1{24}\sum_{\sigma\in\mathfrak S_4}
    \operatorname{sgn}(\sigma)\,\Gamma_\sigma
            \circ \pi_3^{\boxtimes4},
\]
where $\pi_3$ is the middle projector and $\Gamma_\sigma$ permutes
the four geometric factors. A geometric transposition of two odd
factors is the ordinary transposition of tensors times
$(-1)^{3\cdot3}$, so $e$ acts on $V_t^{\otimes4}$ as the ordinary
symmetrizer, with image $\operatorname{Sym}^4V_t$. If $b$ is a
matching tensor and $\rho$ swaps the two ends of one of its pairs,
then $\rho b=-b$ as ordinary tensors, hence
\[
 eb=e\rho b=-eb,\qquad eb=0 .
\]
By the first fundamental theorem the $\Sp(V_t)$-invariants of
$V_t^{\otimes4}$ are spanned by matchings, so
$\operatorname{Sym}^4V_t$ contains no nonzero invariant. Under (5)
and Proposition~\ref{hd:absolute} every rational Hodge vector of
$\operatorname{Sym}^4V_t(6)$ is such an invariant and therefore
vanishes. This excludes the discriminant line of
Lemma~\ref{hd:cubic}, and (2) follows.

\emph{Step 6. $(1)\Leftrightarrow(6)$.}
For nonempty $S$ the positive real scalars in the Deligne torus act
with the common nonzero weight three and generate the scalar torus.
Together with the circle they generate the Mumford--Tate group, so
\[
 \operatorname{MT}\Big(\bigoplus_{t\in S}V_t\Big)
     =\mathbf G_m\cdot\mathcal H_S,\qquad
 \operatorname{MT}^{\rm der}=\mathcal H_S^{\rm der}.
\]
Over an algebraic closure a tuple of similitudes with common
multiplier is a scalar times an element of $D_S$, by taking a square
root of the multiplier. The derived group of the group in
$\mathsf A_\ell$ is therefore $D_S$. If (6) holds, then
\[
 D_S=\mathcal H_S^{\rm der}\subseteq\mathcal H_S\subseteq D_S ,
\]
which is (1). Conversely (1) gives
$\operatorname{MT}\otimes\Q_\ell=\mathbf G_m\cdot D_S$, the group of
$\mathsf A_\ell$, by extension of scalars. For empty $S$ the mirror
tests are vacuous. The last sentence of the theorem follows, since
(1) does not involve the prime.

\emph{Step 7. The integral claim.}
By \ref{in:int} the integral K\"unneth lattice of a product of split
non-Fermat mirrors is torsion free and decomposes in the even dual
bases, and at each label the span of the matching tensors is
saturated. A saturated sublattice of a finite free $\Z$-module is a
direct summand, and a tensor product of direct summands is a direct
summand. Under (1) every integral class in the rational invariant
space is therefore an integral combination of matching cycles times
even basis cycles. Conversely rational classes become integral after
clearing denominators. This proves the equivalences of
Theorem~\ref{main:test}.
\label{idx:en4}\end{proof}

\subsection{A criterion for one product}

An exceptional symmetric cube need not obstruct all products in which
it occurs. Distinct copies of an original threefold can supply the
weight-one tensors needed to detect it. The next criterion accounts for
that possibility.

\begin{thm}[Counting available slots]\label{hd:slots}
Let $X$ be a finite product of the indicated originals and mirrors,
possibly including Fermat factors. Write $m_t$ for the total number
of factors with parameter $t$, and $n_t$ for the number among them
of type $D_t$. Put $S=\{t\ne0\mid m_t>0\}$. Assume $\mathsf A_\ell$
for $S$ at one prime and
$\operatorname{End}_{\rm HS}(V_t)=\Q$ for every $t\in S$.
Let $C\subset S$ consist of the indices of type \textup{(ii)}
in Lemma~\ref{hd:cubic}. For $t\in C$ choose
$V_t\simeq\operatorname{Sym}^3 U_t$ and define
\[
 c_t=\sum_{\substack{s\in S,\ s\ne t\\
      \operatorname{Hom}_{\rm HS}(U_t,M_s(1))\ne0}} n_s .
\]
Thus each eligible original factor contributes one, independently
of the multiplicity of $U_t$ inside its middle cohomology.
The maps $\operatorname{cl}^a_{X,\Q}$ are surjective for every $a$
if and only if
\[
 \operatorname{Hom}_{\rm HS}(V_s,V_t)=0\quad(s,t\in S,\ s\ne t),
 \qquad m_t+c_t\le3\quad(t\in C).
\]
For a product of mirrors with $m_t\ge2$ for all $t\in S$, scalar
endomorphisms are themselves necessary. In this case the complete
criterion consists of scalar endomorphisms, the displayed vanishing,
and the implication $m_t\ge4\Rightarrow t\notin C$.
\end{thm}

\begin{proof}\label{proof:loc5}\phantomsection\label{idx:st5}
Extra endomorphisms for any $m_t\ge2$, or a nonzero cross Hom, give a
forbidden two-slot tensor by Proposition~\ref{hd:absolute}. Assume the
Hom condition and scalar endomorphisms. The same Lie algebra argument
as above separates all the full symplectic factors. It also separates
distinct cube groups from one another, since a common $\mathfrak{sl}_2$
would identify the two third symmetric powers.

Adjoin the planes $U_t$ themselves. The inverse of the faithful
cubic representation on its image makes each plane a rational
representation of the joint Hodge group. The enlarged circle
envelope is the graph of these representations. For each cube index
the simple ideal projecting onto $\mathfrak{sl}(U_t)$ is rational,
being the Killing-orthogonal complement of the kernel in the
semisimple derived algebra. It is split by this projection. For the
auxiliary weight-one sum $A$ put
\[
 B_j=\operatorname{Hom}_{\mathfrak{sl}(U_t)}
                (\operatorname{Sym}^j U_t,A).
\]
This is a rational space, stable under conjugation by the circle
which normalizes the ideal. Evaluation identifies the corresponding
isotypic summand with $\operatorname{Sym}^j U_t\otimes B_j$, as may
be checked over $\C$. The identification is equivariant for the circle.
Its weights on the first factor range from $-j$ to $j$, so the
weight-one restriction forces $j\le1$, with circle weight zero on
$B_1$. Indeed each weight $m$ on $B_j$ would produce the two
weights $m+j,m-j$ on $A$, both in $\{-1,1\}$. For $j=1$ every
rational vector of $B_1$ is therefore a Hodge map. Conversely a Hodge
map intertwines the joint envelope by its rationality, so every copy
of $U_t$ is counted. Distinct cube ideals cannot both act on this
same isotypic part, since the circle is trivial on $B_1$ and its
rational envelope acts trivially there. The corresponding ideal
also acts trivially on the CM part.

In a K\"unneth summand using $r>0$ copies of $V_t$ and $k$ auxiliary
copies of $U_t$ up to twists, one has $r+k\le m_t+c_t$. Indeed
the $D_t$ slots supplying $U_t$ leave at most $m_t-r$ places for
this purpose, and each other eligible original supplies at most one
tensor position. The multiplicity in a single direct sum makes no
difference. For example, if $j$ copies of $U_t$ occur at one
position, the corresponding representation is $U_t\otimes\Q^j$,
with central character $-1$, regardless of $j$. It follows that
the central element $-I\in\mathrm{SL}(U_t)$ acts on a chosen
summand by $(-1)^{3r+k}=(-1)^{r+k}$. With $0<r+k\le3$, invariance
forces $r+k=2$. The two possibilities give
\[
 \begin{aligned}
 (S_3\otimes S_1)^{\mathrm{SL}_2}
    &=(S_4\oplus S_2)^{\mathrm{SL}_2}=0,\\
 (S_3\otimes S_3)^{\mathrm{SL}_2}
    &=(S_6\oplus S_4\oplus S_2\oplus S_0)^{\mathrm{SL}_2}=S_0,
 \end{aligned}
\]
where $S_j=\operatorname{Sym}^j U_t$. The copy of $S_0$ is the
polarization pairing. Hence under the stated bounds all mirror
factors again
contribute only their diagonal tensors. The remaining auxiliary
tensors must be Hodge and are algebraic.

Conversely suppose $m_t+c_t\ge4$. If $m_t\ge4$, use the
discriminant on four slots. Otherwise take $r=m_t$ and $k=4-r$
auxiliary slots from the counted $D_s$. Write $S_j=\operatorname{Sym}^j U_t$
as an $\mathrm{SL}_2$-module. Then $S_1^{\otimes3}$ contains $S_3$
by symmetrization, $S_3^{\otimes2}$ and $S_1^{\otimes2}$ both contain
$S_2$, and $S_3^{\otimes3}$ contains $S_1$ through
$S_2\otimes S_3=S_5\oplus S_3\oplus S_1$. The last identity follows
by multiplying characters. For clarity we realize these maps without
a choice of complex highest weight vectors. In rational coordinates
$X,Y$ on the split plane, identify a symmetric power with binary
forms via an area form. For $0\le j\le\min(m,n)$ set
\[
 [f,g]_j=\sum_{i=0}^j(-1)^i\binom ji
  \frac{\partial^j f}{\partial X^{j-i}\partial Y^i}
  \frac{\partial^j g}{\partial X^i\partial Y^{j-i}}
   \in S_{m+n-2j},\qquad f\in S_m,\quad g\in S_n .
\]
The operator before identifying the two pairs of variables is the
$j$th power of
$\partial_{X_1}\partial_{Y_2}-\partial_{Y_1}\partial_{X_2}$,
which is invariant under simultaneous determinant-one changes.
Multiplication gives $S_1^{\otimes3}\twoheadrightarrow S_3$ and
$S_1^{\otimes2}\twoheadrightarrow S_2$. Further,
\[
 [X^3,Y^3]_2=36XY,\qquad [X^2,Y^3]_2=12Y .
\]
By irreducibility these maps surject respectively onto $S_2$ and
$S_1$. Tensoring the first surjection with the identity on $S_3$
and composing with the second gives the required
surjection $S_3^{\otimes3}\twoheadrightarrow S_1$. Duality gives
the corresponding injections.

Pair the common self-dual type in
$S_3^{\otimes r}$ and $S_1^{\otimes k}$. All intertwiners are
available over $\Q$ by splitness. The tensor is circle invariant, and
each auxiliary $U_t(-1)$ is embedded by a chosen Hodge map, so the
result is a rational Hodge tensor of degree twelve after twist by six.
For odd $r$ the independent arithmetic mirror sign acts negatively.
For $r=2$ the chosen $S_2$ is disjoint from the only mirror invariant
line $S_0$, and the four-slot discriminant also fails symplectic
invariance. Thus none of these tensors is invariant under the
arithmetic mirror group
acting independently on $V_t$. Proposition~\ref{hd:absolute} excludes
algebraicity. Unused slots in all these tests carry the unit.
\label{idx:en5}\end{proof}

\begin{rem}[Single occurrences without scalar endomorphisms]\label{hd:single}
Retain $\mathsf A_\ell$ for the non-Fermat labels of $X$ and drop
the scalar endomorphism assumption. Choose disjoint sets $I,J$ of
positions with $I\ne\varnothing$ and $|I|+|J|=2j$. At $i\in I$
select $V_{t_i}$, and at $\nu\in J$ choose an auxiliary middle
summand $A_\nu$. Put
\[
 M_I=\bigotimes_{i\in I} V_{t_i},\qquad
 A_J=\bigotimes_{\nu\in J} A_\nu,\qquad
 T_{I,J}=M_I\otimes A_J,\qquad A_\varnothing=\Q .
\]
Let $P_I\subset M_I$ be the rational span of complete equal-label
pairings. All rational cycle maps for $X$ are onto if and only if
for every such choice
\[
 T_{I,J}\cap F^{3j}(T_{I,J})_\C
 =
 \begin{cases}
   P_I\otimes\big(A_J\cap F^{3|J|/2}(A_J)_\C\big),&
                             |I|,|J|\text{ even},\\
   0,& |I|,|J|\text{ odd}.
 \end{cases}
\]
The pairing span is zero if any mirror label occurs oddly.
A rational element of $F^{3j}$ has type $(3j,3j)$ by conjugation.
Insert units at the unused positions and apply
Proposition~\ref{hd:absolute}. Algebraicity implies invariance
under $D_S$, leaving only $P_I$ in the mirror positions. Expanding
in a basis of $P_I$ gives the displayed Hodge condition on the
auxiliary coefficients, since every matching has the same Hodge
type. Conversely the pairings and auxiliary Hodge classes are
algebraic by \ref{in:geom} and \ref{in:aux}. Purely auxiliary
terms and even factors already have algebraic generators.
This gives finitely many tests using exact periods. No numerical
criterion for vanishing is asserted. With at most three positions
one needs only the case $2j=2$, hence pairwise Hodge morphisms
between distinct positions.
\end{rem}

\subsection{What the comparison step requires}\label{hd:comparison}

Choose any nonzero column $x_t$ spanning $F^3 V_{t,\C}$ in rational
Betti coordinates. The following sufficient condition uses only
quadratic periods. Require linear independence
over $\Q$ separately in each list
\[
 \bigl(x_{t,a}x_{t,b}\bigr)_{1\le a\le b\le4},\qquad
 \bigl(x_{s,a}x_{t,b}\bigr)_{1\le a,b\le4}\quad(s\ne t).
\]
Indeed a nonscalar Hodge endomorphism $A$ gives the equations
$x_t\wedge Ax_t=0$, at least one a nonzero rational quadric.
A rational twisted cubic is cut out by rational quadrics, as is seen
in Veronese coordinates. Finally a nonzero cross Hodge morphism $B$
gives $Bx_s\wedge x_t=0$ with at least one nonzero bilinear equation.
For the first assertion, $Ax$ proportional to $x$ for every $x$
would make every basis vector an eigenvector, and testing the sum of
two basis vectors would force their eigenvalues to agree. The
Veronese coordinates satisfy the minors of
$\left(\begin{smallmatrix}x_0&x_1&x_2\\x_1&x_2&x_3\end{smallmatrix}\right)$.
For the last assertion take $u$ with $Bu\ne0$ and choose another
vector outside its image line. The argument includes the case in
which $Bx_s=0$ at the actual period point.
These arguments prove condition (2) of Theorem~\ref{hd:all} directly.

Take the columns of the rational Euler generators, since rescaling
each column by an arbitrary nonzero factor preserves the two separate
independence tests by homogeneity. Under $\mathsf A_2$ and $\mathsf P$
a rational relation would persist along the symplectic orbit. The symplectic
group acts transitively on nonzero vectors, independently at distinct
indices. For the Hodge conclusion alone the finite-orbit assertion of
Theorem~\ref{hd:all}(5) already suffices. No assertion on arbitrary
polynomial relations follows from that criterion here.

This proves the remaining assertion of Theorem~\ref{main:test}.

\begin{rem}[Scope of comparison]\label{hd:scope}
Let $S$ be the fixed finite set of rational labels in this section.
The comparison needed for the cycle assertions is the implication
\[
 \mathsf A_\ell\ \text{and the finite-orbit tests of
 Theorem~\ref{hd:all}(5)}
       \quad\Longrightarrow\quad \mathcal H_S=D_S .
\]
The arithmetic equality $\mathsf A_\ell$ alone does not verify
the tests in this proof. Kreutz \cite[Theorem~3.4]{Kreutz}
compares the Hodge, absolute Hodge and $\ell$-Galois loci of
positive period dimension when the derived generic group is
simple. A single prescribed point has period dimension zero, and
the product of two or more generic symplectic factors is not
simple. The conditional comparison of Zhang and Yang \cite{ZY}
also has separate hypotheses. The argument above instead verifies
the tests under $\mathsf A_2$ and $\mathsf P$ for the indicated
finite system.
\end{rem}

Rational comparison cannot decide the integral index of a cycle
image. A separate comparison is possible for the torsion of that
index. Its proof is valid without any of the restrictions on
threefolds made so far, and it is important that the arithmetic
target allows finite extensions.

\begin{cor}[Integral transfer]\label{hd:intorig}
Let $X$ be smooth and projective over a number field $k\subset\C$,
let $0\le a\le\dim X$ and let $\ell$ be any prime. Put
\[
 H=H^{2a}(X(\C),\Z(a)),\qquad
 L=\operatorname{Hdg}^a(X_\C,\Z),\qquad
 A=\operatorname{im}\operatorname{cl}^a_{X_\C,\Z}.
\]
Use comparison to view $H_\ell=H\otimes\Z_\ell$ as the corresponding
geometric \'etale cohomology group. For finite extensions $K/k$
inside $\overline\Q$ define
\[
 T_\ell=\bigcup_K H_\ell^{G_K},\qquad
 A_\ell=\bigcup_K\operatorname{im}
  \left(\CH^a(X_K)\otimes\Z_\ell\xrightarrow{\operatorname{cl}_\ell}
                                               H_\ell\right).
\]
The rule $[v]\mapsto[v\otimes1]$ gives a natural injection
\begin{equation*}\tag{T}\label{eq:torscomparison}
    (L/A)[\ell^\infty]\ \lhook\joinrel\longrightarrow\ T_\ell/A_\ell .
\end{equation*}
Its image is exactly $(T_\ell/A_\ell)_{\rm tors}$. If every
finite-orbit vector in $H_\ell\otimes\Q_\ell$ lies in the image of
$A\otimes\Q_\ell$, this injection is surjective.

In particular $A_\ell=T_\ell$ implies $(L/A)[\ell^\infty]=0$.
If the rational Hodge cycle map is onto, $L/A$ is finite and
\[
 \{\ell\mid (L/A)[\ell^\infty]\ne0\}
       \subseteq\{\ell\mid A_\ell\ne T_\ell\}.
\]
Thus equality $A_\ell=T_\ell$ at all primes, together with rational
Hodge surjectivity, implies integral Hodge surjectivity.

Moreover there is a finite $K_0/k$, depending only on the fixed
variety with its given model and embedding, such that for
every finite $K/K_0$, every $a$ and every $\ell$,
\[
 (L/A)[\ell^\infty]\ \xrightarrow{\ \sim\ }\
 \left(
 \frac{H_\ell^{G_K}}
 {\operatorname{cl}_\ell(\CH^a(X_K)\otimes\Z_\ell)}
 \right)_{\rm tors}.
\]
These isomorphisms commute with restriction in $K$. They do not
require rational Hodge or Tate surjectivity.
\end{cor}
\begin{proof}\label{proof:loc6}\phantomsection\label{idx:st6}
Use $A^{\rm sat}=\{v\in H\mid mv\in A\ \text{for some integer }m>0\}$.
The image in $H\otimes\C$ of any such $v$ is of type $(0,0)$ in
the twist, so $A^{\rm sat}\subset L$. Since $H$ is finitely generated,
\[
 A^{\rm sat}/A=(L/A)_{\rm tors},\qquad
 H/A^{\rm sat}\ \text{is free},\qquad
 A^{\rm sat}\otimes\Q=A\otimes\Q .
\]
By the spreading argument of Proposition~\ref{hd:absolute},
$A_\ell=A\otimes\Z_\ell$ as submodules of $H_\ell$. Indeed
one inclusion follows by complex base change. For the other, realize
a finite set of generators of $A$ over a common finite extension,
then take their $\Z_\ell$-linear combinations. The unions are
directed by compositum. No uniform field for all Chow classes is
needed.

If $mv\in A$ and $v\in H$, some open subgroup fixes $mv_\ell$.
It moves $v_\ell$ only by elements of $H_\ell[m]$, a finite group
because $H_\ell$ is finitely generated over $\Z_\ell$. A stabilizer
of finite index is open here since it is closed. This proves
$A^{\rm sat}\otimes\Z_\ell\subset T_\ell$ by using finitely many
generators once again. Flatness over $\Z$ yields the exact sequence
\[
 0\longrightarrow A_\ell\longrightarrow A^{\rm sat}\otimes\Z_\ell
 \longrightarrow (L/A)_{\rm tors}\otimes\Z_\ell\longrightarrow 0.
\]
Indeed a finite cyclic summand of order $d$ contributes
$\Z_\ell/d\Z_\ell$, which is zero if $\ell\nmid d$ and has order
$\ell^{v_\ell(d)}$ otherwise. Equivalently the canonical map
$u\mapsto u\otimes1$ identifies the $\ell$-primary subgroup with
the last term. A class killed by $\ell^b$ has a representative
$v\in L$ with $\ell^b v\in A$, hence $v\in A^{\rm sat}$. Under
the injection of the middle term into $T_\ell$ this identification
sends its residue class to $[v\otimes1]$. Changing $v$ by an element
of $A$ changes the lift by an element of $A_\ell$. This proves
\eqref{eq:torscomparison}, including the assertion of naturality.

In fact the quotient of the target by this image is
$T_\ell/(A^{\rm sat}\otimes\Z_\ell)$, which embeds into the free
module $(H/A^{\rm sat})\otimes\Z_\ell$ by flatness. It is torsion
free. As the source is finite, this proves the assertion about the
entire torsion subgroup.

Now suppose every vector of finite orbit in
$H_\ell\otimes\Q_\ell$ is in $A\otimes\Q_\ell$, as holds under
the inputs of Proposition~\ref{hd:absolute}. If $v\in T_\ell$,
its image in $(H/A^{\rm sat})\otimes\Z_\ell$ becomes zero upon
inverting $\ell$. This module is free, so the image was already
zero. Flatness gives $v\in A^{\rm sat}\otimes\Z_\ell$. This proves
surjectivity of \eqref{eq:torscomparison}. Rational Hodge
surjectivity says $L\otimes\Q=A\otimes\Q$, hence $L/A$ is finite.

For the simultaneous assertion, first choose a finite field
extension over which cycles realizing a finite set of generators
of $A$ exist. The spreading argument above realizes their
\emph{integral Betti classes}. Thus for every larger number
field the fixed-field cycle image is $A\otimes\Z_\ell$ at every
prime. Next choose generators $v_i$ of $A^{\rm sat}$ and positive
integers $d_i$ with $d_iv_i\in A$. The chosen field fixes each
$d_i(v_i\otimes1)$ for every $\ell$, and hence fixes $v_i\otimes1$
if $\ell\nmid d_i$. For the finitely many pairs $(i,\ell)$ with
$\ell\mid d_i$, the finite-orbit argument above gives a finite
extension fixing $v_i\otimes1$. Take the compositum, also over
the finitely many codimensions. Over this $K_0$ and every finite
extension $K$ of it we have
\[
 A\otimes\Z_\ell\ \subset\
 A^{\rm sat}\otimes\Z_\ell\ \subset\
 H_\ell^{G_K}\ \subset\ H_\ell .
\]
The quotient of $H_\ell^{G_K}$ by the second term embeds into
$(H/A^{\rm sat})\otimes\Z_\ell$, which is free. The torsion
in the displayed fixed-field cokernel is therefore exactly the
quotient of the first two terms. Restriction acts as the identity
on those terms in the common geometric realization. This proves
the assertion, without an effective bound for $K_0$ or a single
field for infinitely many varieties.
\label{idx:en6}\end{proof}

\paragraph{A test for a possible order-five obstruction.}
Fix $t\in\Q\setminus\{0,1\}$ and take $X=D_t^3\times W_t$,
$a=6$ in Corollary~\ref{hd:intorig}. In particular
$H=H^{12}(X(\C),\Z(6))$. Write $Q$ for the middle quotient graph.
Within the present calculation $D$ denotes the integral graph tensor
\[
 D=(2[0]-[h_1]-[-h_1])\sum_{h\in\langle h_2,h_3\rangle}[h]
\]
on the middle cohomology of two originals. The brackets are graphs
in the diagonal group, written additively, $[0]$ is its identity,
and $h_i$ has exponents $+1$ at $i$, $-1$ at $4$ and zero elsewhere
in the indexing $0,\ldots,4$. The product denotes composition.
The middle projectors are integral by \ref{in:int}. Put
\[
 C=D_{23}Q_1+D_{31}Q_2+D_{12}Q_3,\qquad \xi_B=C/5,
\]
where $Q_i$ occupies original slot $i$ and the mirror. The indicated
cyclic permutations of the first three odd positions are even.
The class $C$ is integral and algebraic.

There is a small test for divisibility. If, modulo five,
$D=u\otimes v-v\otimes u$ and the first components of $Q$ lie
in the span of $u,v$, then $C$ vanishes modulo five. Indeed for
each coefficient $w$ on the original side of $Q$ the cyclic
sum is the alternating tensor of $u,v,w$, which vanishes by
linear dependence. Equivalently one can test $C\bmod5=0$
directly. As $H^{12}(X,\Z(6))$ is free by \ref{in:int} and
K\"unneth, precisely this last vanishing is necessary and sufficient
for $\xi_B$ to be integral. Whenever it holds, $\xi_B$ is Hodge,
and \eqref{eq:torscomparison} proves unconditionally
\[
 \xi_B\in A\quad\Longleftrightarrow\quad
 (\xi_B)_5\in A_5
\]
because its class modulo $A$ is killed by five. This conclusion
uses neither a computation of the full invariant space nor descent
to a prescribed field.

For clarity, a further check is required before this single test
can settle the whole torsion question. Let $P$ be the lattice
generated by products of integral even classes and algebraic middle
pair classes, in codimension six. Suppose $\xi_B$ is integral and
the following two conditions are verified.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $P\otimes\Q$ contains all rational algebraic classes. It
suffices to show that its dimension equals that of the rational
potential Tate space at one prime, since all columns are algebraic.
\item The columns of $P$ together with $\xi_B$ span a saturated
lattice in $H$. Equivalently their matrix in integral coordinates
has the same rank modulo every prime as over $\Q$, by Smith reduction.
Only primes dividing a fixed nonzero maximal rank minor need testing.
\end{enumerate}
Then $P\subset A\subset A^{\rm sat}=P+\Z\xi_B$. The last equality
follows by taking rational spans and intersecting with $H$. Thus
$(L/A)_{\rm tors}$ is generated by $\xi_B+A$, of order one or five,
and torsion vanishes precisely when either equivalent condition
above holds. A nontrivial index for $P$ alone does not exclude a
cycle outside the span of pair products.

The same argument works in all degrees on $X_n=D_t^3\times W_t^n$
if the two checks hold separately there with the additional columns
given by exterior products of $\xi_B$ with even classes and mirror
middle pairings, in all positions. Every such column becomes
algebraic after multiplication by five. Consequently all torsion
is killed by five, and it vanishes for every $n\ge1$ if $\xi_B$
is algebraic. Conversely, for any $n\ge1$, projection $X_n\to X$
has a section over $\C$ obtained by fixing the extra points.
Their pullbacks preserve integral Hodge and cycle classes, and
compose to the identity on $X$. Thus vanishing of the torsion for
even one $n$ implies algebraicity of $\xi_B$. We have stated
the rank and divisibility checks as conditions. The comparison
argument does not perform them.

For comparison, \cite[Theorem~7.3, Proposition~7.22 and Corollary~7.23]{Series03} supply the divided
columns and the full torsion calculation for rational
$t\notin\{0,1,-1\}$ in the consecutive-sum model, under the
monodromy, lattice and surface assumptions specified there.
With our coordinate numbering one identifies coordinate $5$
there with $0$ here, fixing $1,2,3,4$. This identifies $D$ and
$Q$ in the two formulas. Corollary~\ref{hd:intorig} applies to
each $X_n$ separately. Failure of descent over a particular
field containing $\sqrt5$ need not give a nonzero complex
obstruction. Section~\ref{sec:transport} treats a different
hypothesis on the target, namely the full joint Hodge group,
using the integral graph calculation in \cite{Series03}.

\section{Separation of Hodge exceptions in integer translates}\label{hd:gapsection}

We now vary all labels along one curve. Bombieri's principle of
global relations gives a specialization argument independent of
$\mathsf A_\ell$ and $\mathsf P$. The simultaneous translations and
elimination of the comparison matrix are motivated by
the approach of \cite{BBU}. The regular unipotent monodromy of this family restricts the
unknown common projective matrix to three dimensions. This restriction
gives a bound independent of the length of the list of translates.

\begin{thm}[At most one exceptional factor]\label{hd:gap}
Let $r\ge1$ and let $c_1,\ldots,c_r\in\Q$ be distinct. There is
an integer $n_0$ such that, for every integer $n\ge n_0$, the
parameters $t_i=n+c_i$ are smooth and nonzero and
\[
 \begin{gathered}
 V_{t_i}\ \text{is not of CM type for any }i,\qquad
 \#\{i\mid\operatorname{Hg}(V_{t_i})\ne\Sp(V_{t_i})\}\le1,\\
 \operatorname{Hom}_{\rm HS}(V_{t_i},V_{t_j})=0\qquad(i\ne j).
 \end{gathered}
\]
On the set $I_n$ of full indices defined in
Theorem~\ref{main:gap}, the joint Hodge group is
$\prod_{i\in I_n}\Sp(V_{t_i})$.

If the set of integers $t\ge2$ with
$\operatorname{Hg}(V_t)\ne\Sp(V_t)$ is infinite, its increasing
enumeration $e_1<e_2<\cdots$ satisfies
$\lim_{j\to\infty}(e_{j+1}-e_j)=+\infty$.
\end{thm}

\begin{proof}\label{proof:loc7}\phantomsection\label{idx:st7}\label{proof:gap}
We construct power series over $\Q$ before specializing. Let $u=1/t$,
$z=u^5$, $\theta=z\,d/dz$. Use a flat rational Betti marking on a sector
at $u=0$ containing the positive axis. In the de Rham Euler frame of
\cite[Lemma 9.1]{Pineda}, a period matrix
from de Rham to Betti has rows $(y,\theta y,\theta^2y,\theta^3y)$ for
a fundamental set of solutions of
\[
 \left(\theta^4-z\prod_{i=1}^4(\theta+i/5)\right)y=0 .
\]
Here the columns are the successive covariant derivatives of the
algebraic residue generator $\Omega$. We record why this supplies a
frame also away from the initial sector. The torus integral recalled
in Lemma~\ref{lem:rows} below gives a nonzero period $\tau^3F$,
and the coefficient ratio in $F$ verifies the displayed equation
term by term. Indeed if $a_k=[z^k]F$, then
$k^4a_k=\prod_{j=1}^4(k-1+j/5)a_{k-1}$ for $k\ge1$.
The continuations of the corresponding cycle span the dual local
system over $\C$, by irreducibility from \cite[Theorem 8.6]{Katz}.
The map of flat covectors to local period functions is injective
since its kernel is monodromy stable and the map is nonzero.
Thus the periods form the entire four-dimensional solution space.
At $z\ne0,1,\infty$ the first four Euler jets determine an arbitrary
solution by ordinary differential equation uniqueness. The matrix
of jets is therefore invertible at every such point. The repeated
derivatives of $\Omega$ give a rational algebraic frame over the
ordinary $u$-line. Griffiths transversality puts the $j$th derivative
in $F^{3-j}$ for $0\le j\le3$, and these spaces have dimensions
$j+1$, so the frame is adapted.

To fix the two differentiation conventions, write $E(z)$ for the
matrix which takes an Euler row of jets to its $\theta$-derivative
by right multiplication. Expanding the degree-four product gives
\[
 E(z)=\begin{pmatrix}
 0&0&0&\frac{24}{625}a\\
 1&0&0&\frac25 a\\
 0&1&0&\frac75 a\\
 0&0&1&2a
 \end{pmatrix},\qquad
 a=\frac{z}{1-z},\qquad A(u)=\frac5u E(u^5).
\]
Indeed $u\,d/du=5\theta$ on pulled back functions. We have
$dP/du=P A(u)$ in this convention. The later prime on $G_i$
means $d/ds$ and includes the factor $du_i/ds$.

Write $J$ for the rational Betti cup matrix and $B(u)$ for the de Rham
cup matrix in this frame, with respect to degree-one generators
in top cohomology. The comparison $P(u)$ satisfies
$P(u)^{\mathsf t}JP(u)=\tau^3B(u)$ by cup compatibility and the
Tate period in top degree, with $B(u)$ rational over $\Q(u)$. Here
the same marking is used for all nearby values of $u$.
We use the residue-period calculation in Lemma~\ref{lem:rows} independently of
the rational lift constructed later, avoiding circularity.

\paragraph{A common projective ambiguity of dimension at most three.}
Use the four solutions given by the coefficients of $x^a$, $0\le a\le3$,
in
\[
 z^x\sum_{k\ge0}
 \frac{\prod_{i=1}^4(i/5+x)_k}{(1+x)_k^4}\,z^k ,
 \qquad (b)_k=b(b+1)\cdots(b+k-1).
\]
Substitution leaves only $x^4z^x$, and the leading log powers give
independence. With $N$ five times the size-four matrix with ones
immediately below the diagonal and zeros elsewhere, we have
\[
 P(u)=Q\exp(N\log u)R(u),\qquad Q\in\mathrm{GL}_4(\C)
 \ \text{constant}.
\]
In $R$ the row $a$ and column $b$, indexed from zero, is obtained by
removing $z^x$ and inserting $(k+x)^b$ in the series before taking
$[x^a]$. Thus $R(0)=I$.
In more detail, writing $c_k(x)$ for the factorial ratio in
the series, the $ab$ entry before removing logarithms is
\[
 \sum_{j=0}^a\frac{(5\log u)^j}{j!}
    [x^{a-j}]\sum_{k\ge0}c_k(x)(k+x)^b u^{5k}.
\]
The inner expression at $u=0$ is $x^b$, so coefficient extraction
gives the identity constant term after the exponential is removed.
The constant left change of basis $Q$ exists because both fundamental
matrices solve the same right system and the derivative of their
quotient on the right is zero.

All entries of $R$ are $G$-functions over $\Q$. Indeed the constant
coefficient in $x$ of the factorial ratio is
$(5k)!/(5^{5k}(k!)^5)$. Expanding the remaining factors
$1+5x/(5j+i)$ and $(1+x/(j+1))^{-4}$ through order three shows that
common denominators through $k$ divide
$5^{5k}\operatorname{lcm}(1,\ldots,5k)^3$ for $k\ge1$. This has at most
exponential growth by the classical Chebyshev bound. The coefficients
also have at most exponential absolute value, since only polynomially
many terms occur after extracting a fixed power of $x$. Finally, if
$P'=PA(u)$ for the rational connection matrix, then
$R'=RA(u)-NR/u$, a rational linear system on its entries.

Let $N_B$ be the logarithm of the integral Betti monodromy about $u=0$
in the row convention of $P$. It is rational, and
$Q N Q^{-1}=N_B/(2\pi i)$. Since $N_B$ is infinitesimally symplectic,
the matrix
\[
 J_0=(2\pi i)^{-3}Q^{\mathsf t}JQ
 \quad\text{satisfies}\quad
 R(u)^{\mathsf t}J_0R(u)=B(u).
\]
In fact the row-convention monodromy is left multiplication by
$Q\exp(\tau N)Q^{-1}$, integral in an integral marking. Its integer
powers preserve $J$, so polynomial dependence of $\exp(xN_B)$ on
$x$ gives preservation for all $x$ and differentiation gives the
infinitesimal assertion. It follows that $\exp(xN)$ preserves $J_0$.
As $R$ is holomorphic and $R(0)=I$, the rational function $B(u)$
has a removable singularity at zero with value $J_0$. Thus $J_0$
is a nondegenerate rational alternating matrix.

Put $s=1/n$ as a variable, $u_i=s/(1+c_i s)$ and
\[
 G_i(s)=\exp\bigl(-N\log(1+c_i s)\bigr)R(u_i),\qquad
 P(u_i)=Q\exp(N\log s)G_i(s).
\]
These are the compatible branches for all $i$ near the positive axis. The
$G_i$ are matrices of $G$-functions over $\Q$. For the rational
substitution this follows also from the integral binomial coefficients
in $(1+c_i s)^{-k}$, with the denominator of $c_i$ costing at most
an exponential factor. The logarithms have coefficients with the
same bounds. Products preserve the bounds by convolution, and
$G_i'=G_i A(u_i)u_i'-NG_i/s$ supplies the rational linear system.

All the flags are obtained from the flags of the columns of the
$G_i(s)$ by the same projective matrix $[Q\exp(N\log s)]$. It belongs
to the rational variety
\[
 T=\{[g]:g^{\mathsf t}Jg\in\C^\times J_0,\quad
                 gNg^{-1}\in\C^\times N_B\}.
\]
This has dimension at most three. In fact a transporter, when nonempty,
is a translate of a normalizer of a nilpotent line in the projective
symplectic group. The centralizer Lie algebra in $\mathfrak{sp}(J_0)$
is spanned by $N,N^3$, since the centralizer in all matrices consists
of polynomials in the regular nilpotent $N$ and its adjoint is $-N$.
Normalizing the line adds at most one dimension.
Explicitly, if $g_0$ is one solution, then
$[g_0^{-1}g]$ belongs to $\operatorname{PGSp}(J_0)$ and stabilizes
$\C N$. The conjugation character on that line maps the stabilizer
to $\mathbf G_m$. Its kernel has Lie algebra
\[
 \{X\in\mathfrak{sp}(J_0)\mid XN=NX\}
 =\left\{\sum_{j=0}^3 b_jN^j\ \middle|\
           \sum_{j=0}^3(1+(-1)^j)b_jN^j=0\right\}.
\]
A cyclic vector for $N$ proves the polynomial description by
evaluating $X$ on its four successive iterates. The powers are
independent, so $b_0=b_2=0$. Passing from symplectic matrices to
their projective classes has finite kernel over $\C$. This gives
the bound $2+1$ for the dimension, including every component.

\paragraph{No loss of geometric monodromy upon removing the logarithm.}
Away from finitely many $s$, let
\[
 X_s=\prod_i\{Y_i:Y_i^{\mathsf t}J_0Y_i=B(u_i)\}.
\]
On a Zariski open base $U$ defined over $\Q$ the functions $B(u_i)$
are regular and nondegenerate. Choosing symplectic bases by successive
pairings and orthogonal complements trivializes these spaces locally
on Zariski opens, since at each step one inverts only a nonzero
pairing. Thus $X\to U$ is locally a product with $\Sp_4^r$,
irreducible with geometrically irreducible fibres of dimension $10r$.
The graph of $G=(G_i)_i$ is contained in $X$ since the logarithmic
corrections preserve $J_0$. We prove density. First use
\cite[Theorem 8.6]{Katz} on the invariant Dwork variation.
The single geometric monodromy is Zariski dense in $\Sp_4$.
On the $t$-line the variation extends at zero and has finite-plane
punctures only at $\mu_5$. On the $n$-line the sets $\mu_5-c_i$ are
disjoint. Two fifth roots with equal imaginary parts are equal, since
the other candidate for $\zeta$ is $-\bar\zeta$, whose fifth power is
$-1$. The loops around the punctures of any one list act trivially on
all the other systems and generate its own monodromy. More explicitly,
one may take a geometric system of generators around the union of
the finite punctures and then fill in the other lists. Any further
deletions still surject on the old fundamental group. Thus the joint
closure is the product.

Restrict the loops further to the kernel of the winding number of $s$
around zero. This retains the commutator subgroup, whose image is
Zariski dense in the product. Indeed commutation is a regular map,
so the closure of the commutator subgroup contains every commutator
in the algebraic product, which is perfect. Along such loops $\log s$
returns to its original value. Thus the left monodromies on $G_i$
at an ordinary base point are conjugate to the original ones by the
common $Q\exp(N\log s)$, which takes $J$ to $\tau^3J_0$ by pullback.
Their closure acts transitively on $X_s$. A polynomial vanishing on
the local graph continues to vanish after every such loop, hence
on the entire fibre for every ordinary $s$ in our sector. These
fibres are dense in $X$ by local triviality. It follows that the
closure in $\PP^1\times\mathbb A^{16r}$ restricts to exactly $X$
over $U$. In particular no unseen component remains in its fibres
there. Since $X$ and its identities are rational, the function field
generated by the entries over $\Q(s)$ has transcendence degree $10r$,
unchanged on adjoining all derivatives by the rational system.

\paragraph{The height input and its quantifiers.}
There is a constant $b_X>0$ such that for all sufficiently large
positive integers $n$ the following implication holds simultaneously
for every integer $d\le b_X H(n)^{1/(10r)}$.
\begin{equation}\label{hd:BA}
 \begin{gathered}
 f\in\Q[Y_1,\ldots,Y_r],\quad \deg f\le d,\quad
 f(G(1/n))=0\\
 \Longrightarrow\quad f|_{X_{1/n}}=0 .
 \end{gathered}
\end{equation}
Here $Y_i$ denotes the matrix of indeterminates. We give the
specialization argument for subsequent use on smaller tuples as well.

Let $\mathbf g$ be a fixed tuple of $G$-functions over $\Q$, regular
at $s=0$. Write $\lambda>0$ for the transcendence degree over $\Q(s)$
of the field generated by the entries and all their derivatives.
We need only $\lambda\ge4$. Let $B_{\mathbf g}$ be the graph closure in $\PP^1\times\mathbb A^m$,
where $m$ is the tuple length. We use Bombieri--Andr\'e in the
quantitative formulation of \cite[p.~16, Definition~3.12,
Theorem~3.13 and Remark~3.14]{BBU}, using version 3 of that
preprint. In the notation there $\mu=m$ and $\mu'=\lambda$.
The dimension test involves $\dim B_{\mathbf g}-1$, the generic
fibre dimension of the graph closure. The exponent involves the
field obtained by adjoining all derivatives as well. These numbers
agree here because the indicated entries form a closed first-order
linear system and the graph closures are defined over $\Q$.
For $\xi=1/n$ take the real place. The point lies strictly inside
every archimedean convergence disc for large $n$. The following
conditions suffice to exclude a relation.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item The polynomial is rational of positive degree $\delta$,
vanishes at $\mathbf g(\xi)$, and cuts $B_{\mathbf g,\xi}$ in
dimension strictly less than $\dim B_{\mathbf g}-1$.
\item For constants $c_1,c_2>0$ depending only on the fixed tuple,
writing $h=h(\xi)=\log n$, the two height inequalities hold
\[
 h\ \ge\ c_1\delta^\lambda(1+\log\delta),\qquad
 h^\lambda\ \ge\ c_2^{\lambda+1}\delta^\lambda(\log h)^{\lambda+1}.
\]
\end{enumerate}
We impose a slightly stronger smallness bound than needed in
\cite[(3.6)]{BBU}. Since $|\xi|_\infty=e^{-h}$,
\begin{align*}
 |\xi|_\infty
   &\le\exp\!\left(-c_2\delta^{\lambda/(\lambda+1)}
                      h^{1/(\lambda+1)}\log h\right)\\
 &\Longleftrightarrow\
 c_2^{\lambda+1}\delta^\lambda(\log h)^{\lambda+1}\le h^\lambda .
\end{align*}
For $\log h\ge1$ the full factor $\log h$ dominates
$(\log h)^{1/(\lambda+1)}$. Here and below the factor $\log h$ also dominates
$\log(h^{1/(\lambda+1)})$. Appending the constant function $1$
identifies $B_{\mathbf g}$ with the graph in the hyperplane
$Y_0=1$. For a polynomial $f$ of degree $\delta$ the restriction
of $Y_0^\delta f(Y/Y_0)$ to that hyperplane is exactly $f(Y)$.
Thus homogenization preserves the dimension test and $\lambda$. For $\delta\le b_{\mathbf g}H(n)^{1/\lambda}$ choose
$0<b_{\mathbf g}\le1$ with $2c_1 b_{\mathbf g}^\lambda\le1$.
For large $h$ one has $1+\log\delta\le2\log h$. Consequently
\[
 \frac{c_1\delta^\lambda(1+\log\delta)}{h}
     \le 2c_1 b_{\mathbf g}^\lambda\le1,\qquad
 \frac{c_2^{\lambda+1}\delta^\lambda(\log h)^{\lambda+1}}{h^\lambda}
     \le c_2^{\lambda+1} b_{\mathbf g}^\lambda
              \frac{(\log h)^\lambda}{h^{\lambda-1}}\longrightarrow0 .
\]
This proves (b) uniformly in the degree range. The theorem excludes
(a) throughout that range.
If a polynomial is reducible and the fibre irreducible, one may take
a factor vanishing at the point whenever the product cuts the fibre
properly, which only decreases the degree.

For the full matrix tuple, $\lambda=10r$ and
$\dim B_{\mathbf g}-1=10r$. Its fibre $X_\xi$ is irreducible of that
dimension. A nonzero restriction of $f$ would cut it properly,
verifying (a) and proving \eqref{hd:BA}. Crucially, $\delta$ is the
degree in the matrix entries after specialization. The coefficients
can depend arbitrarily on $n$. No height of these coefficients enters
either inequality. Neither a numerical $n_0$ nor effective constants
are asserted here.

There is no further number field in this application of the
height theorem. Its base is $\Q$, and all series have rational
Taylor coefficients. In particular the specialization is evaluated
in $\mathbb R$ with the chosen real branch. When a relation over
a varying number field occurs later we first replace it by a rational
polynomial in the same indeterminates.

\paragraph{A separate argument at fixed degree.}
We give the argument for the full matrix tuple without using a
quantitative exponent from \cite{BBU}. Fix $D\ge1$. Append $1$
to all the entries of the $G_i$. With $\operatorname{vec}$ denoting
column stacking, put $A_i=A(u_i)u_i'$. The system for one block is
\[
 \frac{d}{ds}\operatorname{vec}G_i
  =\left(A_i^{\mathsf t}\otimes I_4
      -\frac1s I_4\otimes N\right)\operatorname{vec}G_i .
\]
The appended coordinate has derivative zero, so the enlarged tuple
satisfies a homogeneous linear differential system over $\Q(s)$,
as required in \cite[\S3.1, p.~385]{And}. We work away from the
finitely many nonzero poles of its coefficients.

Suppose that a rational polynomial $f_n$ of degree
$1\le\delta\le D$ vanishes at $G(1/n)$ but restricts nontrivially
to $X_{1/n}$. Its homogenization gives a global relation. Indeed,
for every prime $p$ one has $|1/n|_p=p^{v_p(n)}\ge1$, so no
finite place satisfies the strict test
$|1/n|_p<\min(1,R_p)$ with $R_p$ the common convergence radius.
At the unique real place the relation holds by hypothesis.
If it came from a homogeneous functional relation
$Q(s,Y_0,Y)$ of the same degree with algebraic polynomial
coefficients in $s$, then $Q(s,1,Y)$ would vanish on the entire
matrix graph. Density would give
\[
  0=Q(1/n,1,Y)|_{X_{1/n}}=f_n(Y)|_{X_{1/n}},
\]
a contradiction. Thus the global relation is exceptional in
the sense of \cite[\S3.1]{And}. For each $\delta$ the global
relation principle bounds $h(1/n)$ independently of the
coefficients of $f_n$. Taking the maximum over the finitely
many degrees $1,\ldots,D$ contradicts $\log n\to\infty$.
This proves the fixed-degree implication needed for the geometric
assertions along integer translates. The same proof works for the
integer specializations in Section~\ref{sec:poly}, replacing $N$ by
$d_iN$ in the $i$th block. We use the quantitative theorem for a
growing degree and for the single-place extension over a real field.

\paragraph{Elimination on flags.}
Let $\mathcal B$ be the symplectic complete flag variety for $J$.
It has dimension four, since the first line varies in $\mathbf P^3$
and the Lagrangian plane through it in $\mathbf P^1$. The third step
is the orthogonal of the first. Suppose a closed rational condition
$Z\subset\mathcal B^r$ has codimension at least four and is given by a
bounded number of equations of bounded degree in flag coordinates.
For each $[g]\in T$, the map from $X_s$ taking the flags of the columns
of $gY_i$ is a product of homogeneous flag projections. The columns
are taken in Euler-frame order, which is adapted to the filtration,
so that their partial spans are isotropic in the required degrees.
For precision, $B_{01}=B_{02}=0$ in every factor by
orthogonality. Thus the plane of columns zero and one is isotropic
and the span of columns zero through two is the orthogonal of
column zero. These identities hold for every $Y_i$ in the torsor
since its Gram matrix is prescribed. After a single choice of
$Y_i$ they identify the flag map with translation of
$\Sp_4\to\Sp_4/B_{\rm flag}$, where $B_{\rm flag}$ is the
stabilizer of a complete isotropic flag. Its fibres have dimension
$10-4=6$. With $c=\operatorname{codim} Z$ and incidence
$I=\{(Y,[g])\in X_s\times T\mid \mathcal F(gY)\in Z\}$ we have
\[
 \dim I_{[g]}\le 6r+4r-c,\qquad
 \dim\overline{\operatorname{pr}_{X_s} I}
       \le \dim I\le10r-c+3<10r .
\]
The closure is therefore proper. This calculation depends only on
the dimension of the parameter space for the left matrices and the
fact that each of the flag maps has the stated fibre dimension.

For rational $s$ this closure is defined over $\Q$ and admits a rational
equation nonzero on $X_s$ of uniformly bounded degree. To see uniformity,
use finitely many affine charts for $[g]$, impose invertibility with
an inverse variable, and express the flag coordinates by minors.
For example one imposes $g^{\mathsf t}Jg=\alpha J_0$ and
$gN=\beta N_Bg$ with inverses for $\alpha,\beta$ and $\det g$.
The Pl\"ucker coordinates are the minors of the initial column
blocks of $gY_i$. Their simultaneous vanishing in any one block is
excluded by invertibility. The degree and number of all equations
are thus bounded in terms of $r$ and the given bounds for $Z$.

Here is the uniform elimination argument, using the division,
basis and elimination theorems of \cite[Chapters 2--3]{CLO}. Regard the coefficients
of equations of the indicated sizes as parameters in affine space.
Over the function field of an irreducible component compute a
Gr\"obner basis with a block order eliminating all variables other
than $Y$. Only finitely many divisions are involved. On an open set
where their denominators and all leading coefficients used are
nonzero, the same divisions, expressions in the generators and
reductions of the critical pairs certify a specialized basis.
Keeping also the nonzero coefficients in each support ensures that
the elimination block is unchanged. The complement is a proper
closed subset. Noetherian induction on it gives a finite stratification,
hence a common finite bound on the resulting degrees. This argument
can be run over $\Q$, and for rational parameters the actual
specialized computation is rational.

The basis elements involving only $Y$ generate the elimination ideal,
by division in the block order. Its zero set over $\C$ is the
projection closure, since its radical consists exactly of the
polynomials vanishing on the projection by the Nullstellensatz.
As that closure is proper in $X_s$, at least one such element is
nonzero on $X_s$ in each chart. The empty chart contributes $1$.
Their product is nonzero on $X_s$ by irreducibility and has uniformly
bounded degree. If the Hodge flags belonged to $Z$, the product
would vanish at $G(1/n)$ using the actual common transporter.
Equation~\eqref{hd:BA} excludes this for large $n$ simultaneously
for every $Z$ with these complexity bounds, even when its coefficients
vary with $n$.

The codimension threshold here applies to a single rational closed
condition of bounded complexity. We need it uniformly in the
rational endomorphism or the rational change of basis that defines
that condition. For instance, for a rank-$j$ matrix $C_j$ whose
columns span a flag subspace, invariance under a prescribed matrix
$A$ amounts to
\[
  \operatorname{rank}[C_j\ \ AC_j]\le j\qquad(1\le j\le3).
\]
The $(j+1)$-minors have degrees bounded independently of $A$.
To impose that an invertible $A$ takes one flag to another, replace
the first block by the rank-$j$ matrix of the second flag.
Equivalently the exterior power $\bigwedge^j A$ takes the first
Pl\"ucker point to the second, which is expressed by quadratic
proportionality equations. These descriptions make the uniformity
in the subsequent applications explicit.
\begin{enumerate}
\item If the Hodge group is a torus, its four weights are distinct
because they are already distinct on the Hodge circle. Its rational
commutant contains a matrix with simple spectrum, by extension of
scalars and Zariski density of rational points in a rational vector
space. The flags stable by that matrix form a finite set, of
codimension four.
\item For a proper Hodge group and a nonscalar Hodge endomorphism,
the flag is stable by a rational semisimple nonscalar matrix. It is
diagonal on the four Hodge lines. A real eigenvalue has even multiplicity
by conjugation, and nonreal ones occur in conjugate pairs. Thus every
eigenspace has dimension at most two. Its stable complete flags in
the ordinary flag variety are finitely many interlacings of flags in
the eigenspaces, of dimension at most two. The symplectic condition
cannot increase that dimension. For scalar endomorphisms and a proper
group, Lemma~\ref{hd:cubic} puts the flag on a rational osculating
curve, of dimension one. In either case two exceptional indices impose
codimension at least four.
\item An isomorphism of two rational Hodge structures identifies the
two complete flags by a rational matrix. Its graph condition has
codimension at least four, even when the matrix is not a similitude.
\end{enumerate}
All the matrix incidence conditions have bounded degrees by minors.
The osculating curves have bounded equations because they are rational
linear changes of a single Veronese flag curve. In detail, for
$u=(a,b)$ take the successive subspaces generated by
\[
 u^3,\qquad (u^2X,u^2Y),\qquad (uX^2,uXY,uY^2)
\]
in the binary cubic model. Their maximal minors have degrees
$3,4,3$ in $(a,b)$. These parameterize a closed curve by
properness of $\PP^1$. A fixed finite system of multihomogeneous
equations for this image transforms by the exterior powers of
the inverse coordinate matrix. Its degrees do not change. The conclusion is
uniform over those matrices and coordinate changes. A nonzero Hodge
map between two different indices must be an isomorphism once one
has full group, by simplicity of that side and equality of dimensions.
This proves the Hom assertion and Theorem~\ref{hd:all} gives joint
fullness on the remaining indices. Taking offsets $0,1,\ldots,L$ for
each fixed $L$ proves the gap assertion. This completes the proof of Theorem~\ref{main:gap}.
\label{idx:en7}\end{proof}

\begin{cor}[Arbitrary powers of the full translates]\label{hd:translate}
Fix the offsets of Theorem~\ref{hd:gap}. For all sufficiently large
integers $n$, set $t_i=n+c_i$ and let $I_n$ be the full indices.
For all $m_i\ge0$ with $m_i\le1$ when $i\notin I_n$, the maps
\[
 \operatorname{cl}^a_{X,\Z}:\CH^a(X)\longrightarrow
              \operatorname{Hdg}^a(X,\Z),\qquad
 X=\prod_i W_{t_i}^{m_i},
\]
are surjective for every $a$. In particular this holds when all
$m_i=1$. For arbitrary $u,v,m_i,n_i\ge0$ the rational cycle maps
are surjective in every codimension for
\[
 D_0^u\times W_0^v\times
       \prod_{i\in I_n}(W_{t_i}^{m_i}\times D_{t_i}^{n_i}).
\]
The threshold is independent of all multiplicities.
\end{cor}

\begin{proof}\label{proof:loc8}\phantomsection\label{idx:st8}
The full symplectic factors act separately even in the presence of the
possible exceptional factor. A proper subgroup of $\Sp_4$ has Lie
algebra of dimension less than ten, hence cannot receive a simple ideal
$\mathfrak{sp}_4$. Pair off the full factors. One remaining exceptional
middle slot has no Hodge invariant, since its circle weights are odd.
More precisely, index a K\"unneth summand by the numbers $m_i$
of its full middle positions and by $e\in\{0,1\}$ for the remaining
position. Strip off the even classes and the weight-balancing Tate
twist, which is trivial on the circle. Invariants under the
independent full groups are
\[
 \bigotimes_{i\ {\rm full}}
   (V_{t_i}^{\otimes m_i})^{\Sp(V_{t_i})}
       \otimes V_{\rm exc}^{\otimes e},
 \qquad V_{\rm exc}^{\otimes0}=\Q.
\]
Every nonzero first factor has $m_i$ even, by the central sign.
When $e=1$ the residual circle weights are $3,1,-1,-3$.
When $e=0$ the first tensor product is fixed by the circle and
is spanned by the independent-label matchings. At the integral
level choose a complement to each saturated span. Distributing
the tensor product over these direct sums shows that the product
of the spans is itself a direct summand. The even factors and
the integral K\"unneth decomposition preserve that property.
Thus all rational Hodge classes on the indicated mirror products are
spanned by even classes and middle diagonals. Saturation from
\ref{in:int} gives integral surjectivity. This uses the
unimodular bases and the matching minor alone. The assertion for
originals follows from the Hodge-theoretic implication
$(1)\Rightarrow(4)$ of Theorem~\ref{hd:all}.

For clarity about the integral generators, a matching of $2j$
middle positions uses $j$ disjoint pairs of equal labels. On each
such pair take the middle diagonal from \ref{in:int}, of codimension
three. Multiply its pullbacks over all pairs and insert the assigned
even basis cycles on the other positions. The class has codimension
$3j+\sum_\nu e_\nu$ if the even positions have degrees $2e_\nu$.
The permutation that restores the original order contributes only
a sign by the graded K\"unneth rule, so the resulting integral cycle
represents the matching up to sign. No averaging over permutations
is involved.
\label{idx:en8}\end{proof}

The last argument treats any number of full mirror slots but leaves
open the effect of a single exceptional middle slot on a product of
originals. For this purpose a local degeneration can enforce a useful
restriction on the auxiliary Hodge representations. We give both
the degeneration and a quantitative count of its prime conditions.

\begin{cor}[Original threefolds on arithmetic progressions]\label{hd:original}
Let $c_1,\ldots,c_r$ be as in Theorem~\ref{hd:gap}. Fix any
$J\subseteq\{1,\ldots,r\}$ and, for integers $n$ with all
$t_i=n+c_i$ smooth and nonzero, set
\[
 X_n=\prod_{i\in J}D_{t_i}\times\prod_{i\notin J} W_{t_i}.
\]
For every $i\in J$ require primes $p_i,q_i$ satisfying
\[
 \begin{aligned}
 &p_i\equiv1\bmod5,\qquad v_{p_i}(t_i)>0,\\
 &q_i\ne5,\qquad v_{q_i}(t_i-1)>0 .
 \end{aligned}
\]
Then $\operatorname{cl}^a_{X_n,\Q}$ is onto for every $a$ and
every sufficiently large such $n$, including when an index is
exceptional. If in addition the primes $q_i$ can be chosen with
\[
 v_{q_i}(t_j)\ge0,\qquad v_{q_i}(t_j^5-1)=0
               \quad(i\in J,\ j\ne i),
\]
the integral maps $\operatorname{cl}^a_{X_n,\Z}$ are onto as well.
The stronger simultaneous prime conditions hold on an entire
arithmetic progression and on a set of natural density one.
The number of their failures in $1\le n\le N$ is
$O_{c_1,\ldots,c_r}\big(N/(\log N)^{1/4}\big)$ as $N\to\infty$.
\end{cor}

\begin{proof}\label{proof:loc9}\phantomsection\label{idx:st9}
\emph{The reduction types.}
Work at a place away from five where $t$ is integral. The cover
in \ref{in:geom} has exponents $(2,v,5-v,3)$ modulo five at
$(0,1,b,\infty)$ with $b=t^5$. For $b$ reducing away from $0,1$
the tame cover acquires good reduction. At a collision of two marks
the marked line has two components with two marks each. Use $x,x/b$
at zero and translate first at one. After adjoining the fifth roots
of unity and enough ramification to remove vertical fifth powers,
the exponent at the node of either component is minus the sum of
its two marked exponents. This is the tame normalization of
\cite[Theorem~3.4, Corollary~3.6 and Proposition~4.5]{BW}.
The four branch points are split, the group has order five prime
to the residue characteristic, and a further extension of ramification
index divisible by five makes every vertical valuation of the
Kummer function divisible by five.
Indeed near a node $uv'=\pi^m$ the colliding factors, up to units,
are powers of $u$ and $u(1-v')$. In the strict henselian local
ring the units have fifth roots. The local equation reduces to
$y^5=u^e$ up to fifth powers. For $5\mid e$ this gives five nodes.
Otherwise B\'ezout gives a fifth root $U$ of $u$, and the
normalization has one node $UV=\pi^{m/5}$, $V^5=v'$, after
making $5\mid m$. This finite birational model is normal by the
hypersurface criterion and regularity in codimension one.

At zero the colliding exponents add to $7-v$, nonzero modulo five
for both $v=3,4$. At one they add to five. Each component cover
is connected because a mark has exponent prime to five.
On a component with $d$ ramification points every nontrivial
inertia group has order five, so
\[
 2g-2=5(-2)+d(5-1),\qquad
 g=\begin{cases}2&\text{if }d=3,\\ 0&\text{if }d=2.\end{cases}
\]
The node supplies the third ramification point in the first case.
Thus above zero two genus-two curves meet in one node. Above one
two rational curves meet in five nodes.
The toric ranks are respectively zero and four, by the normalization
sequence for the generalized Jacobian \cite[Ch.~9]{BLR}. There
is one gluing scalar per edge modulo the two vertex scalars with
common diagonal kernel. Resolving node thickness only subdivides
edges. Since the genus-four Jacobian is isogenous to a square,
each surface has potentially good reduction in the first case
and potentially totally toric reduction of rank two in the second.
For clarity, after a common extension giving semistable reduction,
an isogeny and an isogeny in the other direction with products
$[m]$ extend by the N\'eron mapping property. The maps on the
maximal tori of the connected special fibres then induce inverse
maps up to multiplication by $m$ on rational cocharacters.
The toric rank of the square is twice that of the surface. The two
calculations can thus be recorded as
\[
\begin{array}{c|c|c|c|c}
 \text{collision}&\text{genera}&\text{edges}
   &\text{toric rank of the Jacobian}&\text{toric rank of the surface}\\ \hline
 b\equiv0 &(2,2)&1&1-2+1=0&0\\
 b\equiv1 &(0,0)&5&5-2+1=4&2
\end{array}
\]
Here vertices and edges are counted on the nodal model before
subdivision. A semistable surface with zero toric rank has good
reduction.

\emph{Simplicity and the joint group.}
At the specified $p_i$ both genus-two component Jacobians admit
$P_5=\Q(\zeta_5)$ by the order-five deck transformation, which
has no invariant first cohomology because the quotient is rational.
They are geometrically simple. A product of nonisogenous elliptic
curves would embed $P_5$ by a unital projection into an elliptic
endomorphism algebra, whose commutative subfields have degree at
most two. In a square of an ordinary elliptic curve with imaginary
quadratic field $I$, the compositum $IP_5$ would embed in $M_2(I)$.
It has dimension four over $I$ since $P_5$ has only a real
quadratic subfield. Equality of dimensions would make that matrix
algebra commutative. In a supersingular square the endomorphism
algebra at $p_i$ is $M_2(D')$ with $D'$ a quaternion division
algebra by Deuring \cite{Deu}. The four orthogonal idempotents
of $P_5\otimes\Q_{p_i}=\Q_{p_i}^4$ cannot act faithfully in
dimension two over $D'$. In fact an embedding after scalar
extension is still injective by flatness. Writing $e_j$ for the
images of the four coordinate idempotents and $U=(D')^2$ as a
right vector space, we would have
\[
 U=\bigoplus_{j=1}^4 e_jU,\qquad
 2=\sum_{j=1}^4\dim_{D'} e_jU\ge4.
\]
The splitting of $P_5$ at $p_i$ is used precisely in this last case.

A geometric elliptic factor in a characteristic-zero surface would
specialize to an elliptic factor of the product of these component
Jacobians. Indeed after potential good reduction an idempotent
extends up to denominators by the N\'eron mapping property, and its
rank is unchanged on prime-to-residue-characteristic cohomology by
smooth proper base change. The specialized image has dimension one,
since its first cohomology has rank two. Its projections to the two
simple surface factors must both vanish, a contradiction. Thus the
characteristic-zero surface $B$ is geometrically simple. At $q_i$
take a common extension defining a basis of its endomorphisms and
giving the indicated toric reduction. Put
$\Delta=\operatorname{End}^0_{\overline\Q}(B)$ and let $T_B$
be the torus of the geometric special fibre. The N\'eron mapping
property gives a unital representation
\[
 \Delta\longrightarrow
 \operatorname{End}_{\Q}(X_*(T_B)\otimes\Q)\simeq M_2(\Q).
\]
The kernel is a proper ideal of a division algebra, hence zero.
The cocharacter space is a nonzero left vector space over $\Delta$,
so
$2=\dim_\Q\Delta\cdot\dim_\Delta(X_*(T_B)\otimes\Q)$.
The inclusion $E\subseteq\Delta$ and $[E:\Q]=2$ force $\Delta=E$. Consequently
the joint Hodge group after grouping isogeny classes is a product
of $\operatorname{Res}_{E/\Q}\mathrm{SL}_2$ by \ref{in:aux} and
its proof.

\emph{The single exceptional slot.}
Over $\C$
the two idempotents of $E\otimes\C$ split each $H^1$ into two planes
indexed by the embeddings of $E$. The centralizer acts
through one $\mathrm{SL}_2$ on each plane. As the idempotents are
real, complex conjugation preserves each plane, so it has one line
of each Hodge type, with circle weights $1,-1$.
The two notions of conjugation here are different. The
idempotents are indexed by the real embeddings of $E$. Complex
conjugation fixes each embedding. An automorphism over $\Q$
extending the nonidentity element of $\operatorname{Gal}(E/\Q)$
interchanges them for every surface simultaneously. This distinction
is needed for the multiplicity argument.

The full mirror factors act independently of the possible exceptional
factor and these surfaces, since none of the other Lie algebras can
contain a simple ideal projecting onto $\mathfrak{sp}_4$. After
removing the paired mirror factors, any invariant involving the
remaining single $V_t$ would give a nonzero Hodge map from $V_t$
to a Tate twist of a tensor of an odd number of auxiliary $H^1$'s.
Its image would have rational dimension at most four, with no repeated
circle weights, since the image is a quotient for the circle action.
Explicitly, if $k$ auxiliary positions remain, use their weight-one
sources $A_\nu$ and dualize $V_t$ by its polarization. The
identification on Hodge classes is
\[
 \left(V_t\otimes\bigotimes_{\nu=1}^k A_\nu\right)
             \left(\tfrac{3+k}{2}\right)^{(0,0)}_{\Q}
 \ \simeq\
 \operatorname{Hom}_{\rm HS}
 \left(V_t,\left(\bigotimes_{\nu=1}^k A_\nu\right)
                     \left(\tfrac{k-3}{2}\right)\right),
\]
where the superscript on the left denotes the rational vectors of
type $(0,0)$ in the twisted tensor. In particular $k$ is odd.
The target on the right has weight $k-(k-3)=3$.
The rational image is stable under the joint auxiliary Hodge group
because it is circle stable. Over $\C$ a simple type in the image has
highest weights $(a_j,b_j)$ in the two planes of each surface class.
The sum of all entries is odd, since the simultaneous central sign
acts by $-1$. The type is therefore distinct from its simultaneous
conjugate $(b_j,a_j)_j$. Both must occur in the rational image, of
dimension at least $2\prod_j(a_j+1)(b_j+1)$. Indeed
\[
 4\ \ge\ 2\prod_j (a_j+1)(b_j+1)\ \ge\ 4,
\]
where the second inequality follows from odd parity. Equality
forces exactly one entry equal to one and all others zero. The two
conjugate planes then give each of $1,-1$ twice. A quotient of
$V_t$ cannot have such a multiplicity, giving the contradiction. Thus the auxiliary Hodge classes alone remain,
and they are algebraic.

For the additional integral assertion use the stronger choice of
$q_i$. At such a place both surfaces of label $i$ have potentially
totally toric reduction, and every different original label has
potentially good reduction. A common simple factor would give an
isogeny over a finite extension, hence an isomorphism of rational
Tate modules away from $q_i$ after that extension. Inertia acts
through a finite group at a place of potentially good reduction and
through a nontrivial unipotent group after semistable extension at
a totally toric place \cite[Exp.~IX]{SGA7I}, a contradiction.
Equivalently, the putative isogeny would identify the rational
cocharacter spaces of the maximal tori after a common extension,
by the preceding quasi-inverse calculation. Their dimensions are
two and zero. Consequently a surface
class can be represented in at most one selected middle slot, even
if it occurs with high multiplicity there. The central sign in that
class excludes every such tensor. As the mirror indices also occur
only once, only exterior products of even classes survive. The integral calculation in \ref{in:int} proves the integral assertion.

To see that even the stronger choices are available, choose distinct
witness primes away from all offset denominators and from five. For
$q_i$ also avoid the divisors of the nonzero numbers
$(1+c_j-c_i)^5-1$ for all $j\ne i$. Nonvanishing follows since one
is the only rational fifth root of unity. Impose $n\equiv-c_i$
modulo $p_i$ and $n\equiv1-c_i$ modulo $q_i$. The Chinese remainder
theorem gives a full progression. The theorem applies on its large
positive tail.

\emph{Counting the exceptional integers.}
For the stronger $q_i$ condition alone the exceptional set admits
a sharper estimate. Write $c_i=a_i/b_i$ in lowest terms with
$b_i>0$. Take a finite set $S_i$ of primes containing five, the
divisors of all offset denominators and the prime divisors of the
numerators of $(1+c_j-c_i)^5-1$ for $j\ne i$. Any prime outside
$S_i$ dividing $b_i(n-1)+a_i$ gives an admissible $q_i$, since
$t_j$ then reduces to $1+c_j-c_i$. Except for at most one zero,
failure implies
\[
  1\le |b_i(n-1)+a_i|=\prod_{p\in S_i}p^{e_p}\ll_c N,
  \qquad 0\le e_p\ll_c 1+\log N .
\]
Each signed product determines at most one $n$. Hence the number
of failures for this $q_i$ is $O_c((1+\log N)^{|S_i|})$.
Only the split primes $p_i$ require a sieve.

For density one, the requirement on $p_i$ permits a single
residue class at every sufficiently large prime congruent to one
modulo five. For a finite list of these primes the natural density
of integers missing the required class at every prime is the product
$\prod_p(1-1/p)$. This tends to zero. For completeness, for real
$\sigma>1$ the Euler products for the four characters modulo five
give
\[
 \sum_{\chi\bmod5}\log|L(\sigma,\chi)|
       =4\sum_{p\equiv1\bmod5}p^{-\sigma}+O(1)
          \qquad(\sigma\downarrow1),
\]
by character orthogonality, since prime powers of exponent at least
two contribute a bounded sum. The principal term has a pole before
taking logarithms. The other $L$-values are continuous at one by
bounded partial sums of the characters. For the quadratic character
each block beginning at $b=5m+1$ contributes
$1/b-1/(b+1)-1/(b+2)+1/(b+3)>0$ at one. For the two nonreal
characters the real part of each block is $1/b-1/(b+3)>0$.
Hence the other logarithms stay bounded. This proves the
divergence and hence the density statement by finite union.

For the quantitative estimate keep just the allowed primes
$p\equiv1\bmod5$ with finitely many exclusions as above. Write
$\mathcal D_R$ for the squarefree products of allowed primes at
most $R$ (the bound is on the product) and put
$G(R)=\sum_{d\in\mathcal D_R}1/\varphi(d)$.
At $\sigma=1+1/\log x$ the tail $\sum_{p>x}p^{-\sigma}$
is $O(1)$ by the Chebyshev estimate $\pi(t)\ll t/\log t$
and partial summation, since the resulting integral is bounded by
a constant times $\int_1^\infty e^{-u}\,du/u$. Thus
$\sum_{p\le x,\ \mathrm{allowed}}1/p\ge\frac14\log\log x-O(1)$.
In the expansion of $\prod_{p\le x}(1+1/(p-1))$ over allowed primes,
the terms have weights $1/\varphi(d)$ and the weighted mean of
$\log d$ is $\sum_{p\le x}(\log p)/p\ll\log x$, again by Chebyshev.
Choosing $x=R^\eta$ for a sufficiently small fixed $\eta>0$ puts
at least half the total weight at $d\le R$ by Markov's inequality.
The Euler product is at least a constant times $(\log x)^{1/4}$
by taking logarithms. Hence $G(R)\gg(\log R)^{1/4}$.

For one requirement let $n_d$ be its unique residue modulo $d$
from the Chinese remainder theorem. For $d,m\in\mathcal D_R$ set
\[
 y_m=\frac{\mu(m)}{\varphi(m)G(R)},\qquad
 \lambda_d=d\sum_{d\mid m}\mu(m/d)y_m .
\]
Then $\lambda_1=1$, $|\lambda_d|\le d$ and
$\sum_{d\in\mathcal D_R,\,m\mid d}\lambda_d/d=y_m$ by M\"obius
inversion. Explicitly, on interchanging the two finite sums one
obtains
\[
 \sum_{\substack{d\in\mathcal D_R\\m\mid d}}\frac{\lambda_d}{d}
  =\sum_{\substack{a\in\mathcal D_R\\m\mid a}}y_a
       \sum_{m\mid d\mid a}\mu(a/d)=y_m .
\]
All intermediate divisors are allowed because $\mathcal D_R$
is closed under divisors. An integer
missing every allowed witness contributes one to the square below.
Counting one residue modulo each least common multiple gives
\begin{align*}
 \#\{\text{failures up to }N\}
 &\le\sum_{n\le N}\left(\sum_{\substack{d\in\mathcal D_R\\ n\equiv n_d\bmod d}}
               \lambda_d\right)^2\\
 &=N\sum_{d,e\in\mathcal D_R}\frac{\lambda_d\lambda_e}{[d,e]}
      +O(R^4)
  =N\sum_{m\in\mathcal D_R}\varphi(m)y_m^2+O(R^4).
\end{align*}
To check both estimates, for every $d,e$ the two residue
conditions restrict $n$ to one class modulo $[d,e]$. The
discrepancy from $N/[d,e]$ is at most one. Summing these errors
costs at most $(\sum_{d\le R}d)^2=O(R^4)$. For the main term one has
\[
 \sum_{d,e\in\mathcal D_R}\frac{\lambda_d\lambda_e}{[d,e]}
 =\sum_{m\in\mathcal D_R}\varphi(m)
      \left(\sum_{\substack{d\in\mathcal D_R\\m\mid d}}
                           \frac{\lambda_d}{d}\right)^2
 =\frac1{G(R)^2}\sum_{m\in\mathcal D_R}\frac1{\varphi(m)}
 =\frac1{G(R)}.
\]
Here $de/[d,e]=\sum_{m\mid d,e}\varphi(m)$ and every allowed $m$
is squarefree. Set $R=N^{1/5}$, so the error $O(N^{4/5})$ is
absorbed by $O(N/(\log N)^{1/4})$. Taking the finite union over
$i$ and adding the polylogarithmic exceptions for the $q_i$ proves
the bound. The proof requires a witness for each
condition. Distinct primes can be used in constructing the specified
progression, but distinctness across different conditions is
unnecessary for the density assertion.
\label{idx:en9}\end{proof}

\subsection{Removing the prime conditions along translates}

The local conditions in Corollary~\ref{hd:original} have served two
purposes. They determine the geometric endomorphisms of each auxiliary
surface and separate different labels. For fixed offsets the same
information at infinitely many points suffices for a statement
outside a finite set.

\begin{lem}\label{lem:endtranslate}
For all but finitely many rational $x$ for which the fibres are
smooth and nonzero, all $A_{v,x+c_i}$ of
Proposition~\ref{prop:curves} have geometric endomorphism algebra
$E=\Q(\sqrt5)$. Surfaces with different indices $i$ have no nonzero
geometric homomorphisms.
\end{lem}
\begin{proof}\label{proof:loc10}\phantomsection\label{idx:st101}
On a nonempty open of the affine $x$-line over $\Q$, take the product
of all the Jacobians $J_{v,i}=\operatorname{Jac}(C_{v,x+c_i})$ for
$v=3,4$. These give an abelian scheme, by spreading out the smooth
projective curves at the generic point and taking their relative
Jacobians. The specialization theorem of Orr, Skorobogatov and
Zarhin \cite[Theorem~A.2]{OSZ}, applied with degree bound one, gives
an isomorphism of geometric endomorphism rings from the geometric
generic fibre to every rational fibre outside a finite set. The
product idempotents specialize to the corresponding idempotents, so
the same assertion holds separately for each diagonal and off-diagonal
block. Pick a point outside this set on the progression in the proof
of Corollary~\ref{hd:original} with every index selected. At that
point the diagonal algebras up to isogeny are $M_2(E)$ and the blocks
between distinct indices vanish. These statements therefore hold
everywhere outside the finite set. Since $J_{v,i}\sim A_{v,x+c_i}^2$
and $E$ acts on each surface, division of the dimension of the
diagonal algebra by four proves the assertion. In particular these
surfaces are simple, by complete reducibility. No distinction of
the two types at the same index has been assumed.
\label{idx:en101}\end{proof}

\begin{lem}[One original in a matching]\label{lem:oneoriginal}
Let $T=H^3(W_t,\Z)$ and $L=H^3(D_t,\Z)$ for a smooth parameter.
Let $u:T\to L$ be graph pullback. In $L\otimes T^{\otimes b}$ the
images under $u\otimes 1$ of the complete symplectic matchings in
$T^{\otimes (b+1)}$ span a saturated lattice for every $b\ge0$.
\end{lem}
\begin{proof}\label{proof:loc11}\phantomsection\label{idx:st102}
Write $v$ for the adjoint trace. First $u\bmod p$ is a nonzero map
for every prime. For $p\ne5$ this follows from $vu=125$. To treat
five we only need the endomorphism $uv=\sum_{h\in H}h^*$ of $L$,
where $H$ is the product-one diagonal group. By parallel transport
in the smooth original pencil this sum may be computed at the
Fermat fibre. Write $G=\mu_5^5/\mu_5$ for its diagonal group and
$u_i$ for the five coordinate rotations by a fixed primitive root.
In the middle homology, which is primitive, Pham's generator $a$
has intersection formula \cite[Corollary~2.2]{Loo}
\[
       \sum_{g\in G}(a,ga)g=\pm\prod_{i=0}^4(1-u_i).
\]
Using the inverse action just changes the overall sign. Map this
identity to $\Z[G/H]$, where every $u_i$ maps to the same generator
$x$. There
\[
     (1-x)^5=-5x+10x^2-10x^3+5x^4.
\]
The coefficient of $x$ gives a pairing of $a$ against the $H$-sum
of $u_0a$ equal to $\pm5$. Thus $uv$ is not divisible by $25$.
Divisibility of $u$ by five would imply the same for its adjoint
by unimodularity, a contradiction.

By \ref{in:int} a lattice basis for the span before applying $u$
stays independent over $\overline{\F}_p$. Every linear combination
$R$ of these reductions is invariant under the full symplectic
group over $\overline{\F}_p$, since each matching is invariant.
If $R\ne0$, the image of the contraction map
\[
        (T_{\overline{\F}_p}^{\,\vee})^{\otimes b}
                  \longrightarrow T_{\overline{\F}_p}
\]
is a nonzero stable subspace. It is the whole space since every
nonzero vector extends to a symplectic basis, also in characteristic
two. Consequently $(u\otimes 1)R\ne0$. Independence holds after
applying $u$ modulo every prime, which is the assertion by Smith
normal form. This proof does not assert saturation of $u(T)$ in $L$.
\label{idx:en102}\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:mixed}]\label{proof:loc12}\phantomsection\label{idx:st103}\phantomsection\label{proof:mix}
Apply Theorem~\ref{hd:gap} and Lemma~\ref{lem:endtranslate} with
their common threshold. In a rational K\"unneth component split
each original middle slot using \ref{in:geom}. The full mirror factors
act independently by Theorem~\ref{hd:gap} and the simple-ideal
argument in Corollary~\ref{hd:original}. Their invariants come from
complete matchings. A remaining exceptional mirror slot can occur
only once. The single-slot argument in that corollary applies
verbatim, since the auxiliary endomorphism algebras are now $E$ and
we may group the surfaces by isogeny. It excludes that slot, even
with arbitrarily many auxiliary positions. The auxiliary invariants
are algebraic by \ref{in:aux}, proving the rational assertion.

Now let $e_i\le1$. A term with a nonzero auxiliary slot has exactly
one occurrence from its surface class, by Lemma~\ref{lem:endtranslate}.
The central sign of that class excludes invariants. The rational
Hodge space therefore consists of products of even classes and
mirror matchings, with at most one slot per index pulled back by $u$.
The K\"unneth decomposition over $\Z$ is direct and torsion free.
In each summand these products span a saturated lattice by
\ref{in:int} and Lemma~\ref{lem:oneoriginal}, since tensor products
of direct summands of free lattices are direct summands. All these
classes are integral cycles, by the middle diagonal and the integral
graph correspondence. This proves the integral assertion without
splitting any original lattice integrally.
\label{idx:en103}\end{proof}

\begin{cor}[Flags over number fields]\label{cor:flags}
Fix $r\ge1$, pairwise distinct $c_i\in\Q$ and positive integers
$h,d$. In the common Betti marking let $\mathcal B$ be the
symplectic flag variety and let $\Phi_n=(\mathcal F(V_{n+c_i}))_i$.
There exist $b_0>0,n_0$ depending only on $h,d$ and the offsets
with the following property. For every integer $n\ge n_0$, number
field $E\subset\C$ and closed $E$-subvariety $Z\subset\mathcal B^r$
defined by at most $h$ multihomogeneous Pl\"ucker equations of
multidegrees bounded componentwise by $d$,
\[
 \operatorname{codim}_{\mathcal B^r} Z\ge4,\qquad \Phi_n\in Z
 \quad\Longrightarrow\quad
 [E:\Q]\ge b_0 H(n)^{1/(10r)}.
\]
For the projection to any nonempty set of $m$ indices, the same
assertion holds with exponent $1/(10m)$ and codimension measured
in $\mathcal B^m$. The coefficients and the field may vary with $n$.
\end{cor}
\begin{proof}\label{proof:loc13}\phantomsection\label{idx:st10}
Fix a nonempty list, first of length $r$. Apply the incidence
construction in the proof of Theorem~\ref{hd:gap} over $E$.
There are $r$ flag projections with fibres of dimension six and
at most three common transporter parameters. The eliminated
image has dimension at most
\[
          6r+(4r-4)+3=10r-1<\dim X_{1/n}.
\]
For the prescribed $h,d$ the finite stratification of coefficients
there gives an integer $D\ge1$ independent of the number field.
Taking a product of the separating equations in the finitely many
transporter charts gives $P_E$ of degree at most $D$ with
\[
 P_E(G(1/n))=0,\qquad P_E|_{X_{1/n}}\ne0.
\]
The argument uses no $E$-linear interpretation of Hodge morphisms.
To spell out the descent, for a separating equation $P_E$ and
a normal closure $L_E$ of $E$ set
\[
 \mathcal N(P_E)=\prod_{\iota:E\hookrightarrow L_E}\iota(P_E).
\]
The Galois group permutes the factors. The ideal of $X_{1/n}$
in $L_E[Y]$ is stable under this permutation action on coefficients
and prime by geometric irreducibility. Hence $\mathcal N(P_E)$
is outside that ideal. Its value at the tuple is zero by the given
embedding, without conjugating any analytic value. Therefore
$D[E:\Q]>b_XH(n)^{1/(10r)}$. If the condition uses only a
sublist of $m$ indices, the same proof on that sublist gives
exponent $1/(10m)$. For a fixed list the minimum of the finitely
many corresponding constants is positive.
\label{idx:en10}\end{proof}

\section{Numerical relations and Yukawa coupling}\label{sec:yuk}
Only the graph density and height steps leading to \eqref{hd:BA}
are used in this section. The conclusion about Hodge exceptions and
the elimination on flags are unnecessary.
\begin{cor}[Degree of numerical relations]\label{hd:degree}
For $r\ge1$ fix pairwise distinct $c_i\in\Q$. Write
\[
 F(z)=\sum_{k\ge0}\frac{(5k)!}{5^{5k}(k!)^5}z^k,\qquad
 v_n=\big((\theta^jF)((n+c_i)^{-5})\big)_{\substack{1\le i\le r\\0\le j\le3}} .
\]
There exist $b_4>0,n_0$ depending only on the offsets such that
for every integer $n\ge n_0$, every number field $E\subset\C$
and every nonzero $f\in E[X_1,\ldots,X_{4r}]$,
\[
      f(v_n)=0\quad\Longrightarrow\quad
      [E:\Q]\deg f\ge b_4 H(n)^{1/(4r)}.
\]
\end{cor}

\begin{proof}\label{proof:loc14}\phantomsection\label{idx:st11}
These numbers are precisely the first rows of the $G_i(1/n)$, since
the lower unipotent exponentials preserve the first rows. On $X_{1/n}$
these rows vary independently over all nonzero rows by symplectic
transitivity. Over $U$ the projected graph closure is therefore
the full affine $4r$-space in each fibre. Indeed the inverse image
of any closed set containing the projected graph contains the dense
original graph and hence all of $X$. The image of $X$ contains the
product of the open sets of nonzero rows. Consequently the entries
have transcendence degree $4r$ over $\Q(s)$. The ordinary transcendence degree also remains $4r$
after adjoining all derivatives, since
each first row $v_i$ satisfies
$v_i'=v_i A(u_i)u_i'$ by the zero first row of $N$.
Explicitly, in the notation of the Euler system,
\[
 \frac{dv_i}{ds}=\frac{5}{s(1+c_i s)}\,v_i E(z_i),
 \qquad z_i=\left(\frac{s}{1+c_i s}\right)^5 .
\]
This follows from $u_i'=1/(1+c_i s)^2$ and $A(u_i)=5E(z_i)/u_i$.
Specifically, put $C_i=5E(z_i)/(s(1+c_i s))$, let $C_{i,0}=I_4$
and define $C_{i,m+1}=C_i C_{i,m}+C_{i,m}'$. Induction gives
\[
 \frac{d^m v_i}{ds^m}=v_i C_{i,m},\qquad
 C_{i,m}\in M_4(\Q(s))\quad(m\ge0).
\]
No new field generators arise upon differentiating. In particular,
the dimension
to use in the height estimate is the transcendence degree of the
projected tuple with derivatives, and the fibre for its dimension
test really is $\mathbb A^{4r}$, including the zero rows in its
closure.
Apply the height argument of \eqref{hd:BA} to this smaller tuple with
$\lambda=4r$.

For arbitrary $E$ multiply the polynomial, in independent formal
variables, over all embeddings $E\hookrightarrow\C$. The product is
rational, is nonzero by the integral domain property, has degree
$[E:\Q]d$, and vanishes at the point by the given embedding. The
rational bound thus gives the stated uniform inequality even when
$E$ varies with $n$.
\label{idx:en11}\end{proof}

\subsection{A numerical application to the mirror map and the Yukawa coupling}
Put $q=z/5^5$. In the normalization of
\cite[p.~5]{GJR}, let $F_1$ denote the log-free part of the first logarithmic
solution $y=F\log z+F_1$ of the preceding Frobenius basis. Thus
\[
 F_1=\sum_{k\ge1}\frac{(5k)!}{(k!)^5}\,5(H_{5k}-H_k)q^k,\qquad
 Q_{\rm mir}=q\exp(F_1/F),\qquad D=\theta\log Q_{\rm mir},
\]
where $H_m=\sum_{j=1}^m1/j$. Indeed the $k$th factorial ratio
$c_k(x)$ in the Frobenius expansion has logarithmic derivative
\[
 \frac{c_k'(0)}{c_k(0)}=
   5\sum_{j=0}^{k-1}\sum_{i=1}^4\frac1{5j+i}
          -4\sum_{j=1}^k\frac1j
     =5H_{5k}-5H_k .
\]
The multiples of five omitted in the double sum contribute
$H_k$ after multiplication by five. Thus in the notation of
\cite[p.~5]{GJR} we have $I_0=F$, $I_1=F_1$ and
$I_{1,1}=1+q\,d(F_1/F)/dq=D$.
Consider the flat-coordinate Yukawa coupling, evaluated at the mirror
map and normalized by the classical triple intersection,
\[
             Y(z)=\frac{5}{(1-z)F(z)^2 D(z)^3}.
\]
For the enumerative interpretation at genus zero see
Givental \cite{Giv}. Here the formula
also follows directly on the variation. If $\Omega$ is the Euler
generator, put $k=\langle\Omega,\theta^3\Omega\rangle$.
Orthogonality of the Hodge filtration gives
$\langle\Omega,\theta^b\Omega\rangle=0$ for $0\le b\le2$.
Twice differentiating the last zero, or differentiating
$\langle\theta\Omega,\theta^2\Omega\rangle=-k$, gives
$2\theta k=\langle\Omega,\theta^4\Omega\rangle$.
The Picard--Fuchs equation
$\theta^4-z\prod_{j=1}^4(\theta+j/5)$ gives
$\theta k=zk/(1-z)$. Normalizing the form by $F$ and taking the
derivative $D^{-1}\theta$ contributes $F^{-2}D^{-3}$, since lower
derivatives pair to zero. The leading constant is set to five.
Indeed $F=1+120q+O(q^2)$ and $F_1=770q+O(q^2)$, so
$D=1+770q+O(q^2)$ and $Y=5+2875q+O(q^2)$. Since
$Q_{\rm mir}=q+O(q^2)$ the same linear coefficient occurs in the
flat coordinate. Replacing $q$ by $z$ in the prefactor of the mirror
map would rescale that coefficient by $5^{-5}$.

\begin{prop}[Logarithmic minors]\label{prop:minor}
On any common branch of $F$ and $y=F\log z+F_1$ continued from
$0<z<1$, set $v_j=\theta^j F$, $w_j=\theta^j y$ for $0\le j\le3$
and $M_j=v_0w_j-v_jw_0$ for $1\le j\le3$. As identities of
meromorphic functions,
\[
 \begin{aligned}
 M_1&=F^2+F\theta F_1-F_1\theta F=F^2D,\\
 M_2&=\theta M_1,\qquad
 (1-z)M_1^3Y=5F^4 .
 \end{aligned}
\]
For every algebraic $z\ne1$ where $F,M_1$ are finite and
$M_1(z)\ne0$ one has $Y(z)\in\Q(z,F(z),M_1(z))$. On the
power-series branch at all real $0\le z<1$,
\[
                M_1(z)\ge F(z)^2>0,\qquad Y(z)>0.
\]
\end{prop}
\begin{proof}\label{proof:loc15}\phantomsection\label{idx:st12}
Expanding the two determinants before using the mirror map gives
\begin{align*}
 M_1&=F\big((\theta F)\log z+F+\theta F_1\big)
                    -(\theta F)(F\log z+F_1)\\
    &=F^2+F\theta F_1-F_1\theta F
      =F^2(1+\theta(F_1/F)),\\
 \theta M_1&=(\theta F)(\theta y)+F\theta^2y
             -(\theta^2F)y-(\theta F)(\theta y)=M_2.
\end{align*}
Since $\theta\log q=1$, this gives $M_1=F^2D$. Hence
$F^2D^3=M_1^3/F^4$ on the open set $F\ne0$.
The identity for $Y$ extends to the common meromorphic domain by
analytic continuation, even at $F=0$ when $M_1\ne0$. For $k\ge0$ put
$b_k=5(H_{5k}-H_k)$, with $H_0=0$. This is strictly increasing,
since $\sum_{j=1}^5(5k+j)^{-1}>5/(5k+5)$. With
$A_k=(5k)!/(k!)^5$, collect the terms of degree $m$ in $q$.
\[
 \begin{aligned}
 [q^m](M_1-F^2)
   &=\sum_{k+l=m} A_k A_l\,k(b_k-b_l)\\
   &=\sum_{\substack{k+l=m\\k>l}}
                     A_k A_l(k-l)(b_k-b_l)\ \ge\ 0 .
 \end{aligned}
\]
Here the diagonal vanishes and interchanging $k,l$ gives the
second identity. In particular $M_1(0)=F(0)^2=1$, and for $z>0$
the term with $(k,l)=(1,0)$ makes the inequality strict.
The ratio test gives convergence for $|z|<1$ and on the displayed
real interval the denominator of $Y$ is strictly positive.
We make no deduction of
nonvanishing on the full complex disk merely from convergence.
\label{idx:en12}\end{proof}

\begin{cor}[Joint degree bound]\label{hd:yukawa}
Fix $r\ge1$ and pairwise distinct $c_i\in\Q$. At $z_i=(n+c_i)^{-5}$
form either of the two tuples
\[
 L_n(B)=\big(F,\theta F,\theta^2F,\theta^3F,B,\theta B\big)_{z=z_i,\ 1\le i\le r},
                  \qquad B\in\{D,Y\}.
\]
There exist $b_6>0,n_0$ depending only on the offsets such that
for both choices, every integer $n\ge n_0$, every number field
$E\subset\C$ and every nonzero $f\in E[X_1,\ldots,X_{6r}]$ satisfy
\[
       f(L_n(B))=0\quad\Longrightarrow\quad
       [E:\Q]\deg f\ge b_6 H(n)^{1/(6r)} .
\]
\end{cor}
\begin{proof}\label{proof:loc16}\phantomsection\label{idx:st13}\label{proof:deg}
\emph{Step 1. A smaller system.}
Write $v,w$ for the first two rows of $G_i(s)$, with the index $i$
temporarily suppressed. Let $p=v\wedge w$ with six entries
$p_{jk}=v_jw_k-v_kw_j$ for $0\le j<k\le3$. These and the four entries
of $v$ are $G$-functions. Indeed for $A_i=A(u_i)u_i'$ the system is
\[
       v'=vA_i,\qquad w'=wA_i-5v/s,\qquad
       p'=(vA_i)\wedge w+v\wedge(wA_i).
\]
The last expression is the induced linear Lie algebra action on
$\bigwedge^2$, since the extra term $\frac{-5}s v\wedge v$ vanishes.
Products satisfy the coefficient and denominator bounds by convolution.
Thus the ten entries per label form a closed rational system, and
adjoining derivatives does not increase transcendence degree.
The subtraction of a multiple of the first row from the second leaves
$p$ unchanged.
Indeed, if $R_a$ denotes the $a$th row of $R(u_i)$, the second
row in the Frobenius system and the second row after extracting the
common logarithm are respectively
\[
 w_{\rm Fr}=R_1+5\log u_i\,R_0,\qquad
 w=R_1-5\log(1+c_i s)\,R_0=w_{\rm Fr}-5\log s\,v.
\]
This also checks the coefficient $5$ in the row equation despite
the use of the Euler variable $z$. Therefore, on the chosen branch $p_{0j}=M_j$ with
$y$ as in Proposition~\ref{prop:minor}. In particular
\[
 M_1=F\theta y-y\theta F=F^2 D,\qquad M_2=\theta M_1 .
\]

\emph{Step 2. The projected graph.}
On the matrix torsor $X_s$ the row $v$ is an arbitrary nonzero
row and the constraint on $w$ is
$vB(u_i)^{-1}w^{\mathsf t}=(J_0^{-1})_{01}$.
Indeed $Y_i^{\mathsf t}J_0Y_i=B(u_i)$ implies
$Y_i B(u_i)^{-1}Y_i^{\mathsf t}=J_0^{-1}$.
The right side of the row constraint is zero. In fact
$N^{\mathsf t}J_0+J_0N=0$ at position $(1,3)$ gives
$(J_0)_{23}=0$. Thus the last two coordinate vectors span a
Lagrangian plane and their annihilator, spanned by the first two
coordinate covectors, is isotropic for $J_0^{-1}$.
Here is an explicit completion argument. For an alternating
form $\langle\,,\,\rangle$ and independent isotropic rows $v,w$
spanning an isotropic plane, the two linear functionals given by
pairing with $v,w$ are independent. Choose $b_1,b_2$ with
$\langle v,b_j\rangle=\delta_{1j}$ and
$\langle w,b_j\rangle=\delta_{2j}$. Replacing $b_2$ by
$b_2+\langle b_1,b_2\rangle v$ leaves these values unchanged and
makes $\langle b_1,b_2\rangle=0$. Complete both the first two
coordinate rows for $J_0^{-1}$ and the prescribed rows for
$B(u_i)^{-1}$ this way. The linear map taking the former basis
to the latter is an isometry. Its matrix $Y_i$ for right
multiplication on rows has exactly the required first two rows
and satisfies $Y_i B(u_i)^{-1}Y_i^{\mathsf t}=J_0^{-1}$.

In the affine coordinates $(v,p)$ the closure of the image of this
factor of $X_s$ is exactly the set
\[
        v\wedge p=0,\qquad p\wedge p=0,\qquad
             \sum_{j<k}(B(u_i)^{-1})_{jk}p_{jk}=0.
\]
In coordinates the first two sets of equations read
\[
 v_jp_{kl}-v_kp_{jl}+v_lp_{jk}=0\quad (j<k<l),
 \qquad p_{01}p_{23}-p_{02}p_{13}+p_{03}p_{12}=0.
\]
The last linear contraction has no factor of two because summing
over $j<k$ already combines the two terms in each $p_{jk}$.
For instance, on $p_{01}\ne0$, take
\[
 u=(1,0,-p_{12}/p_{01},-p_{13}/p_{01}),\qquad
 b=(0,p_{01},p_{02},p_{03}).
\]
Then $u\wedge b=p$ by the Pfaffian equation. Permutation of the
coordinates treats every other nonzero chart.
For $p\ne0$ the middle equation thus says that $p$ is
decomposable. The final equation says its plane is isotropic and the
first places $v$ in that plane. When $v\ne0$ one can thus choose
$w$ with $p=v\wedge w$ and extend the pair as above. If $v=0$ and
$p\ne0$, scale a nonzero first row to zero and its companion
reciprocally. For $p=0$ and $v\ne0$ scale a companion in the
orthogonal hyperplane to zero. The origin is also a limit. These
equations are regular over $U$. They bound the projected graph closure
from above, while density of the full graph gives the reverse
inclusion fibre by fibre as in Corollary~\ref{hd:degree}. Hence
all these fibres are geometrically irreducible, being closures
of images of the irreducible torsors.

\emph{Step 3. The dimension and change of coordinates.}
For $v_0\ne0$ there is a unique representative for $w$ modulo $v$
with $w_0=0$. Put $k=B(u_i)_{03}$. Orthogonality of the filtration
gives $B_{01}=B_{02}=0$, so invertibility gives $k\ne0$.
The first column of $B$ then gives $(v B^{-1})_3=-v_0/k$.
Consequently the isotropy equation determines $w_3$ from the free
coordinates $w_1=M_1/v_0$, $w_2=M_2/v_0$. In particular every
$v$ with $v_0\ne0$, every $M_1\ne0$ and every $M_2$ occur and determine
$p$. These six coordinates are birational coordinates on the projected
fibre. The construction is rational over $\Q(s)$ and works independently
for each factor. Thus the joint tuple $(v_i,p_i)_i$ has
$\lambda=6r$, and the graph fibres have that same dimension over $U$.

To exhibit the degrees, write $a=z/(1-z)$ at the argument of a given
factor. The two changes of coordinates are
\begin{align*}
 D&=M_1/F^2,&
 \theta D&=(F M_2-2v_1 M_1)/F^3,\\
 Y&=\frac{5F^4}{(1-z)M_1^3},&
 \theta Y&=\frac{5\big((4F^3v_1+aF^4)M_1-3F^4M_2\big)}
                         {(1-z)M_1^4}.
\end{align*}
The first change is birational where $F\ne0$. For the second, at
fixed $v$ with $F\ne0$, every nonzero $Y$ determines $M_1$ up to
a cube root of unity and the coefficient of $M_2$ in $\theta Y$ is
nonzero. This proves dominance. At the numerical point all denominators
are nonzero for large $n$ by Proposition~\ref{prop:minor}.

One can verify the finite ambiguity by writing $U_1=M_1$,
$U_2=M_2$, $T=\theta Y/Y$. For fixed $v$,
\[
 U_1^3=\frac{5F^4}{(1-z)Y},\qquad
 U_2=\frac{U_1}3\left(4v_1/F+a-T\right),\qquad
 \det\frac{\partial(Y,\theta Y)}{\partial(U_1,U_2)}
       =\frac{9Y^2}{U_1^2}.
\]
Both diagonal entries of the triangular Jacobian are $-3Y/U_1$.
The three preimages on this open chart differ by simultaneous
multiplication of $U_1,U_2$ by a cube root of unity. For the other
change the inverse is $U_1=F^2D$,
$U_2=F^2\theta D+2Fv_1D$.

\emph{Step 4. The degree estimate.}
Take the coefficient norm as in Corollary~\ref{hd:degree}, obtaining
a nonzero rational polynomial of degree $d'=[E:\Q]d$. At a fixed
$n$ the constants $z_i,a_i$ in the substitution are rational.
Use the common denominator $M_{1,i}^4$ for the six entries of label
$i$ in the second change, and $F_i^3$ in the first. Numerators and
denominators have total degree at most five per label in the entries
of $(v_i,p_i)$. The product of these denominators over $i$, raised
to $d'$, clears the relation to a polynomial of degree at most
$5rd'$.
For example write each local coordinate as
$N_{ij}/B_i$, $1\le j\le6$. A monomial with exponents $e_{ij}$,
$e_i=\sum_j e_{ij}$ and $\sum_i e_i\le d'$ becomes
\[
    \prod_{i=1}^r\left(B_i^{\,d'-e_i}\prod_{j=1}^6 N_{ij}^{e_{ij}}\right),
 \qquad
    \deg\le\sum_{i=1}^r \big(5(d'-e_i)+5e_i\big)=5rd'.
\]
At specialization the rational constants $z_i$ do not carry
degree in the fibre variables. By dominance the result is nonzero on the fibre, yet it
vanishes at the specified point. Apply the quantitative argument of
\eqref{hd:BA} to the projected tuple with $\lambda=6r$. Its proper
intersection criterion has just been verified. Hence
$5rd'>b_{\mathbf g}H(n)^{1/(6r)}$ for large $n$. Taking
$b_6=b_{\mathbf g}/(5r)$ proves the claim.

A rational entry gives a degree-one relation over $\Q$, and any
algebraic entry gives a linear relation over the number field it
generates. This proves Theorem~\ref{main:deg}. These bounds concern
specializations with increasing $n$ and do not settle algebraic
independence at a prescribed point or any assertion about the
exponential $Q_{\rm mir}$ itself.
\label{idx:en13}\end{proof}

\section{The differential field at prescribed parameters}\label{sec:field}

Keep the notation of Section~\ref{hd:gapsection} and use indices
$0,1,2,3$. Write $P$ for the comparison matrix in the Euler frame,
$J$ for the rational Betti cup matrix, $B$ for the de Rham cup matrix
and $N_B$ for the rational logarithm of local monodromy at $u=0$.
Here $P$ is a matrix and $\mathsf P$ denotes the period orbit input.
All computations first take place on a sector and then continue along
the chosen path.

\begin{lem}[Two rational Betti rows]\label{lem:rows}
Use the rational Betti marking and the Euler frame on the chosen
sector, and transport them along any fixed continuation path.
There are independent $\delta,\epsilon\in(\Q^4)^\vee$ and a
constant $\gamma\in\C$ such that, with $v,w$ as in
Proposition~\ref{prop:minor},
\[
 \begin{gathered}
 \delta N_B=0,\qquad \epsilon N_B=\delta,\qquad
                 \delta J^{-1}\epsilon^{\mathsf t}=0,\\
 \delta P=\tau^3v,\qquad \epsilon P=\frac{\tau^2}{5}w+\gamma v .
 \end{gathered}
\]
For $j=1,2,3$ the following expression is independent of the
chosen rational lift $\epsilon$ of $\delta$.
\begin{equation}\label{eq:min}
 M_j=\frac5{\tau^5}
 \big((\delta P)_0(\epsilon P)_j-(\delta P)_j(\epsilon P)_0\big).
\end{equation}
\end{lem}
\begin{proof}\label{proof:loc17}\phantomsection\label{idx:st14}
The rationality of the first covector uses the residue normalization in
\cite[Lemma 9.1, pp.~36--37]{Pineda}. In the quotient torus put
$y_i=x_i^5/(5t\prod x_a)$ so the five variables have sum one and
product $q$. Eliminating one of them gives the denominator below.
On the fixed smooth complete toric ambient space $B_{\rm tor}$ of
\cite[\S\S2,9]{Pineda}, the toric logarithmic volume has divisor minus
the boundary, while this Laurent denominator has divisor the compact
hypersurface $W_t$ minus the same boundary. Their ratio has only its
simple hypersurface pole. Its residue is the chosen $\Omega$ over
$\Q(u)$. Integrate
\[
 \frac{d\log y_1\wedge\cdots\wedge d\log y_4}
 {1-\sum_{a=1}^4 y_a-q/(y_1y_2y_3y_4)}
\]
on the four-torus $\mathbb T_\rho$ defined by $|y_a|=\rho$, for
$4\rho+|q|\rho^{-4}<1$. The geometric expansion converges uniformly
there.
For example $\rho=1/5$ works whenever $|z|<1$ since
$4\rho+|q|\rho^{-4}=(4+|z|)/5$. Uniform absolute convergence
permits integration term by term. With the positive product
orientation the integral of a Laurent monomial is
\[
  \int_{\mathbb T_\rho} y_1^{m_1}\cdots y_4^{m_4}
       \bigwedge_{a=1}^4 d\log y_a
       =\tau^4\prod_{a=1}^4 {\bf1}_{m_a=0}.
\] If the inverse monomial has exponent $k$, a constant term
requires exponent $k$ on each other monomial and has coefficient
$(5k)!q^k/(k!)^5$. Integration gives $\tau^4F$.

The first coordinate cocharacter extends across zero by properness
of $B_{\rm tor}$. The torus action of the other three circles on its
filling disc gives a bounding chain in $B_{\rm tor}$. The homology
sequence, with integral coefficients and the Thom isomorphism for the
complex normal line, contains
\[
 H_3(W_t)\simeq H_5(B_{\rm tor},B_{\rm tor}\setminus W_t)
 \xrightarrow{\partial}H_4(B_{\rm tor}\setminus W_t)
       \longrightarrow H_4(B_{\rm tor}).
\]
Thus $[\mathbb T_\rho]=\partial\delta$ for a three-cycle $\delta$.
The tube map is compatible with local parallel transport of smooth
pairs, and the fixed torus varies continuously in the complement on
our sector. Transporting one chosen lift gives the required flat
covector. The normal circle integrates the logarithmic residue to
$\tau\int_\delta\Omega$, choosing the orientation accordingly.
Locally, for a defining parameter $w$ of $W_t$, the integrand
has the form $(dw/w)\wedge\widetilde\Omega+\eta$ with
$\widetilde\Omega|_{W_t}=\Omega$ and $\eta$ regular. Integration
over the shrinking normal circle gives $\tau\Omega$ from the first
term and zero in the limit from the second. Homology invariance
makes this limiting equality independent of the tube radius.
In particular
\[
 \tau^4 F=\int_{\partial\delta}
   \frac{\bigwedge_{a=1}^4d\log y_a}
        {1-\sum_{a=1}^4 y_a-q/(y_1 y_2 y_3 y_4)}
     =\tau\int_\delta\Omega .
\]
Hence $\int_\delta\Omega=\tau^3F$ and flatness gives
$\delta P=\tau^3v$ by repeated differentiation.

Write $P=Q\exp(N\log u)R$ as before, and let $e_j^{\mathsf t}$
be a coordinate row. The Frobenius expression has first row
$e_0^{\mathsf t}\exp(N\log u)R=v$. Right multiplication by the
inverse fundamental matrix therefore gives
$\delta Q=\tau^3e_0^{\mathsf t}$. Since $N_B Q=\tau QN$,
we have $\delta N_B=0$. For a regular nilpotent of size four the
left kernel equals the row image of its third power by rank and
nilpotence. In particular its
left kernel lies in its row image. The linear system
$\epsilon N_B=\delta$ thus has a rational solution by row reduction.
Equivalently, take a rational row $\eta$ with
$\eta N_B^3\ne0$. Such a row exists since $N_B^3$ has rank one.
There is a nonzero $\lambda\in\Q$ with
$\delta=\lambda\eta N_B^3$, as both sides span the rational left
kernel. One can take $\epsilon=\lambda\eta N_B^2$.
The two rows are independent since $\delta N_B=0$ and
$\epsilon N_B=\delta\ne0$. To compute the coefficient of $w$,
combine $\epsilon N_B Q=\delta Q$ with $N_B Q=\tau QN$. Thus
\[
   (\epsilon Q)N=\tau^2 e_0^{\mathsf t}.
\]
Writing $\epsilon Q=(b_0,b_1,b_2,b_3)$ gives
$(5b_1,5b_2,5b_3,0)=(\tau^2,0,0,0)$. Hence
\[
 \epsilon Q=(\tau^2/5)e_1^{\mathsf t}+\gamma e_0^{\mathsf t},
       \qquad \gamma=b_0 .
\]
The first two rows of $\exp(N\log u)R(u)$ are $v,w$ because
$5\log u=\log z$ on the initial sector. Right multiplication by
this fundamental matrix gives the two asserted rows of $P$.
The first two coordinate rows are isotropic for $J_0^{-1}$ by the
calculation in Corollary~\ref{hd:yukawa}, and
$Q^{\mathsf t}JQ=\tau^3J_0$. This proves the isotropy in the Betti
dual. Taking the determinant cancels the unknown constant and proves
\eqref{eq:min}, with coefficient $5/\tau^5$ from the product of
the two leading scalars. Changing a rational lift adds a rational
multiple of $\delta$ and leaves every minor unchanged. All equalities
are between continued analytic functions and transported covectors.
No rationality of $\gamma$ or of the full matrix $Q$ is required.
\label{idx:en14}\end{proof}

\begin{lem}[The conifold fixes a unique lift]\label{lem:loglift}
With the notation of Lemma~\ref{lem:rows} there is a rational row
$\epsilon_*$ with
\[
 \epsilon_* N_B=\delta,\qquad
 \epsilon_*P=\frac{\tau^2}{5}(w-5\log(5)v),\qquad
 \lambda=5\tau\,\frac{(\epsilon_*P)_0}{(\delta P)_0}.
\]
\end{lem}
\begin{proof}\label{proof:loc18}\phantomsection\label{idx:st104}
Use the based conifold loop approached along the positive real axis
from small $z>0$. It lifts to a loop in the $u$-line since its winding
number about zero is zero. Write $T_c$ for continuation on the left
of the period matrix in the Betti basis. This is a rational matrix.
For clarity, in \cite[Theorem~1, equations (6)--(7)]{CYY} the
independent variable is our $q$, with
$C=5^5$, $A=1/5$, $B=2/5$ and degree $d=5$.
In the column of solutions ordered as
$(y_3/\tau^3,y_2/\tau^2,y_1/\tau,y_0)^{\mathsf t}$ the third
entry is fixed by this loop and the last is moved, since the
last row has first entry $-d$. Here
\[
 y_0=F,\qquad y_1=F\log q+F_1=y-5\log(5)F .
\]
Indeed the two normalized logarithmic solutions have the same
logarithmic part and their analytic remainders both vanish at zero.
Their difference is then zero since the analytic solution space is
spanned by $F(0)^{-1}F$. Continuation commutes with Euler derivatives,
so the assertion holds for the full rows.

Over $\C$ the row $\epsilon_*=\epsilon+
(-\tau^2\log(5)-\gamma)\tau^{-3}\delta$ has the displayed period
row. It therefore solves the rational linear system
\[
         \epsilon_*N_B=\delta,\qquad
         \epsilon_*(T_c-1)=0.
\]
Two solutions would differ by a multiple of $\delta$, the generator
of the left kernel of $N_B$. But $\delta$ is moved by $T_c$ since
$F$ is moved. Uniqueness and rational row reduction give the desired
rationality. Dividing the zeroth entries gives the formula for
$\lambda$. The identities continue from the initial sector with
the chosen marking.
\label{idx:en104}\end{proof}

\begin{prop}[Differential closure]\label{prop:riccati}
On a common branch with $z(1-z)F M_1\ne0$ put
\[
 a=\frac{z}{1-z},\qquad L=\frac{\theta F}F,\qquad R_1=\frac{M_2}{M_1}.
\]
The following two identities hold.
\begin{align}
 \theta Y/Y&=4L+a-3R_1, \label{eq:R1}\\
 \theta R_1&=\tfrac25 a-2\theta^2 F/F+(2L+a)R_1-R_1^2 .
 \label{eq:R2}
\end{align}
Consequently the second-order equation \eqref{eq:Yclosed} holds,
and the meromorphic function field generated by the six entries of
$\mathcal L$ satisfies
\[
 \Q(z)(\mathcal L)
     =\Q(z)(\theta^jF,\theta^jY\mid j\ge0).
\]
For every algebraic argument $\zeta$ in the indicated open set,
the corresponding equality of fields of values holds over $\Q(\zeta)$
after evaluating each generator at $\zeta$.
\end{prop}
\begin{proof}\label{proof:loc19}\phantomsection\label{idx:st15}
The logarithmic derivative of the expression in
Proposition~\ref{prop:minor} proves \eqref{eq:R1}. We compute
$B$ more precisely. Write $B_{ij}=\langle\theta^i\Omega,
\theta^j\Omega\rangle$, $k=B_{03}$ and $h=B_{23}$, with the
Gauss--Manin connection understood. Orthogonality of the Hodge
filtration gives $B_{01}=B_{02}=0$. Horizontality of the pairing
then yields
\[
 0=\theta B_{02}=B_{12}+k,\qquad
       -\theta k=\theta B_{12}=B_{22}+B_{13}=B_{13}.
\]
The Picard--Fuchs equation in the frame reads
\[
 \theta^4\Omega
 =a\big(2\theta^3\Omega+\tfrac75\theta^2\Omega
          +\tfrac25\theta\Omega+\tfrac{24}{625}\Omega\big)
\]
with covariant derivatives understood. Differentiating $k$ and
substituting this equation, we obtain
\[
 \theta k=B_{13}+\langle\Omega,\theta^4\Omega\rangle
          =-\theta k+2ak.
\]
It follows that $\theta k=ak$ and $B_{13}=-ak$.
Differentiating $B_{13}$ in turn gives
$-\theta^2 k=h-2a\theta k-\tfrac75 ak$.
Since $\theta a=a+a^2$ this gives $h/k=2a/5$.
Indeed $\theta^2 k=(\theta a+a^2)k=(a+2a^2)k$, so
\[
 \frac hk=-(a+2a^2)+2a^2+\tfrac75a=\tfrac25a,\qquad
 B=k\begin{pmatrix}
 0&0&0&1\\
 0&0&-1&-a\\
 0&1&0&2a/5\\
 -1&a&-2a/5&0
 \end{pmatrix},\qquad \det B=k^4 .
\]
The form is nondegenerate, hence $k\ne0$.

The row constraint is $vB^{-1}w^{\mathsf t}=0$. To solve it,
let $xB=v$. The first three column equations give
\[
 x_3=-v_0/k,\quad x_2=(v_1+a v_0)/k,\quad
 x_1=(-v_2+(h/k)v_0)/k .
\]
Subtracting $(w_0/v_0)v$ from $w$ and using the constraint yields
\[
 M_3=(\tfrac25 a-v_2/F)M_1+(v_1/F+a)M_2.
\]
By differentiating $M_2=F\theta^2y-y\theta^2F$ one gets
\[
 \theta M_2=M_3+v_1 w_2-v_2 w_1
 =M_3+\frac{v_1 M_2-v_2 M_1}{F}.
\]
Dividing by $M_1$ and subtracting $R_1^2$ gives
\eqref{eq:R2}. Put $T=\theta Y/Y$, so that
$R_1=(4L+a-T)/3$. Then
\[
 \theta^2Y=Y\big(T^2+4(v_2/F-L^2)+a+a^2-3\theta R_1\big).
\]
For subsequent use the same identity with $R_1$ eliminated is
\begin{equation}\label{eq:Yclosed}
\begin{split}
 15Y\,\theta^2Y
   ={}&20(\theta Y)^2+5(a-2L)Y\,\theta Y\\
     &+\big(150v_2/F-3a-100L^2-50aL+5a^2\big)Y^2 .
\end{split}
\end{equation}
In fact after dividing by $Y^2$ the expression for
$\theta^2Y/Y$ before multiplication by $15$ is
\[
 T^2+10v_2/F-4L^2-a/5+a^2
   -(2L+a)(4L+a-T)+\tfrac13(4L+a-T)^2.
\]
Collecting its coefficients of $T^2,T,1$ gives
\eqref{eq:Yclosed}. Multiplying by $F^2(1-z)^2$ clears the
remaining denominators in $a,L,v_2/F$.
Together with the fourth derivative of $F$ above, this places the
derivative of every generator of
$\Q[z,(1-z)^{-1},v_0,v_1,v_2,v_3,Y,\theta Y,F^{-1},Y^{-1}]$
in that same ring, using the quotient rule for the inverse
generators. Its fraction field is therefore stable under $\theta$.
At an algebraic argument $\zeta$ in the stated open set the ring
admits evaluation because $F$, $Y$ and $1-z$ are nonzero and finite.
The image is contained in $\Q(\zeta)(\mathcal L(\zeta))$ and hence
in $K(\mathcal L(\zeta))$. Every Euler derivative belongs to the
ring by induction. Conversely the six generators
occur among the values in Theorem~\ref{main:field}. Adjoining
these equalities for any finite list proves the unconditional
field equality.
\label{idx:en15}\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:field}]\label{proof:loc20}\phantomsection\label{idx:st16}\label{proof:field}
Use the rational comparison bases in Section~\ref{sec:inputs}.
The hypotheses $\mathsf A_2,\mathsf P$ give a polynomial test
for the comparison point. Let $Z=(Z_1,\ldots,Z_r)$ be formal
matrices and $w_*$ a variable for the Tate period. For rational
polynomials $A,B$ with $B(P,\tau)\ne0$ one has
\[
 \frac{A(P,\tau)}{B(P,\tau)}=0
 \quad\Longrightarrow\quad
 A((g_i P_i)_i,\tau)=0
   \quad\left((g_i)_i\in\prod_i\Sp(V_{t_i})(\C)\right).
\]
Indeed $A$ is a polynomial in entries of the augmented comparison
matrix. Apply $\mathsf P$ and then restrict the acting group to
the independent symplectic factors supplied by $\mathsf A_2$.
They act trivially on the Tate entry. Thus the quotient vanishes
on the part of the orbit where its denominator is nonzero,
a dense open set because the product of the symplectic groups is
irreducible and this open set contains the comparison point.

In one factor the orbit consists of the invertible $Z$ satisfying
$Z^{\mathsf t}JZ=\tau^3B$, since the quotient of two such matrices
on the left preserves $J$. By Lemma~\ref{lem:rows} the covectors
$\tau^{-3}\delta$ and $5\tau^{-2}\epsilon$ are independent and
isotropic. Their values on $Z$ vary over all independent row pairs
isotropic for $B^{-1}$, by extending isotropic bases to symplectic
bases. This is the two-row case of the calculation in
\cite[Theorem 18.1]{Pineda}. The normalized rows on the actual period
point are $v$ and $w$ up to adding a multiple of $v$ to $w$, which
preserves all the minors. Consequently the projection to
$(v,M_1,M_2)$ is dominant by the elimination in
Corollary~\ref{hd:yukawa}. More explicitly the coefficient of the
last coordinate of $w$ is $-v_0/k$, so setting its first coordinate
to zero allows any $M_1\ne0$ and any $M_2$ for every $v_0\ne0$.

To check the comparison scalars, set $d=\tau^{-3}\delta$ and
$e=5\tau^{-2}\epsilon$. For an orbit matrix $Z$ one has
\[
  ZB^{-1}Z^{\mathsf t}=\tau^3J^{-1},\qquad
 (dZ)B^{-1}(eZ)^{\mathsf t}=\tau^3 dJ^{-1}e^{\mathsf t}=0 .
\]
Moreover for the actual matrix $P$,
\[
  dP=v,\qquad eP=w+5\tau^{-2}\gamma v,\qquad
   (dP)\wedge(eP)=v\wedge w .
\]
Thus the formulas to which the rational orbit implication is applied
contain the rational rows $\delta,\epsilon$ and powers of the
variable representing $\tau$. They contain no coefficient $\gamma$.

Apply the rule first to $F$ and $M_1$, obtained from the matrix
entries by Lemma~\ref{lem:rows} with denominators powers of $\tau$.
Neither can vanish at the actual point, by the dominance just proved.
The identities of Proposition~\ref{prop:minor} and \eqref{eq:R1} now
apply there. At each fixed $z_i$ the change from $(M_1,M_2)$ to
$(Y,\theta Y)$ is dominant by the explicit formulas of
Corollary~\ref{hd:yukawa}. Product dominance holds because the
symplectic groups act independently with the Tate entry fixed.

Suppose $f$ is a nonzero polynomial in $6r$ formal variables over
$K=\overline{\Q(\tau)}$ giving a relation on the claimed generators.
Choose a finite normal extension $L/\Q(\tau)$ containing the finitely
many coefficients. In the formal polynomial ring take
\[
        f_0=\prod_{\sigma\in\operatorname{Gal}(L/\Q(\tau))}\sigma f .
\]
This is nonzero, lies over $\Q(\tau)$ and vanishes on the same tuple
by the identity factor. No action on the actual transcendental
entries is involved. Write $f_0=\sum_\alpha c_\alpha X^\alpha$,
choose $p_\alpha,b\in\Q[w_*]$ with $b(\tau)\ne0$ such that
$c_\alpha=p_\alpha(\tau)/b(\tau)$, and express the six entries per
label as $A_j(Z,w_*)/B(Z,w_*)$ with a common denominator.
The matrices in \eqref{eq:min} and the scalar $w_*$ give such
expressions with rational coefficients, since all $z_i$ are
rational. For $d=\deg f_0$ form the rational polynomial
\[
 \sum_\alpha p_\alpha(w_*) B(Z,w_*)^{\,d-|\alpha|}
                    \prod_{j=1}^{6r} A_j(Z,w_*)^{\alpha_j}.
\]
At the comparison point it equals
$b(\tau)B(P,\tau)^d f_0((\mathcal L(z_i))_i)=0$.
Its restriction to the orbit cannot vanish identically. Indeed
the denominators are generically nonzero, and the map to the $6r$
coordinates is dominant at fixed Tate entry, where $f_0$ remains a
nonzero polynomial. This contradicts the rule. The $6r$ generators
are therefore algebraically independent over $K$.
Proposition~\ref{prop:riccati} gives the asserted field description.
In particular the change of variables of degree three has not
been inverted inside the asserted field. Dominance suffices for
independence, whereas the field equality comes from
\eqref{eq:Yclosed}. The two steps do not assert that $M_1$ itself
belongs to the six-generator field.
\label{idx:en16}\end{proof}

\paragraph{Enlarging the coefficient field.}
There is a relative version of Theorem~\ref{main:field}. Start
with $\Q(\tau)$ and adjoin periods of any family of comparison
systems in the sense of \cite[\S1.4]{Pineda}, and the period entries
of any further smooth nonzero rational mirror labels disjoint
from the given list. Take the algebraic closure of this field in
$\C$. Require for each finite collection of the auxiliary systems
that their dyadic representations, over a common number field, are
built by tensor operations, subquotients and finite stable filtrations
from representations each satisfying at least one of the following
conditions of \cite[Theorem~C]{Pineda}. The allowed representations are Hodge--Tate at a fixed
common dyadic place with weights in an interval of length at most
two, have dimension at most three, or have solvable connected
algebraic monodromy. For example one may use the cohomology of
curves, surfaces and abelian varieties by \cite[Corollary~16.1]{Pineda}.
Assume $\mathsf P$ for every finite direct sum used here, including
the auxiliary systems.

The same independence and field equality then hold over this
enlarged field. Indeed a proposed relation involves finitely many
algebraic coefficients, whose defining equations involve only
finitely many period entries. Apply \cite[Theorem~C]{Pineda} to the union
of both sets of mirror labels and restrict its independent product
to the original labels. That product fixes all the additional entries.
The descent of this containment is the same faithful base change
as in Section~\ref{sec:inputs}. Take the polynomial norm to the
field generated by the finite list of periods, then clear their
denominators using only expressions nonzero at the specified entries.
The resulting rational polynomial is subject to $\mathsf P$, with
all the additional coefficient entries fixed along the orbit. This
contradicts the same dominance as before. This is precisely the
relative-locus argument of \cite[Proposition~17.1 and Corollary~17.2]{Pineda}
applied after recovering the logarithmic minor. The algebraic
calculation of the coupling alone below also works over this field.

\begin{proof}[Proof of Theorem~\ref{main:logs}]\label{proof:loc21}\phantomsection\label{idx:st105}\phantomsection\label{proof:logs}
\emph{The finite comparison system for a relation.}
Given a proposed polynomial relation over $K_{\log}$, choose finitely
many logarithms $\beta_j$ such that its coefficients are algebraic
over $B_0=\Q(\tau,(\beta_j)_j)$. This is possible because the
defining polynomial of each coefficient involves only finitely many
generators. Put $\alpha_j=\exp\beta_j\in\overline{\Q}^{\,\times}$.
If $\alpha_j=1$, then $\beta_j\in\tau\Z$. Different logarithms with
the same exponential differ by a multiple of $\tau$, so retain only
one for each distinct $\alpha_j\ne1$. Let $A$ consist of these
remaining exponentials. All the surfaces for this $A$ are defined
over a single number field containing the parameters. We now realize
the required coefficients in ordinary cohomology.

For $\alpha=\alpha_j\ne1$ take the smooth affine surface
\[
 S_\alpha=\{(x,u,v)\in\mathbf G_m\times\mathbb A^2:
                       uv=f(x)=(x-1)(x-\alpha)\}.
\]
The simple roots imply smoothness. Write $U=\{u\ne0\}\simeq
\mathbf G_m^2$ and $Z=\{u=0\}\simeq\mathbb A^1\sqcup\mathbb A^1$.
The relevant part of the Gysin sequence is
\[
 H^1(U)\xrightarrow{\partial}H^0(Z)(-1)\longrightarrow H^2(S_\alpha)
 \longrightarrow H^2(U)\longrightarrow H^1(Z)(-1).
\]
The residue
$H^1(U)\to H^0(Z)(-1)$ has image the diagonal line, since $x$
is a unit and $u$ vanishes simply on each component. As $H^1(Z)=0$,
$\operatorname{coker}\partial=\Q(-1)$ and $H^2(U)=\Q(-2)$,
we obtain in each realization
\[
 0\longrightarrow\Q(-1)\longrightarrow H^2(S_\alpha)
      \longrightarrow\Q(-2)\longrightarrow0 .
\]
The form
\[
 \omega=\frac{dx}x\wedge\frac{du}u
             =\frac{dv\wedge du}{xf'(x)}
\]
is regular, the second expression being used at $u=0$.
Lift a path from $1$ to $\alpha$ avoiding both endpoints in its
interior by taking the circles $|u|=|v|=\sqrt{|f(x)|}$ over it.
They collapse at both endpoints, giving an oriented two-cycle.
The path may realize any prescribed winding about zero. Take it
piecewise smooth and use the square root of distance as a radial
parameter near each endpoint. Integration first on the circle
gives $\int\omega=\tau\beta_j$ with the product orientation.
Indeed on the circle above $x=x(t)$ write
$u=|f(x(t))|^{1/2}e^{i\phi}$ and $v=f(x(t))/u$.
The radial term of $du/u$ is a multiple of $dt$ and disappears upon
wedging with $dx/x$. Thus
\[
 \int\omega=\int_0^1\frac{x'(t)}{x(t)}\,dt
                  \int_0^{2\pi}i\,d\phi=\tau\beta_j .
\]
The computation on closed interior subintervals passes to the limit
because $x'/x$ is integrable at the endpoints. In fixed bases
$\tau\beta_j$ is consequently a linear combination of comparison
entries with algebraic coefficients. Dividing by the nonzero Tate
entry realizes $\beta_j$ as a rational function of these entries.

\emph{Fixing the coefficients.}
The displayed exact sequences put the joint dyadic group of the
surfaces and the Tate line inside a product of triangular groups
of size at most two. Commutators in these groups are upper unitriangular
and hence commute pairwise.
The connected joint group on adding the mirrors projects onto
their connected group. Its second derived group acts trivially on
the triangular factors, and still projects onto the product of
symplectic groups by $\mathsf A_2$ and perfectness. Thus the full
product acts with all the specified logarithms fixed. This containment
passes to the complex comparison group as in Section~\ref{sec:inputs}.

Normalize the two rational rows by $\tau^{-3}\delta$ and
$5\tau^{-2}\epsilon_*$ and denote their values on the orbit by
$v,w^*$. They are still an arbitrary independent isotropic pair.
On $v_0M_1\ne0$ prescribe $v,M_1,M_2$ and a further coordinate
$\lambda$ freely and set
\[
 w^*_0=\lambda v_0,\qquad
 w^*_j=\lambda v_j+M_j/v_0\quad(j=1,2).
\]
The remaining entry is determined by isotropy, with coefficient
$-v_0/k$ as before. Lemma~\ref{lem:loglift} identifies the extra
coordinate at the actual period point. The change to $Y,\theta Y$
is dominant and leaves $\lambda$ free. Thus the product orbit
dominates all $7r$ coordinates. Take the norm of the proposed
polynomial from a finite normal extension of $B_0$ containing its
coefficients to $B_0$, as in Theorem~\ref{main:field}. This gives a
nonzero polynomial $p$ over $B_0$ vanishing on the given tuple.
Write its coefficients as rational expressions in the fixed entries
just constructed and substitute the rational formulas for the $7r$
coordinates. Clearing denominators nonzero at the comparison point
gives a polynomial over $\overline{\Q}$ in the augmented matrix.
The hypothesis $\mathsf P_{\log}$ for this particular $A$ forces it
to vanish on the independent symplectic orbit. The coefficients of
$p$ are constant on that orbit, and the denominators are nonzero on
a dense open subset. Dominance would force $p=0$, a contradiction.
Finally an algebraic value of
the product of mirror maps would put $\sum m_i\lambda(z_i)$ in
$K_{\log}$. Independence forces all $m_i=0$, and the converse
follows by evaluation.
\label{idx:en105}\end{proof}

\subsection{All branches and exponentials}\label{sec:exp}

Here we isolate precisely the extra comparison needed. The
relative theorem of Long and Le Blanc \cite[Theorem~A, (1)]{LL} assumes
the comparison input of their Section~2, drawn from
\cite[Theorem~7.6(ii)]{ZP}. We use their theorem as stated, only
for direct sums of Kummer systems. We do not verify that preprint
or its comparison input. With $E=\mathcal P_j$, $E^+=\mathcal P_{j+1}$
and $K'/E$ finitely generated in $\C$, its lower bound is
\begin{equation}\label{eq:relative-kummer}
 \dim N_{K'/E}(M)\ \le\
 \operatorname{trdeg}_{E^+} E^+K'(P_M).
\end{equation}
Here $P_M$ is a full comparison matrix in de Rham bases over $K'$
and rational Betti bases of a rational mixed Nori motive over $K'$,
and $N_{K'/E}(M)$ is geometric monodromy on a smooth model of $K'/E$.
The base field on the right is $E^+$, so the parameters themselves
count in this inequality.

\begin{lem}[Exponentials of ordinary period quotients]\label{lem:expp}
Let $s\ge1$, $u_1,\ldots,u_s\in\mathcal P_1$, and $a_i=\exp u_i$.
Assume that the $a_i$ are multiplicatively independent modulo
$\overline{\Q}^{\,\times}$. For each $j\ge0$ assume
\eqref{eq:relative-kummer} for $E=\mathcal P_j$,
$K'=E(a_1,\ldots,a_s)$ and the direct sum of the $s$ Kummer systems
of the $a_i$.
Then the $a_i$ are algebraically independent over $\mathcal P_\infty$.
\end{lem}
\begin{proof}\label{proof:loc22}\phantomsection\label{idx:st106}
Suppose inductively that the $a_i$ are multiplicatively independent
modulo $E^\times$ for $E=\mathcal P_j$. This holds at $j=0$ by
hypothesis. Use $K'=E(a_1,\ldots,a_s)$ with its displayed embedding.
No algebraic independence over $E$ is assumed at this stage.
Take a smooth open model of its actual locus over $E$, removing
zeros, poles and the inverse images of $1$. Each pair
$(\mathbf G_m,\{1,a_i\})$ defines a relative cohomology motive
over $K'$. For their direct sum in degree one the comparison is
block triangular with entries $1,\tau,u_i,0$ in each block,
up to signs and order. Indeed take the class of one endpoint,
the form $dx/x$, a path with the prescribed logarithm, and one
positive loop. Thus $P_M$ contributes no entries outside
$\mathcal P_1\subset E^+$.

We verify the monodromy dimension without presuming the locus is
a torus. Take the
normalization of a projective closure of the smooth model.
The divisors of the $a_i$ are supported on the boundary and each
prime divisor has its generic point in the regular locus. The columns
$(\operatorname{ord}_D a_i)_D$ over all boundary components $D$
are independent over $\Q$. Otherwise clearing denominators gives
a nontrivial Laurent monomial with zero divisor on a normal
projective integral variety, hence an element of $E^\times$
because $E$ is algebraically closed. A small loop transverse to
$D$ at a smooth point away from the other components adds
$\tau\operatorname{ord}_D a_i$ to the $i$th logarithm. In the
Betti basis the action is translation by this integer vector in
the product of the $s$ upper unipotent groups. Such vectors span
$\Q^s$, and integer powers of a nonzero translation are dense
in its additive line for the Zariski topology. The geometric
monodromy therefore has dimension $s$.

Consequently
\[
 s\le\operatorname{trdeg}_{E^+}E^+(a_1,\ldots,a_s)\le s.
\]
This proves algebraic independence over $E^+$ and in particular
multiplicative independence modulo $(E^+)^\times$, the next
induction hypothesis. The union over finite stages suffices since
a polynomial has finitely many coefficients.
\label{idx:en106}\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:exp}]\label{proof:loc23}\phantomsection\label{idx:st107}\phantomsection\label{proof:exp}
For one continuation per label, Lemma~\ref{lem:loglift} places
$\lambda(z_i)$ in $\mathcal P_1$ because it is a quotient of
ordinary periods times a Tate period. The same holds for the
entries of $\mathcal L(z_i)$ by Lemma~\ref{lem:rows} and the
formulas for $Y,\theta Y$. Also $K_{\log}\subset\mathcal P_1$
by the affine surfaces in the proof of Theorem~\ref{main:logs}.
That theorem and Lemma~\ref{lem:expp} give both displayed
transcendence degrees by the tower formula.

\paragraph{The rational functions attached to paths.}
Fix one reference path per parameter, and write $x_i$ for the
first column of its comparison matrix. By the same orbit argument
as in Theorem~\ref{main:logs}, all $4r$ entries of these columns
are algebraically independent over $K_{\log}$. Indeed each
symplectic group is transitive on nonzero vectors. A different
path to the same marked parameter is given by preceding this one
by a based loop. Let $M$ denote its rational Betti matrix in the
initial marking. By Lemma~\ref{lem:loglift}, for a path index $b$
at label $i$ we have
\[
 d_b=\delta M,\qquad e_b=\epsilon_* M,\qquad
 \lambda_b=5\tau\,\frac{e_b x_i}{d_b x_i},\qquad Q_b=\exp\lambda_b.
\]
The two rational rows are independent and isotropic. All the
denominators are nonzero by the independence of the column entries.
Thus the logarithms generate a subfield of the field of projective
ratios of the $x_i$ over $K_{\log}$, of transcendence degree
at most $3r$.

For the reverse inequality consider one label. The available pairs
$(d_b,e_b)$ are Zariski dense in the orbit of ordered independent
isotropic rows by Katz's monodromy theorem, since the covering
$u\mapsto u^5$ has finite degree. Three such ratios can have
independent differentials on projective space. In symplectic
coordinates $(X_1,X_2,Y_1,Y_2)$ take
\[
       X_2/X_1,\qquad Y_2/X_1,\qquad Y_1/X_2 .
\]
The three pairs are isotropic and these functions recover all
projective coordinates on $X_1X_2\ne0$. Nonvanishing of a Jacobian
minor at a fixed point of that chart is an open condition on a
triple of row pairs. Density gives a triple of actual loops
satisfying it. The resulting rational functions are algebraically
independent in characteristic zero. Independence of the actual
columns over $K_{\log}$ permits evaluation and the product of the
charts gives the lower bound $3r$.

\paragraph{Computing the relation lattice.}
For a finite collection of branches group the indices $b$ by
their label $i$ and their projective denominator $[d_b]$. For
each group $A$ choose a rational representative $d_A$ and write
$d_b=c_b d_A$, $c_b\in\Q^\times$. Define a subgroup $L$ of the
integer exponent lattice by the following rational linear tests:
\[
 m\in L\quad\Longleftrightarrow\quad
       \sum_{b\in A}\frac{m_b}{c_b}e_b=\rho_A(m)d_A
       \quad\text{for some }\rho_A(m)\in\Q\text{ for every }A.
\]
If $Q^m$ is algebraic then $\sum_bm_b\lambda_b\in K_{\log}$.
By independence of the columns this requires the corresponding
sum of rational functions to be constant. Along the generic point
of the hyperplane $d_A x_i=0$ all other denominators are units,
so the numerator for $A$ must vanish there. Since it is linear,
these are precisely the displayed tests. Conversely the tests give
\[
             Q^m=\xi_m,\qquad
             \xi_m=\exp\left(5\tau\sum_A\rho_A(m)\right),
\]
a root of unity. This calculation of multiplicative relations has
used no relative comparison bound.

The lattice $L$ is saturated, being cut out by rational linear
equations. Indeed $nm\in L$ for $n\ne0$ implies $m\in L$ by
division by $n$ in each test. Hence the quotient is free abelian.
Extend a basis of $L$ to an integral basis of the whole exponent
lattice by lifting a basis of this quotient. The complementary monomials are multiplicatively
independent modulo the algebraic numbers, and the corresponding
integer sums of logarithms lie in $\mathcal P_1$. By
Lemma~\ref{lem:expp} these monomials are algebraically independent
over $\mathcal P_\infty$. In the new Laurent coordinates the first
variables are prescribed roots of unity and the others are free.
For precision, write $m_1,\ldots,m_d$ for the chosen basis of $L$
and $m_{d+1},\ldots,m_N$ for the lifts. The change
$W_i=Z^{m_i}$ is a Laurent ring automorphism by unimodularity.
Quotienting by $W_i-\xi_{m_i}$ for $1\le i\le d$ gives the
Laurent ring in the remaining variables, which evaluates injectively
by their algebraic independence. This includes $d=N$, where the
quotient is the coefficient field. Since $m\mapsto\xi_m$ is a
character of $L$, returning to the original coordinates gives the complete ideal
\[
        (\,Z^m-\xi_m\mid m\in L\,)
                 \ \subset\ \mathcal P_\infty[Z_b^{\pm1}:b].
\]
Finally the orbit of $[\delta]$ under geometric monodromy is
Zariski dense in the dual projective space. Choosing infinitely
many loops with distinct projective denominators makes every
group $A$ in any finite sublist a singleton. The independence of
the two rows forces $L=0$ for that sublist, proving the infinite
assertion.
\label{idx:en107}\end{proof}

At the level of germs one can avoid the entire orbit assumption.
The analytic continuation argument has already filled the relevant
matrix torsor, and differentiation there gives every higher
relation.

\begin{cor}[Independence of the generating functions]\label{cor:functions}
For distinct $c_1,\ldots,c_r\in\Q$ let
$z_i(s)=(s/(1+c_i s))^5$, $F_{i,j}=(\theta^j F)(z_i(s))$
and $Y_{i,j}=(\theta^j Y)(z_i(s))$. Take germs at $s=0$ over
$k=\C(s)$. The field $K_s$ of Euler jets satisfies
\[
 \begin{aligned}
 K_s&=k(F_{i,j},Y_{i,j}\mid 1\le i\le r,\ j\ge0)\\
    &=k(\mathcal L(z_i(s))\mid 1\le i\le r),
       \qquad \operatorname{trdeg}_k K_s=6r.
 \end{aligned}
\]
The right-hand side is closed under $d/ds$. More precisely, in the
formal jet ring over $k$ localized at $\prod_i F_{i,0}Y_{i,0}$,
the kernel of substitution of these germs is the differential
ideal generated by the $r$ Picard--Fuchs equations and the $r$
copies of \eqref{eq:Yclosed}. The derivation acts on formal Euler
jets as in the proof. No arithmetic or period hypothesis is required.
\end{cor}
\begin{proof}\label{proof:loc24}\phantomsection\label{idx:st17}
The graph density and dominance in the proof of
Corollary~\ref{hd:yukawa} were established over $\C$. Clearing the
base and coordinate denominators of a functional relation would give
a relation valid on every fibre of a nonempty Zariski open set.
Dominance makes each coefficient zero on that set, hence identically.
For differential closure apply Proposition~\ref{prop:riccati} and
the chain rule
$\frac{d}{ds} f(z_i(s))=\frac{z_i'(s)}{z_i(s)}(\theta f)(z_i(s))$.
The prefactor is $5/(s(1+c_i s))$, invertible in $\C(s)$.
No specialization of this independence to a fixed value of $s$ is
used.

There is a useful consequence for relations of arbitrary order.
Write $F_{i,j}$ and $Y_{i,j}$ for formal Euler derivatives at the
$i$th argument. In the polynomial ring over $\C(s)$ in all these
variables invert $\prod_i F_{i,0}Y_{i,0}$ and give the ring the
derivation $\partial_s$ acting on coefficients as usual and by
\[
 \partial_s F_{i,j}=\frac{5F_{i,j+1}}{s(1+c_i s)},\qquad
 \partial_s Y_{i,j}=\frac{5Y_{i,j+1}}{s(1+c_i s)} .
\]
The kernel of evaluation on the functions is the differential ideal
generated by the $r$ Picard--Fuchs equations and the $r$ copies of
\eqref{eq:Yclosed}. Indeed the leading coefficients for $F_{i,4}$
and $Y_{i,2}$ are units here. Let $\partial_i=s(1+c_i s)
\partial_s/5$ and let $\mathcal I$ be the indicated differential
ideal. After division by the leading coefficients the equations
read $F_{i,4}=R_i$ and $Y_{i,2}=S_i$ modulo $\mathcal I$, where
$R_i$ uses only $F_{i,0},\ldots,F_{i,3}$ and $S_i$ uses only
$F_{i,0},F_{i,1},F_{i,2},Y_{i,0},Y_{i,1}$ and the allowed inverses.
For every $m\ge0$ one obtains
\[
 F_{i,4+m}\equiv\partial_i^m R_i,\qquad
 Y_{i,2+m}\equiv\partial_i^m S_i
                      \pmod{\mathcal I}.
\]
First reduce all the higher $Y$ jets in descending order, allowing
higher $F$ jets to appear. Then reduce the higher $F$ jets in
descending order. These operations terminate because the first
replacement uses $Y$ jets of order at most $1+m$ and the second
uses $F$ jets of order at most $3+m$ and no $Y$ jets. This leaves
a polynomial in the $6r$ indicated entries and their allowed
inverses. If its image vanishes, clearing these inverses gives the
zero polynomial by algebraic independence. The converse follows
because the original equations and their derivatives vanish on
the germs. The localization is essential to this argument.
\label{idx:en17}\end{proof}

\subsection{The minimal equation of the coupling in the algebraic coordinate}

The second-order equation \eqref{eq:Yclosed} still contains the
fundamental period. To eliminate it, first discard the scale of
that period. The remaining three ratios of its jets and two
coupling coordinates form a rational differential system. The
question is whether the coupling jets recover all five variables.
The following calculation answers it by two consecutive polynomial
degrees, three and four.

\begin{thm}[The coupling alone]\label{thm:Yonly}
Let $Y_j=\theta^j Y$ and let
\[
 T=\frac{\theta Y}{Y},\qquad L=\frac{\theta F}{F},\qquad
 X=\frac{\theta^2 F}{F},\qquad U=\frac{\theta^3 F}{F}.
\]
The following statements concern the algebraic coordinate $z$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Over $k=\C(z)$ the functions $Y_0,\ldots,Y_4$ are algebraically
independent. The minimal differential order of $Y$ is five, and
\[
 \begin{aligned}
 [k(Y_0,\ldots,Y_5):k(Y_0,\ldots,Y_4)]&=3,\\
 k(Y_j\mid j\ge0)&=k(Y_0,\ldots,Y_5)=k(Y,T,L,X,U).
 \end{aligned}
\]
The resultant \eqref{eq:Yresultant} gives the cubic equation.
The function $F$ is transcendental over the last field.
\item Let $r\ge1$, $c_i\in\Q$ distinct,
$z_i(s)=(s/(1+c_i s))^5$, $f_i=F(z_i(s))$ and
$Y_{i,j}=(\theta^jY)(z_i(s))$. Write
\[
 \mathcal J(s)=(f_i,Y_{i,0},\ldots,Y_{i,4})_{i=1}^r,
 \quad K_0=\C(s)(Y_{i,j}\mid i\le r,\ 0\le j\le4),
 \quad K_1=K_0(f_1,\ldots,f_r).
\]
The $6r$ entries of $\mathcal J(s)$ are algebraically independent over $\C(s)$. For $\epsilon=0,1$ one has
\[
 [K_\epsilon(Y_{1,5},\ldots,Y_{r,5}):K_\epsilon]=3^r .
\]
\item For any prescribed list as in Theorem~\ref{main:field},
under its hypotheses the field equalities, independence and degrees
in \textup{(i)} and \textup{(ii)} hold for the corresponding
continued values over $K=\overline{\Q(\tau)}$.
\item For the translates in \textup{(ii)} there exist $b'>0,n_0$
depending only on the offsets such that, for all integers $n\ge n_0$,
all number fields $E\subset\C$ and all nonzero
$f\in E[X_1,\ldots,X_{6r}]$,
\[
 f(\mathcal J(1/n))=0\quad\Longrightarrow\quad
            [E:\Q]\deg f\ge b'H(n)^{1/(6r)} .
\]
This last statement does not require $\mathsf A_\ell$ or $\mathsf P$.
\end{enumerate}
\end{thm}

\begin{proof}\label{proof:loc25}\phantomsection\label{idx:st20}
\emph{Choice of coordinates.}
Start in one factor. The six coordinates $F,Y,T,L,X,U$ are
birational to $\mathcal L$ on $FY\ne0$. They are algebraically
independent by Corollary~\ref{cor:functions} with offset zero,
since $z=s^5$ identifies $\C(z)$ with a subfield of $\C(s)$.
For several factors use the same corollary directly. For prescribed
values use Theorem~\ref{main:field}. All calculations below use
polynomial identities in formal jet coordinates. At a prescribed
point we first differentiate the functional identities and only
then evaluate. In particular we put no derivation on the field of
numerical values.

Write $a=z/(1-z)$ as before. The equations for the normalized
period jets are
\[
 \theta a=a+a^2,\quad
 \theta L=X-L^2,\quad \theta X=U-LX,\quad
 \theta U=(2a-L)U+\tfrac75aX+\tfrac25aL+\tfrac{24}{625}a.
\]
Put $B_1=\theta T$, $B_2=\theta^2T$. Equation~\eqref{eq:Yclosed},
after subtracting $T^2$ from $\theta^2Y/Y$, solves for $X$ as
\[
 X=\tfrac23 L^2+A_0L+C_0,\qquad
 A_0=\tfrac{T}{15}+\tfrac a3,\qquad
 C_0=\tfrac{B_1}{10}-\tfrac{T^2+aT+a^2}{30}+\tfrac a{50}.
\]
On the polynomial ring in $a,T,B_1,B_2,L$ define
\[
 \Delta=(a+a^2)\partial_a+B_1\partial_T+B_2\partial_{B_1}
             +(X-L^2)\partial_L .
\]
This operator holds $B_2$ fixed. The equation for $X$ recovers
$U=\Delta X+LX$. Since $\partial_{B_1}X=1/10$, the coefficient
of $B_2$ in $U$ is $1/10$. Thus replacing $(X,U)$ by $(B_1,B_2)$
is an invertible triangular polynomial substitution with $a,T,L$
fixed. In particular $F,Y,T,B_1,B_2,L$ are independent.

\emph{The two degrees.}
The last normalized equation now gives
\begin{equation}\label{eq:PQ}
\begin{split}
 \theta^3 T=P(L)
    &=10\big((2a-L)U+\tfrac75aX+\tfrac25aL
                        +\tfrac{24}{625}a-\Delta U\big),\\
 \theta^4 T=Q(L)&=(\Delta+P(L)\partial_{B_2})P(L).
\end{split}
\end{equation}
The symbol $P$ in \eqref{eq:PQ} is a polynomial in a single
indeterminate $L$. To check the leading coefficients, use
\[
 \Delta L=-L^2/3+A_0L+C_0,\qquad
 U=\tfrac29L^3+2A_0L^2+\text{terms of degree at most one in }L.
\]
The coefficient of $L^4$ in $(2a-L)U$ and in $\Delta U$ is
$-2/9$ in each case. In degree three their difference is
$4a/9-2A_0-(2A_0/3-4A_0/3)=-4T/45$.
Also $\partial_{B_1}U=3L/10-3T/50$, by differentiating
$\Delta X+LX$. As $\partial_{B_2}U=1/10$ is constant, we get
\[
 \partial_{B_2}P=2a-L-10\partial_{B_1}U
                =2a-4L+3T/5 .
\]
The cubic coefficient of $P$ is $10(-4T/45)=-8T/9$.
In $\Delta P$ only the term $(-L^2/3)\partial_L P$ can contribute
to degree four. The other term in $Q$ is the product of $P$
with the affine polynomial $\partial_{B_2}P$. Thus
\[
 \begin{aligned}
 [L^3]P&=-8T/9,\\
 [L^4]Q&=-[L^3]P+[L^3]P\,[L]\partial_{B_2}P
             =8T/9+32T/9=40T/9 .
 \end{aligned}
\]
There are no higher powers. The leading coefficients are nonzero
because $T$ is transcendental by the coordinate change. They are
independent of $a$, so the degrees persist at every prescribed
argument for which the independence input holds.

\emph{Field recovery and minimality.}
Let $k$ be the base field with $Y,T,B_1,B_2$ adjoined, optionally
also $F$ and the independent normalized coordinates of other factors.
For a nonconstant polynomial $R$ over $k$,
$[k(L):k(R(L))]=\deg R$. Indeed $R(x)-u$ is irreducible in
$k[x,u]$ since its quotient is $k[x]$, and remains irreducible
over $k(u)$ by Gauss' lemma. Since $L$ is transcendental, one
can identify $u$ with $R(L)$. The index of $k(P(L),Q(L))$ in
$k(L)$ divides both three and four and is therefore one. Thus
$Q(L)$ has degree three over $k(P(L))$. An explicit equation is
\begin{equation}\label{eq:Yresultant}
 \operatorname{Res}_x\big(P(x)-\theta^3T,\ Q(x)-\theta^4T\big)=0 .
\end{equation}
Here $P(x),Q(x)$ are obtained from \eqref{eq:PQ} after carrying
out the differentiations and then replacing $L$ by $x$. For a formal
variable $v$, write $\alpha_1,\alpha_2,\alpha_3$ for the roots of
$P(x)-\theta^3 T$ counted with multiplicities. The product formula is
\[
 \operatorname{Res}_x(P(x)-\theta^3T,Q(x)-v)
       =(-8T/9)^4\prod_{j=1}^3(Q(\alpha_j)-v).
\]
Its leading coefficient in $v$ is $-(-8T/9)^4\ne0$. Since it
annihilates $\theta^4T$ of degree three, division by that
coefficient gives the monic minimal polynomial.

The substitutions $\theta^j T=Y_{j+1}/Y$ plus a rational function
of $Y_0,\ldots,Y_j$ are triangular for all $j\ge0$, by the quotient
rule. This transfers independence and the minimal degree to the
claimed jets. The normalized differential system expresses every
higher jet in the recovered field. For several labels, adjoining
successive fifth derivatives costs exactly three at each step.
Indeed even enlarging the coefficient field by the full independent
coordinates of all other factors leaves the one-factor degree
equal to three. The displayed cubic already gives the upper bound
over the smaller field. This proves the product assertion.

\emph{Specializations of growing height.}
The formulas for $Y_0,\ldots,Y_4$ are fixed rational functions
of $\mathcal L$ with denominators products of powers of $F,Y$
and $1-z$. Their coefficients are rational at $z=(n+c_i)^{-5}$.
For any such fixed tuple of arguments the formal substitution into
independent variables is dominant. Indeed the same change of
coordinates and the nonzero leading coefficient of $P$ work for
every fixed $a$. Consequently substitution into a nonzero polynomial
of degree $d$, followed by clearing a common denominator to power
$d$, gives a nonzero polynomial of degree at most $C_r d$ for a
fixed constant $C_r$. The denominators are nonzero at the actual
positive arguments by Proposition~\ref{prop:minor}. Applying
Theorem~\ref{main:deg} proves the bound with $b'=b/C_r$.
\label{idx:en20}\end{proof}

\subsection{A local invariant for joint monodromy}

The degree argument below needs joint geometric monodromy on a
curve even if every finite singularity of one pullback is also a
singularity of the other. We include a differential proof of Long's
lemma \cite[Lemma~7.1]{Long}. It uses only the behaviour of a
rational invariant at the point with maximally unipotent monodromy.

\begin{prop}[Long]\label{prop:rigid}
Let $C$ be a smooth connected complex algebraic curve and let
$t_1,\ldots,t_r\in\C(C)$ be nonconstant, with pairwise distinct
fifth powers. On the common smooth open set the connected geometric
monodromy of the mirror systems is the product of their symplectic
groups.
\end{prop}
\begin{proof}\label{proof:loc26}\phantomsection\label{idx:st108}
Each map on the completions is finite. Omitting branch values and
all their preimages gives a finite covering, and filling unnecessary
punctures surjects on fundamental groups. Thus every projection
remains dense in $\Sp_4$ by \cite[Theorem~8.6]{Katz}. If the joint
connected group were proper, the subdirect product argument of
Theorem~\ref{hd:all} would identify two standard modules. After
a finite cover killing the component group there is a nonzero
flat map between the two systems over $\C$. Schmid's fixed part
theorem \cite[Theorem~7.22]{Schmid} applied to their Hom variation
makes each Hodge component of that map flat. A nonzero component
is invertible by irreducibility. Its bidegree must be $(0,0)$,
since a nonzero shift loses at least one extreme Hodge line.
In flat coordinates the two projective curves of holomorphic
three-forms are thus related by a constant projective transformation.

Put $z_i=t_i^{-5}$. At a zero of $z_i$ the monodromy is regular
unipotent by the Frobenius calculation of Section~\ref{hd:gapsection}.
At $z_i=1$ it is a transvection by \cite[Theorem~1]{CYY}, and at
$t_i=0$ the family extends smoothly. Positive powers preserve these
Jordan sizes. Thus on the completed covering curve the two functions
$z_i,z_j$ have a common zero. To distinguish their germs we use the
scalar equation of the holomorphic line. Its four solutions in a flat
frame are the entries of the first column of the period matrix.
They form a fundamental system by invertibility of the Euler frame.

Write $\partial=d/dz$ and $a=z/(1-z)$. Expanding the scalar equation
in Proposition~\ref{prop:riccati} as
$\partial^4+c_3\partial^3+c_2\partial^2+c_1\partial+c_0$ gives
\[
 zc_3=6-2a,\qquad z^2c_2=7-37a/5,\qquad
 z^3c_1=1-19a/5,\qquad z^4c_0=-24a/625 .
\]
Normalize the Wronskian to a constant by multiplying all solutions
by $\exp(\int c_3\,dz/4)$. The lift of the projective curve with
constant Wronskian is unique up to a constant, since scaling a lift
by a function multiplies its Wronskian by the fourth power of that
function. Substituting $\partial-c_3/4$ for $\partial$ and collecting
terms gives
\[
 \partial^4+p\partial^2+p'\partial+
      \tfrac3{10}p''+\tfrac9{100}p^2+W,\qquad
 \begin{aligned}
 p&=\frac{24z^2-34z+25}{10z^2(1-z)^2},\\
 W&=-\frac{16z^2+163z+46}{2500z^3(1-z)^4}.
 \end{aligned}
\]
For example $p=c_2-3c_3'/2-3c_3^2/8$. The constant term is
$b_4+c_3b_3+c_2b_2+c_1b_1+c_0$ where $b_0=1$ and
$b_{i+1}=b_i'-c_3b_i/4$.

Under $z=z(s)$ away from ramification the normalized lift is
multiplied by $(z')^{-3/2}$, since composition multiplies the
Wronskian by $(z')^6$. The transformed coefficients are
\[
 \widetilde p=(z')^2 p(z)+5\{z,s\},\qquad
 \widetilde W=(z')^4 W(z),\qquad
 \{z,s\}=(z''/z')'-\tfrac12(z''/z')^2 .
\]
Indeed the operator with $W=0$ is the symmetric cube of
$\partial^2+p/10$. Differentiating $v^3$ four times and substituting
$v''=-pv/10$ verifies the equation, and the cubes span by polarization.
The second order lift $(z')^{-1/2}v(z)$ has coefficient
$(z')^2p(z)/10+\{z,s\}/2$ by two differentiations. Cubing it gives
the claimed normalized lift. A scalar perturbation of the monic
fourth order operator acquires the factor $(z')^4$ on making the
transformed operator monic. This proves both laws.

On a small disc with $W\ne0,\infty$ take $h'=W^{1/4}$. Its choices
differ by affine maps and $\{h,z\}=(W'/4W)'-(W'/4W)^2/2$.
The Schwarzian chain rule makes
\[
                   J(z)=\frac{(p-5\{h,z\})^2}{W}
\]
a rational function invariant under the pullback just computed.
Thus $J(z_i)=J(z_j)$ wherever the frames are ordinary, hence
meromorphically. At zero,
\[
 z^2p\longrightarrow5/2,\qquad z^2\{h,z\}\longrightarrow15/32,
 \qquad z^3W\longrightarrow-46/2500 .
\]
The first two limits give $5/2-75/32=5/32\ne0$, so $J$ has a
simple pole. Its reciprocal is a local coordinate at zero. The
two functions agree near their common zero and hence everywhere,
contradicting distinctness of their fifth-power parameters.
\label{idx:en108}\end{proof}

\section{Polynomial sequences, examples and limits}\label{sec:poly}

A translation was used both to separate singularities and to make
the logarithmic term common. The two requirements can be distinguished.

\begin{thm}[Polynomial parameters]\label{thm:polynomials}
Fix $r\ge1$ and nonconstant $P_i\in\Q(X)$ such that each has a
pole at infinity, with $P_i(x)\sim a_i x^{d_i}$, $a_i>0$ and
$d_i\ge1$. Assume the functions are pairwise distinct. Their fifth
powers are then distinct since their leading coefficients are positive.

For every sufficiently large integer $n$, put $t_i=P_i(n)$,
$z_i=t_i^{-5}$ and $V_i=V_{t_i}$. The following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Let $L$ be one of the joint tuples obtained by concatenating
the indicated rows at the $r$ arguments $z_i$.
\[
 \begin{array}{c|l}
 m &\text{row at each argument}\\ \hline
 4 &(F,\theta F,\theta^2 F,\theta^3 F)\\
 6 &(F,\theta F,\theta^2 F,\theta^3 F,B,\theta B),\quad B=D\text{ or }Y\\
 6 &(F,Y,\theta Y,\theta^2Y,\theta^3Y,\theta^4Y).
 \end{array}
\]
For each number field $E\subset\C$ and each nonzero polynomial
$f\in E[X_1,\ldots,X_{mr}]$ one has
\[
       f(L)=0\quad\Longrightarrow\quad
       [E:\Q]\deg f\ \ge\ b H(n)^{1/(mr)}
\]
with $b>0$ and the threshold depending only on the maps.
\item No $V_i$ is of CM type. At most two indices have
$\operatorname{Hg}(V_i)\ne\Sp(V_i)$. If there are two, both satisfy
$\operatorname{End}_{\rm HS}(V_i)\ne\Q$.
\item If $(d_i,a_i)$ is independent of $i$, at most one index
is exceptional, all cross Hodge morphisms vanish and the full
indices have product Hodge group. The cycle surjectivities of
Corollary~\ref{hd:translate} and the flag bound of
Corollary~\ref{cor:flags} hold with these $t_i$.
\end{enumerate}
For very general $x\in\C$ with all $P_i(x)$ finite, smooth and
nonzero, the joint Hodge group of $\bigoplus_i V_{P_i(x)}$ equals
$\prod_i\Sp(V_{P_i(x)})$ for arbitrary $a_i,d_i$.
\end{thm}
\begin{proof}\label{proof:loc27}\phantomsection\label{idx:st18}
The joint geometric monodromy is full by
Proposition~\ref{prop:rigid} applied on the common ordinary locus.
This calculation also proves the very general assertion.
Apply the monodromy inclusion and the argument with bounded Hodge
classes in Proposition~\ref{prop:vg} on the common open subset of
$\PP^1_x$. Here each proper closed image in the base is finite,
so the exceptional set is at most countable. One must make this
calculation on the parameter curve itself. A countable union of
proper loci in the product of parameter curves could contain the
whole image of that curve.

Put $s=1/x$ and
\[
 h_i(s)=a_i^{-1}s^{d_i}P_i(1/s),\quad
 u_i=\frac{s^{d_i}}{a_i h_i(s)},\qquad
 G_i=\exp(-N\log h_i(s))R(u_i).
\]
Then $h_i(0)=1$ and on the positive branch
\[
 P(u_i)=Q\exp\big(N(d_i\log s-\log a_i)\big)G_i,\qquad
 G_i'=G_i A(u_i)u_i'-d_i N G_i/s .
\]
For polynomials $P_i$, write $H_i=h_i-1\in s\Q[s]$ to check
the $G$-function bounds.
Through degree $m$, only powers $k\le m$ from $R(u_i)$ can contribute.
The coefficients of $h_i^{-k}$ are obtained from the binomial
expansion in $H_i$ with integer multipliers for $k\ge1$. The
denominators from $H_i^j$ and $a_i^{-k}$ for $j,k\le m$ divide
$D^{2m}$ for a common integer $D$, in addition to those from $R$.
The logarithm expansion adds at most $\operatorname{lcm}(1,\ldots,m)$
and its exponential is truncated at degree three in the logarithm.
All ordinary Taylor coefficients are exponentially bounded by
holomorphy on a small disc.
For rational maps replace the polynomial argument for $h_i$ by
$h_i=(1+U_i)/(1+V_i)$ with $U_i,V_i\in s\Q[s]$. Use
\[
 h_i^{-k}=(1+V_i)^k
     \sum_{j\ge0}(-1)^j\binom{k+j-1}{j}U_i^j
 \quad(k\ge1),\qquad
 \log h_i=\log(1+U_i)-\log(1+V_i).
\]
Through degree $m$ the indices $j$ and all powers of $V_i$ may
be truncated at $m$. Enlarging $D$ to include the new denominators
therefore gives the same exponential bounds, for example
$D^{3m}$ for these powers and $a_i^{-k}$ together. Products, the displayed rational system
and its exterior version complete the required checks.

Loops with zero winding of $s$ retain the dense commutator image.
Even with different $a_i,d_i$, each individual left matrix in the
comparison preserves the same form up to the factor $\tau^3$.
The full graph and the two projected graphs of Section~\ref{sec:yuk}
therefore have exactly the same fibre descriptions and dimensions,
with $B$ evaluated at the new $u_i$. Indeed, for the first two
rows $v_i,w_i$ and $A_i=A(u_i)u_i'$ one has
\[
 \begin{aligned}
 v_i'&=v_iA_i,\qquad w_i'=w_i A_i-5d_i v_i/s,\\
 (v_i\wedge w_i)'&=(v_i A_i)\wedge w_i+v_i\wedge(w_iA_i).
 \end{aligned}
\]
The correction drops out because $v_i\wedge v_i=0$. The projected
systems have transcendence degrees $4r$ and $6r$ after adjoining
derivatives, exactly as for the translations. Applying the height
argument at $s=1/n$ and the coefficient norm proves the first
two bounds in \textup{(i)}.
For the coupling jets use once again the last paragraph of
Theorem~\ref{thm:Yonly}, whose nonvanishing leading coefficient
works independently of the argument. When the degrees and leading coefficients agree, the left
matrix is common and lies projectively in the same transporter $T$.
The flag elimination and the proofs of Corollaries~\ref{hd:translate}
and \ref{cor:flags} then apply unchanged.

It remains to control unequal leading terms. Restrict to a sublist
of $m$ indices and number them from $1$ to $m$. Put
$\alpha_i=d_i\log s-\log a_i$. The left matrices are
\[
 g_i=Q\exp(N\alpha_i)
    =g_1\exp\big((\alpha_i-\alpha_1)N\big).
\]
Since $N^4=0$ and $N$ is infinitesimally symplectic for $J_0$,
the matrices $\exp(bN)=I+bN+b^2N^2/2+b^3N^3/6$ are polynomial
in $b$ and preserve $J_0$. Thus a rational parameter space
containing the required projective tuples in its image is
\[
 T\times\mathbb A^{m-1}\longrightarrow(\mathrm{PGL}_4)^m,\qquad
 ([g],b_2,\ldots,b_m)\longmapsto
       ([g],[g\exp(b_2N)],\ldots,[g\exp(b_mN)]) .
\]
The domain has dimension at most $m+2$. This argument does not
assign any rationality to a logarithm. For a closed incidence of
codimension $c$ in the $m$ flag varieties the analogue of the
projection dimension calculation is
\[
 \dim\overline{\operatorname{pr}_{X_s}I}
                      \le 10m-c+(m+2).
\]
The extra parameters enter by polynomials of bounded degree,
so the same elimination over $\Q$ and the height estimate for
the $m$-tuple exclude such a condition whenever $c>m+2$.

For $m=1$ the CM condition has $c=4>3$. For $m=3$ three proper
Hodge groups have $c\ge2+2+2=6>5$. For $m=2$ a cubic flag
together with any other exceptional flag has $c\ge3+2=5>4$.
There are finitely many sublists of these lengths. Taking the
largest threshold gives all the stated exclusions. The case of
two nonscalar commutants gives only $c\ge4$ for $m=2$ and this
dimension argument gives no exclusion at equality. The same
limitation applies to the graph of a rational isomorphism
between two flags with unequal leading terms.
\label{idx:en18}\end{proof}

For instance, take $P_i(X)=X^2+c_iX$ with distinct rational $c_i$.
The only finite critical value is $-c_i^2/4$, outside $\mu_5$.
Thus $P_i^5-1$ is monic and squarefree. Equal root sets would force
equal polynomials and hence $c_i=c_j$ by comparing the coefficients
of $X^9$. This gives the assertions even though separations between
labels grow linearly in $n$.

For an example with poles take
$P_i(X)=X+c_i+1/X$ with distinct rational $c_i$. Every equation
$P_i(X)=1$ has a nonzero root. There all other functions are
finite and their values are $1+c_j-c_i$, rational and different
from one. The joint conclusions with a common leading term apply
to this list. For unequal degrees $P_i(X)=X^{d_i}$, with distinct
positive integers $d_i$, the singular sets have cardinalities
$5d_i$ and are pairwise different even when one is contained in
another.

\subsection{Joint separation of the two auxiliary families}
The affine translates of Lemma~\ref{lem:endtranslate} suffice for a single common slope. For general functions we need to distinguish two independent sources of coincidence, recorded by the two real multiplication planes of each auxiliary surface.

Here $A_{v,t}=\operatorname{Jac}(Z_{v,t})$ from
Proposition~\ref{prop:curves} is exactly $P_{v,t}$ in
\cite[\S3]{Series05}. Both quotient maps use $x\mapsto t^5/x$
and $y\mapsto-t^{v+2}(1-x)(1-x/t^5)/(xy)$.
Lemma~\ref{lem:gap} and Proposition~\ref{prop:geom} reproduce
the calculation of \cite[Lemma~4.1 and Proposition~4.2]{Series05}
up to the necessary identities. We include that direction for the
specialization argument. The explicit isogenies proving the converse
are given in \cite[\S3]{Series05}. In particular this use of
projective periods of the auxiliary surfaces is independent of
the orbit hypothesis $\mathsf P$ for the mirror threefolds.

\begin{lem}[Exponent differences]\label{lem:gap}
In a flat local basis for the $k$th real multiplication plane of
$H^1(A_{v,t})$, $k=1,2$, the holomorphic line has a projective
coordinate $\tau_{v,k}$ given by a ratio of independent solutions
of a Gauss equation in $s=t^5$. The planes are ordered by the
eigenvalues $\zeta^k+\zeta^{-k}$. The absolute exponent differences
are as follows. Write $A$ for type $3$ and $B$ for type $4$. For the two rows of type $A$ one has
\begin{equation}\label{eq:sch}
 \{\tau_{3,1},s\}-\{\tau_{3,2},s\}=\frac{4}{25s^2(1-s)} ,
\end{equation}
where $\{f,s\}=f'''/f'-\tfrac32(f''/f')^2$.
\[
\begin{array}{cc|ccc|ccc}
 v&k&a&b&c&\delta_0&\delta_1&\delta_\infty\\\midrule
 3&1&3/5&3/5&6/5&1/5&0&0\\
 3&2&1/5&1/5&2/5&3/5&0&0\\
 4&1&4/5&3/5&7/5&2/5&0&1/5\\
 4&2&3/5&1/5&4/5&1/5&0&2/5
\end{array}
\]
\end{lem}
\begin{proof}\label{proof:loc28}
Use $A_{v,t}=\operatorname{Jac}(Z_{v,t})$, $\iota=\iota_v$, $T=d^*+(d^{-1})^*$ and $\zeta=\zeta_5$ as in the involution calculation in Proposition~\ref{prop:curves}. We give the period calculation to fix both the coordinate and the
ordering of the embeddings. Write $\langle u\rangle$ for fractional
part and set
\[
 \alpha_0=\langle 2k/5\rangle,\quad \alpha_1=\langle vk/5\rangle,
 \quad\alpha_s=1-\alpha_1,\quad\alpha_\infty=1-\alpha_0.
\]
For $1\le k\le4$ a differential of deck eigenvalue $\zeta^{-k}$
is, up to a scalar depending on $s$,
\[
         \omega_k=x^{-\alpha_0}(1-x)^{-\alpha_1}
                           (s-x)^{-\alpha_s}\,dx .
\]
This is $dx/y^k$ multiplied by integer powers of the three linear
factors and a scalar. At a finite mark of weight $\alpha$ the order
in a fifth-root parameter is $4-5\alpha\ge0$. At infinity the same
calculation applies since the four weights sum to two. The four
nonzero forms of distinct characters exhaust the genus. Complex
conjugation gives one antiholomorphic line in each nontrivial
character as well. As $\iota^*$ exchanges opposite characters,
$1+\iota^*$ on the $-k$ character identifies that plane with the
$k$th plane on the quotient. Projection back to the character is its
inverse. These maps are flat and respect the holomorphic lines.

For real $0<s<1$, lift the interval from $0$ to $s$ and subtract
its deck translate. Both endpoints are fixed, and the period is
a nonzero constant times the integral on the interval. Setting
$x=sz$ gives, up to a common scalar,
\[
 s^{1-\alpha_0-\alpha_s}\int_0^1
 z^{-\alpha_0}(1-z)^{-\alpha_s}(1-sz)^{-\alpha_1}\,dz.
\]
Euler's integral formula \cite[(15.6.1)]{DLMF} gives the parameters
$a=\alpha_1$, $b=1-\alpha_0$, $c=2-\alpha_0-\alpha_s=a+b$.
In particular $c>b>0$, and the branch on $0<s<1$ satisfies
the argument condition in Euler's formula. The scalar and
common power do not change a projective coordinate.
The integral diverges as $s\uparrow1$ by monotone convergence, since
$\alpha_1+\alpha_s=1$. The indicial equation at $1$ has a double
root zero. The logarithmic coefficient is therefore nonzero by the
regular singular expansion. Continuation around $1$ adds a nonzero
multiple of a bounded local solution and gives an independent period.
The two periods exhaust the two-dimensional space of possible period
functions for this differential. This also follows from the
triangle-map construction of \cite[Proposition 6.3]{Wright}.
The calculations can be made first on the $s$-line of the covers
and then pulled back to the $t$-line of the quotients.

In the notation of \cite[(15.10.1)]{DLMF}, the equation is
$y''+p y'+q y=0$, where
\[
 p=\frac{c-(a+b+1)s}{s(1-s)},\qquad q=-\frac{ab}{s(1-s)} .
\]
Thus $(\delta_0,\delta_1,\delta_\infty)=(|1-c|,0,|a-b|)$,
giving the table. A ratio of independent solutions is locally
univalent away from the singularities, by the Wronskian identity
$W'=-pW$. For the ratio $\tau=y_1/y_2$, logarithmic differentiation
of $\tau'=W/y_2^2$ gives $\tau''/\tau'=-p-2y_2'/y_2$.
Differentiating once and subtracting half the square gives
$\{\tau,s\}=2q-p'-p^2/2$. For the four successive rows its
numerator over $50s^2(s-1)^2$ is respectively
\[
 \begin{array}{ll}
 25s^2-24s+24,&25s^2-16s+16,\\
 24s^2-20s+21,&21s^2-20s+24 .
 \end{array}
\]
Subtracting the first two gives \eqref{eq:sch}.
\end{proof}

\subsection{How a homomorphism constrains ramification}
A single differential equation could allow extra changes of variable.
The second one records a different order at the same point. Their
ratio of orders eliminates the ramification index of the base change.

\begin{prop}[Necessary identities for an auxiliary homomorphism]\label{prop:geom}
Let $X$ be a smooth connected complex algebraic curve and $t,u$ nonconstant rational functions on $X$. Put $F=t^5$ and $G=u^5$. Over an algebraic closure of the function field we have
$\operatorname{End}^0(A_{v,t})=E$. A nonzero homomorphism $A_{v,t}\to A_{w,u}$ requires one of the following identities.
\begin{equation}\label{eq:possibilities}
 \begin{array}{c|c}
 (v,w)& \text{necessary identities}\\ \midrule
 (3,3)& G=F\ \text{or}\ G=F/(F-1)\\
 (4,4)& G=F\ \text{or}\ G=1/F .
 \end{array}
\end{equation}
If just one parameter is constant, smooth and nonzero, there is no nonzero homomorphism.
\end{prop}
\begin{proof}\label{proof:loc29}
\emph{Step 1. The two flat blocks.}
A geometric generic homomorphism is defined over a finite extension
of the function field. Normalize the base in that extension, take
its smooth projective completion, and restrict to an open set where
the map extends between the abelian schemes. This is possible by
spreading out the morphism and the group law. The induced map on
rational first cohomology is flat and respects the Hodge filtration.
It is faithful on homomorphisms, since a homomorphism of complex
abelian varieties is determined by its map on the period lattice.
We may reverse direction by dualizing with the polarizations. In
particular, in the case of one constant family we can take the source
of the cohomology map to be constant. Its fixed holomorphic subspace
must land in a varying line on each target plane. The intersection
of each such family of lines is zero by Lemma~\ref{lem:gap}.
Complex conjugation then gives zero on the whole source.

For nonconstant parameters, project the flat map into its four blocks
using the two idempotents of $T$ on each side. In rational flat
bases the projector on an eigenvalue $\lambda$ of $T$ is
$(T-\lambda' I)/(\lambda-\lambda')$ for the other eigenvalue
$\lambda'$. The entries belong to $E$. Conjugation of their
coefficients by the nonidentity automorphism of $E$ interchanges
the two projectors on both sides. Since the initial map is rational,
if the $(i,j)$ block is nonzero then so is the $(3-i,3-j)$ block.
This argument conjugates the matrices only, without acting on any
period value.

A nonzero constant block between two planes must have rank two.
For a rank-one block, the varying source line avoids its fixed kernel
on an open set. Its image would be a fixed line there, contradicting
variation of the target line. Thus for one permutation $\pi$ of
$\{1,2\}$ both pairs of projective coordinates are related by
constant fractional linear transformations. This reasoning allows
additional nonzero blocks. We use only the two associated with one
permutation.

\emph{Step 2. Local comparisons.}
For a local parameter $z$ at any point of the completed covering
curve the chain rule \cite[(1.13.21)]{DLMF} gives
\begin{equation}\label{eq:chain}
 \{\tau_{v,k}\circ F,z\}
  =\{\tau_{v,k},F\}(F')^2+\{F,z\}
  =\{\tau_{w,\pi(k)}\circ G,z\}.
\end{equation}
The second equality follows because a fractional linear map has
zero Schwarzian. The expressions are meromorphic, so equality on
the smooth open set extends over the omitted points. At infinity
one can use the inverse coordinate by the same chain rule.

At an ordinary value set $\delta=1$. At every value the coefficient
of the inverse square in the Schwarzian is $(1-\delta^2)/2$ by
Lemma~\ref{lem:gap}. If the local degree of $F$ is $m$, a coordinate
on the target pulls back as $az^m(1+O(z))$, $a\ne0$. Its Schwarzian
has leading coefficient $(1-m^2)/2$ at $z^{-2}$. The other term in
\eqref{eq:chain} adds $m^2(1-\delta^2)/2$. Accordingly at each point
of the covering curve, with $n$ the local degree of $G$, one has
\[
 m(\delta_{v,1}(F),\delta_{v,2}(F))
   =n(\delta_{w,\pi(1)}(G),\delta_{w,\pi(2)}(G)).
\]
Taking nonnegative square roots is justified because the exponent
differences are absolute values. Multiplying the two coordinates
by five, the complete list is
\[
 \begin{array}{c|cccc}
     &0&1&\infty&\text{ordinary}\\ \midrule
   A &(1,3)&(0,0)&(0,0)&(5,5)\\
   B &(2,1)&(0,0)&(1,2)&(5,5).
 \end{array}
\]
No positive multiple of $(1,3)$ can equal a positive multiple of
a type $B$ pair in either order. Every nonconstant map from the completed curve
assumes zero, so a mixed comparison is impossible.

For an endomorphism of a single generic surface $F=G$.
Above zero even one off-diagonal block is impossible. Each
diagonal block preserves a nonconstant family of lines, so it is
scalar, as a nonscalar matrix has at most two eigenlines.
For a dimension count take any finite independent collection of
rational endomorphisms on one common cover. Evaluation on a smooth
fibre is injective on their rational span by flatness and faithfulness.
Rational matrices independent over $\Q$ remain independent over
$\C$, and the space of pairs of scalar blocks has complex dimension
two. The existing action of $E$ therefore accounts for every
endomorphism.

\emph{Step 3. Type $B$.}
If $\pi$ is the identity, the zero and pole divisors of $F$ and $G$
agree, including multiplicity, by the two distinct ordered ratios.
If $\pi$ is the transposition, the divisors are interchanged.
Thus $G=cF$ or $G=c/F$ for a constant $c\ne0$. The preimages of
$1$ coincide because only $1$ has both differences zero. Evaluating
there gives $c=1$.

\emph{Step 4. Type $A$.}
At zero the order forces $\pi$ to be the identity. The inverse
images of the set $\{1,\infty\}$ agree, but the table alone does
not distinguish the two values. Subtract the two equations
\eqref{eq:chain}. The terms $\{F,z\}$ and $\{G,z\}$ cancel on their
respective sides, and \eqref{eq:sch} yields
\[
        \frac{(dF)^2}{F^2(1-F)}
          =\frac{(dG)^2}{G^2(1-G)}.
\]
Adjoin both square roots on a further connected finite cover and put
\[
 W_F=\frac{1+\sqrt{1-F}}{1-\sqrt{1-F}},\qquad
 F=\frac{4W_F}{(1+W_F)^2},\qquad
 \frac{dW_F}{W_F}=-\frac{dF}{F\sqrt{1-F}} .
\]
Define $W_G$ in the same way. Equality of squares of the logarithmic
differentials implies equality up to a single sign in the function
field. Hence $W_G=cW_F$ or $W_G=c/W_F$ with $c\in\C^\times$.
The preimages of $\{1,-1\}$ under $W_F,W_G$ coincide since those
values lie over $\{1,\infty\}$ in the displayed rational formula.
At a point with $W_F=1$ this forces $c=\pm1$. Replacing $W_F$
by its inverse fixes $F$, and replacing it by $-W_F$ gives
$F/(F-1)$. The identities descend since $F,G$ were functions
on the original curve and pullback of its function field is
injective. This proves necessity in \eqref{eq:possibilities}.

\end{proof}

\begin{cor}[Bounded degree on a fixed curve]\label{linear:curve}
Let $k\subset\C$ be a number field, $C/k$ a smooth geometrically connected curve and $t_j\in k(C)$ nonconstant, with pairwise distinct fifth powers $F_j=t_j^5$. Let $J$ be a set of positions such that for distinct $i,j\in J$
\[
          F_i F_j\ne 1,\qquad F_i F_j\ne F_i+F_j.
\]
At all but finitely many closed points of degree at most a fixed $d$, the specialized surfaces at the positions in $J$ are simple, have geometric endomorphism algebra $E$, and admit no geometric homomorphisms between different positions.
On a rational parameter line the second inequality is automatic.
\end{cor}
\begin{proof}\label{proof:loc30}
On the common smooth open take the product of the genus-four Jacobians in Proposition~\ref{prop:curves}. Their geometric generic fibres are squares up to isogeny by the explicit involution there. Extension to an algebraic closure of $\C(C)$ is faithful on homomorphisms. Proposition~\ref{prop:geom} therefore gives zero off-diagonal blocks between different positions and diagonal algebras $M_2(E)$ for the individual Jacobians. Specialize the endomorphism ring of the product by \cite[Theorem~A.2]{OSZ} with degree bound $d$. Taking the same idempotent corners as in Lemma~\ref{lem:endtranslate} proves the claim, including simplicity. Indeed a proper isogeny factor would induce a nontrivial idempotent in $E$.

If $F_iF_j=F_i+F_j$ on a rational line, the functions $1/t_i,1/t_j$ yield a nonconstant map to the smooth plane curve $X^5+Y^5=Z^5$. It extends over the projective line by properness. The target has genus six by adjunction, contradicting Riemann--Hurwitz.
\end{proof}

\subsection{Linear forms and joint cycle classes}\label{blocks:section}

\begin{figure}[H]\centering
\begin{tikzpicture}[x=47mm,y=19mm,every node/.style={font=\footnotesize}]
\node[outside] (a) at (0,0) {Hodge specialization\\\cite[Theorem~6.6]{BBU}};
\node[outside] (b) at (1,0) {Open images\\\cite[Theorem~1.1]{CT}};
\node[outside] (c) at (2,0) {Endomorphisms\\\cite[Theorem~A.2]{OSZ}};
\node[inside] (u) at (0,-1.05) {Hodge groups\\Proposition~\ref{prop:rigid}};
\node[inside] (v) at (1,-1.05) {Arithmetic groups\\Theorem~\ref{main:nf}(i)};
\node[inside] (w) at (2,-1.05) {Surface separation\\Corollary~\ref{linear:curve}};
\node[result] (d) at (1,-2.1) {Pairwise count\\Theorem~\ref{blocks:thm}};
\node[inside] (e) at (2,-2.1) {Saturation\\Lemma~\ref{lem:oneoriginal}};
\draw[arr] (a)--(u);\draw[arr] (b)--(v);\draw[arr] (c)--(w);
\draw[arr] (u)--(d);\draw[arr] (v)--(d);\draw[arr] (w)--(d);\draw[arr] (e)--(d);
\end{tikzpicture}
\caption{The first two columns give separate conclusions for Hodge and Tate classes. The third contributes to their integral versions with originals. The count uses only the relevant columns.}
\figlegend
\end{figure}

For a smooth projective $X/k$ we call a vector of $H^{2a}_{\mathrm{\acute et}}(X_{\bar k},\Z_\ell(a))$ potential Tate if fixed by an open subgroup of $G_k$. Integral potential surjectivity means that all these vectors lie in the image of $\CH^a(X_{\bar k})\otimes\Z_\ell$. Each finite sum of such cycles descends to some finite extension. We impose no descent to $k$ on these representatives. The rational definition uses $\Q_\ell$ in both places.

\begin{thm}\label{blocks:thm}
In the notation of Theorem~\ref{intro:blocks} there exists $\mathcal D\subset\Z_{>0}^s$ with
\[
   \lim_{B\to\infty} B^{-s}\#(\mathcal D\cap[1,B]^s)=1
\]
on which the $t_j$ are defined, smooth and nonzero with distinct fifth powers. For every $\mathbf n\in\mathcal D$ we have
\[
 \operatorname{Hg}\left(\bigoplus_j V_{t_j}\right)=\prod_j\Sp(V_{t_j}),\qquad
 G_{\ell}^{\circ}=\left\{(g_j)_j\in\prod_j\operatorname{GSp}(V_{t_j,\Q_\ell})
                 \mid \nu(g_j)=\nu(g_1)\right\}
 \quad(\ell\in\Lambda),
\]
where $G_\ell$ is the joint arithmetic Zariski group of the mirror summands.
For every $J$ as in Corollary~\ref{linear:curve}, here requiring only $(T_i T_j)^5\ne1$ for distinct $i,j\in J$, the conclusions about the auxiliary surfaces hold on this same set. The cycle assertions of Theorem~\ref{intro:blocks} follow. The specialization theorem \cite[Theorem~6.6]{BBU} is used only to include the Hodge conclusion.
\end{thm}

\begin{proof}\label{proof:loc31}
\emph{One integer.}
For the Hodge assertion we use the following instance of
\cite[Definition~6.3 and Theorem~6.6]{BBU}. For a smooth projective
family over an open of the projective line over a number field,
we require Hodge genericity at a set of positive integers of
natural density one for the integral third cohomology variation
modulo torsion. For a parallel use of the ambient variation and
its rational projectors see Zheng \cite[\S6.3]{Zheng}.

Suppose first that all parameters are rational functions of a single integer $n$. Delete finitely many bad values, including fifth-power coincidences. Proposition~\ref{prop:rigid} gives full geometric monodromy. As in Proposition~\ref{prop:vg}, its connected group lies in the generic Hodge group and polarization forces equality with the product. Apply \cite[Definition~6.3 and Theorem~6.6]{BBU} to the third cohomology of the fibre product of the smooth original families over this open in $\PP^1_k$. Its K\"unneth decomposition is the direct sum of the third cohomologies since each first cohomology vanishes. After adjoining $\mu_5$ to $k$ the diagonal averages define flat rational projectors. A Hodge-generic point for the full variation remains generic for this direct summand, since the group on the summand is the image of the full group. Its integral lattice can be taken by intersection. This proves the Hodge assertion off $o(B)$ integers in $[1,B]$. Theorem~\ref{main:nf}\textup{(i)} with $d=1$ proves the arithmetic assertion outside a finite set. Corollary~\ref{linear:curve} handles the auxiliary surfaces. Applying the same arguments to $-n$ and deleting zero gives the bounds on $[-CB,CB]$ for every fixed positive $C$.

\emph{Classes under shifts.}
For a nonconstant function $f\in k(x)$ classify its full individual mirror spaces at integer arguments in three ways. Use the isomorphism class of the rational Hodge structure $\mathfrak{sp}(V_{f(n)})$ under the adjoint action, the isomorphism class of the corresponding $\Q_\ell$-representation of $G_k$ after restriction to some open subgroup, and, separately for each $v$, the geometric isogeny class of $A_{v,f(n)}$. In the second definition, equivalence means the existence of a common open subgroup on which the two representations are isomorphic. Finite intersections give transitivity. In each classification discard undefined and individually exceptional arguments for the required property. For the auxiliary classification only simplicity and endomorphism algebra $E$ are required.

For any fixed positive integer $h$, the functions $f(x)^5$ and $f(x+h)^5$ are distinct and cannot be reciprocal. Indeed either violation would make $f^5$ periodic with period $h$ or $2h$. Its poles would then avoid the finite line, and comparison of the coefficient just below the leading degree would force a periodic polynomial to be constant. Apply the one-integer argument to this pair. A full product rules out an isomorphism of the adjoints since one simple factor acts nontrivially on only one space. This remains true on any open Galois subgroup by equality of connected Zariski closures. Thus the number $E_h(B)$ of same-class pairs at distance $h$ is $o(B)$ in each classification. For the arithmetic and auxiliary classifications it is even bounded for fixed $h$.

Partition $[-CB,CB]\cap\Z$ into successive intervals of at most $M$ integers. Within each, pair every occurrence of a class other than the first with its first occurrence. Then
\[
 \max_{\mathcal E}\#\mathcal E
 \le \left\lceil (2\lfloor CB\rfloor+1)/M\right\rceil+
            \sum_{h=1}^{M-1}E_h(B).
\]
Divide by $B$, take an upper limit with $M$ fixed and then let $M$ tend to infinity. This proves $\max_{\mathcal E}\#\mathcal E=o(B)$ without a uniform estimate in $h$.

\emph{Pullback to a box.}
Fix $C$ larger than all sums of absolute coefficients of the $L_i$. Each value of a nonzero form has at most $B^{s-1}$ preimages in the box by fixing all but one coordinate. Individual failures thus cost $o(B^s)$. If $L_i,L_j$ are dependent, they are integer multiples of a single primitive integral form. Absorb these nonzero multiples in the two functions and apply the one-integer argument, with the same fibre bound. Substitution of a nonconstant linear form is injective on the rational function field, so the required identities cannot be created by this reduction.

For independent $L_i,L_j$ a nonzero two-column minor shows that each pair of values has at most $B^{s-2}$ preimages. For each of the $O(B)$ choices in the second interval only $o(B)$ choices in the first can belong to its class, uniformly by the preceding bound. This count also compares different surface types since the first interval is partitioned by geometric isogeny to any given second surface. Thus $o(B^s)$ deletions suffice. Equal fifth powers give isomorphic mirror summands over a finite extension by coordinate rescaling on the original and the invariant projector, hence are excluded as well. For auxiliary comparisons impose the exclusion only on pairs allowed in $J$.

\emph{Joint groups.}
A proper connected subdirect group of the symplectic factors would identify a pair of their adjoint Lie algebras, by the simple-ideal argument of Theorem~\ref{hd:all}. The identification is defined over the coefficient field since the pair image is the graph of an isomorphism and both projections are defined there. The adjoint actions intertwine on the connected group because the graph is its stable Lie algebra. For Galois representations restrict first to the open subgroup mapping to the identity component. Thus the identifications are among those just excluded. In the arithmetic case apply the argument to the derived Lie algebra. The scalar centre acts trivially on the adjoints, and the common multiplier fills $\mathbf G_m$ by the cyclotomic character. Taking finitely many unions over pairs, types and primes proves both group formulas.

\emph{Cycles.}
The proof of $(1)\Rightarrow(4)$ of Theorem~\ref{hd:all} uses only the Hodge group and \ref{in:geom}--\ref{in:aux}, valid also for these algebraic labels. For the arithmetic group the abelian sources satisfy the product Mumford--Tate theorem used in \ref{in:aux}. Their simple derived factors have type $A_1$ and cannot share a simple quotient with a mirror factor of type $C_2$. Thus the symplectic product acts independently on the mirror slots in the joint derived group. Its invariants are complete matchings. Each matching pair contributes the character of $\Q_\ell(-3)$, so after removing it and the corresponding twist the remaining tensor has weight zero on the auxiliary sources. It is algebraic by \ref{in:aux}. This proves both rational assertions.

If $e_j\le1$ with support in $J$, a rational K\"unneth summand using an auxiliary first cohomology has just one slot in its isogeny class. The central sign on that class excludes invariants as in Theorem~\ref{main:mixed}, also for the connected arithmetic group by the auxiliary comparison. Only even classes and mirror matchings remain. At most one matching slot per label is pulled back by the graph. By \ref{in:int} and Lemma~\ref{lem:oneoriginal} these integral tensors span direct summands of the free K\"unneth lattices. Tensor products preserve these splittings, and so does scalar extension to $\Z_\ell$ under comparison. Intersecting the rational span with the integral lattice gives exactly their integral span. All generators are algebraic over $\bar k$ by the graph, the even dual bases and the diagonal, with descent of complex cycle classes by Proposition~\ref{hd:absolute}. This proves the integral assertions without any integral decomposition into auxiliary summands and completes the proof of Theorem~\ref{intro:blocks}.
\end{proof}

For example take $n_1^2+1$, $n_2+1/n_2$ and $1/(n_1+n_2)$ as three labels. All may carry one original and arbitrary mirror powers. If $1/(n_1^2+1)$ is added, the rational conclusions allow all four originals, whereas the integral argument permits only one original among the first and fourth positions. The exclusions are made before choosing the multiplicities.

\begin{cor}[Potential Tate classes along curves]\label{linear:tate}
For the data in Corollary~\ref{linear:curve} take a finite set $\Lambda$ of primes. Outside finitely many closed points of degree at most $d$, rational potential Tate surjectivity holds for all products in Theorem~\ref{intro:blocks}, and integral potential Tate surjectivity holds for $e_j\le1$ supported on $J$, at every $\ell\in\Lambda$.
\end{cor}
\begin{proof}\label{proof:loc32}
Use Theorem~\ref{main:nf}\textup{(i)} and Corollary~\ref{linear:curve} over the residue fields. The cycle argument above applies directly. Both exceptional sets are finite and independent of the powers.
\end{proof}

\subsection{Algebraic coefficients and parameters of controlled height}

The restriction to integral $n$ is useful for measuring the gaps.
The height argument itself only requires one place at which $1/n$
is sufficiently small. This gives the following extension, whose
scope is independent of the arithmetic theorem for rational labels.

\paragraph{An extension of Theorem~\ref{thm:polynomials}.}
Fix a number field $k\subset\mathbb R$ with its displayed real
embedding and a constant $\epsilon>0$. Allow the rational functions
of this theorem to have coefficients in $k$, with positive leading
terms in the chosen embedding and pairwise distinct functions. Replace $n$ by positive $x\in k$ of large absolute
logarithmic Weil height $h=h(x)$, subject to the growth condition
\[
             \log x\ge\epsilon\, h^{2/5}(\log h)^{4/5}.
\]
In particular one may take $\log x\ge\epsilon h$ for all large $h$.
Then the stated bounds for numerical relations and flags hold with
$H(n)$ replaced by $h(x)/\log h(x)$. The bounds on exceptional indices
and the geometric conclusions for mirrors hold with the same
conditions on the leading terms. This makes no assertion about
arithmetic monodromy at individual nonrational labels.

Indeed all monodromy and dimension calculations took place over
$\C$. The graph torsors, their projections and the transporter
incidences are defined over $k$ after specializing $s=1/x$. The
Taylor expansions are $G$-functions over $k$. Multiply the finitely
many coefficients of the polynomials $U_i,V_i$ and the $a_i^{-1}$
by a common positive integer to obtain algebraic integers. The
same truncated binomial sums then give exponential bounds for
common denominators, and holomorphy on a sufficiently small disc
for each of the finitely many embeddings gives the conjugate
bounds. The connected graph and domination arguments give the
same transcendence degrees over $k(s)$, because they already give
the lower bounds over $\C(s)$ and rational equations over $k(s)$
give the upper bounds.

Apply \cite[Theorem~3.13]{BBU} over $k$ at the chosen real place.
Here the fixed-degree argument for a global relation is insufficient
because other places can also be small. Write
$-\log|1/x|_v=\kappa_v\log x$ with $\kappa_v>0$ fixed by the
normalization and $h=h(x)=h(1/x)$. In the degree range
$\delta\le b(h/\log h)^{1/\lambda}$ the first height inequality
follows as in \eqref{hd:BA}. For the smallness inequality the
required exponent is at most
\begin{align*}
 c_2\delta^{\lambda/(\lambda+1)}h^{1/(\lambda+1)}\log h
 &\le c_2 b^{\lambda/(\lambda+1)}
           h^{2/(\lambda+1)}(\log h)^{\lambda/(\lambda+1)}\\
 &\le c_2 b^{\lambda/(\lambda+1)} h^{2/5}(\log h)^{4/5}.
\end{align*}
For the last inequality, factor out $\log h$ and use
$h^2/\log h>1$ and $\lambda\ge4$. Decrease $b$ so that
$c_2 b^{\lambda/(\lambda+1)}\le\kappa_v\epsilon$ for each of the
finitely many tuples. The displayed upper bound is then at most
$-\log|1/x|_v$. Thus the exponent $2/5$ suffices simultaneously
for the rows, the minors and the full matrices.
For equations over $E$ take norms from $kE$ to $k$, of degree at
most $[E:\Q]$, using geometric irreducibility exactly as in
Corollary~\ref{cor:flags}. For Hodge conditions the endomorphisms
and maps are still rational in Betti coordinates. This proves the
extension. In particular the numerical and flag estimates apply
to rational fractions $x=m/d$ in lowest terms, $m>d>0$,
$d\le m^{1-\epsilon}$, since $h(x)=\log m$.

There is further latitude for the geometric exclusions alone.
For each relevant sublist of length $m$ the degree in flag
elimination is bounded independently of $x$, and the full matrix
tuple has $\lambda=10m$. Thus the sufficient exponent above
before replacing $\delta$ by its growing upper bound is
$O(h^{1/11}\log h)$. Along any sequence with $h\to\infty$ and
\[
       \frac{\log x}{h^{1/11}\log h}\longrightarrow\infty
\]
the same exceptional-index bounds and their geometric consequences
for mirrors therefore hold eventually. We do not infer the full
quantitative degree bounds from this last growth condition.

The proof of Proposition~\ref{prop:rigid} works over the chosen complex
embedding and needs only that the fifth powers be different. The
positivity condition on the leading terms prevents distinct
functions from differing by a fifth root of unity.

\subsection{Simultaneous arithmetic groups over a fixed number field}

\begin{proof}[Proof of Theorem~\ref{main:nf}]\label{proof:loc33}\phantomsection\label{idx:st109}\phantomsection\label{proof:nf}
Fix $\ell\in\Lambda$. The argument has three steps. We first
treat a fixed parameter curve. We then show that a pair with
a common simple factor has the same places of bad reduction for
the mirror representation away from a fixed finite set. The
truncated counting function of the union of the two boundaries
will then be too small for such pairs to be dense.

\paragraph{Specialization on a curve.}
Restrict to an open where all the parameters lie in $U$ and their
fifth powers are distinct. Use the direct sum of the integral
third cohomology local systems of the split mirrors, discarding
torsion. By Proposition~\ref{prop:rigid} and comparison the geometric
image is Zariski dense in $\prod_i\Sp_4$ over $\Q_\ell$. Its compact
$\ell$-adic Lie algebra is an ideal in the Lie algebra of this
product. Indeed its stabilizer under the adjoint action is closed
and contains the dense image. Every simple projection is nonzero,
since the projected compact group is infinite and a zero-dimensional
compact $\ell$-adic Lie group is finite. The Lie algebra is therefore
the whole product and in particular perfect. This verifies the
geometrically Lie perfect hypothesis in the uniform open image
theorem of Cadoret and Tamagawa \cite[Theorem~1.1]{CT}. The
arithmetic Zariski group contains the geometric product and fills
the remaining common multiplier since the cube of the cyclotomic
character has infinite image. More precisely the multiplier is
the character on $\Q_\ell(-3)$, the inverse cube in the usual
cyclotomic convention. Off finitely many closed points of degree
at most $d$ the specialized image is open in the generic arithmetic
image and therefore has the same connected Zariski closure.
Here finite index suffices, as a connected algebraic group cannot
be a finite union of translates of a proper closed subgroup.
This proves part \textup{(i)}. We will also use this argument
when one parameter of a pair is constant. The geometric Lie
algebra is then the single varying $\mathfrak{sp}_4$, still perfect.
If the constant has full arithmetic group, the generic group
contains the varying symplectic group and surjects onto the constant
similitude group. Its common multiplier then forces the asserted
full group for that pair.

\paragraph{A local test.}
On the parameter line let $D_0=\mu_5\cup\{\infty\}$. At a finite
place $\mathfrak p\nmid5\ell$ of $k$, inertia on the mirror part
at $t\in U(k)$ has infinite image exactly when the reduction of
$t$ meets $D_0$. Indeed, away from the divisor one can use the
invariant summand of the original pencil, lisse by smooth proper
base change, also at $t=0$. Take the invariant sublattice in the
free third cohomology of that pencil. It realizes the mirror
representation rationally by the graph correspondence, including
when $\ell=5$. The invariant lattice is lisse since it is stable
under parallel transport. The diagonal action can be defined
after an unramified extension at $\mathfrak p$.

Here is the specialization at a contact. With $\pi$ a uniformizer
take the strict henselization $R$ of the local ring of the parameter
line over the local integers at the contact. Its regular parameters
are $\pi,s$ with $s=t-\zeta$ for a fifth root $\zeta$, or $s=1/t$
at infinity. The horizontal inertia at $(s)$ has residue characteristic
zero. At each finite level modulo $\ell^a$ its action is that of
the geometric punctured disc, by comparison on the generic curve
and the description of tame inertia by roots of $s$. It is unipotent
before reduction, with nonzero logarithm by
Proposition~\ref{prop:rigid} and its proof. Hence its finite-level
order is a power of $\ell$, by reduction first modulo $\ell$ and
then by the successive congruence kernels.

Adjoin $w^{\ell^b}=s$ with $\ell^b$ a multiple of this order. The
resulting ring is again strictly henselian and regular, with
parameters $\pi,w$, since it is finite local of dimension two
and has unchanged residue field. The finite cover trivializing
the local system modulo $\ell^a$ over $R[1/s]$ now has normalization
unramified above $(w)$ by tame base change \cite[Tag~0BRM]{Stacks}.
At the other primes of height one it was already \'etale. The
normalization is finite by excellence and \'etale by purity
\cite[Tag~0BMB]{Stacks}, hence split. The original action thus
factors through the Kummer cover of $s$, which is cyclic since
$\ell$ is invertible and all the required roots of unity lie in $R$.
The horizontal inertia surjects on this cyclic group. For the
section at the given point one has $s=\pi^m e$ with $e$ a unit
and $m>0$. Hensel's lemma supplies compatible roots of $e$ in the
strict local trait, so the action is the $m$th power of horizontal
inertia for compatible generators. Passing through all finite levels
multiplies the logarithm by $m$, up to an $\ell$-adic unit, and
leaves it nonzero. This proves the local test and its persistence
over finite extensions.

\paragraph{From a common factor to a bound for the union.}
By part \textup{(i)} applied to the parameter line there are only
finitely many failures for single parameters in $U(k)$. Discard
them. In a pair $(t,u)$ with $t^5\ne u^5$ failure of the group
assertion now forces a diagonal identification of the two simple
Lie algebras. Indeed the connected group has trivial unipotent
radical by the two surjective projections and is thus reductive.
Its derived projections are both full, and if their product were
full the common multiplier would finish the proof. In the diagonal
case the standard modules are isomorphic on the derived group over
$\overline{\Q}_\ell$ since type $C_2$ has no diagram symmetry.
The connected centre acts by scalars on each, with the same square
by the multiplier, hence the same character by connectedness.
Thus the modules become isomorphic over a finite extension of $k$
after killing components. The local test implies equality of their
sets of contacts outside the places above $5\ell$.

Let $X=\PP^1\times\PP^1$ and let $D$ denote the sum of the pullbacks
of $D_0$. It has simple normal crossings, with
$K_X+D$ of bidegree $(4,4)$. Write $H=h(t)+h(u)$ for the sum of
absolute logarithmic heights. Use the rational-point case of
\cite[Theorem~A]{Vojta} over $k$, with the line bundle of bidegree
$(1,1)$, $\epsilon=1/2$ and the places over $5\ell$ and infinity
omitted. If necessary extend the constant field to split $\mu_5$.
The points under consideration remain rational over that field
and contacts remain equal outside the excluded places. Off a
proper closed subset the inequality is
\[
                4H\le N^{(1)}(D,(t,u))+\tfrac12H+O(1).
\]
The counting function counts a place of the union only once.
For $t=[a:b]$ the boundary equation is $b(a^5-b^5)$. Its local
order after primitive scaling is
\[
    v_{\mathfrak p}(b(a^5-b^5))
                  -6\min(v_{\mathfrak p}(a),v_{\mathfrak p}(b)).
\]
Summing with weights $\log N\mathfrak p/[k:\Q]$ and applying the
product formula bounds the full finite count by $6h(t)+\log 2$,
since at infinity $|b(a^5-b^5)|\le2\max(|a|,|b|)^6$.
The same estimate applies over any chosen splitting field with
its own normalized weights. Equality of contact sets gives
\[
       N^{(1)}(D,(t,u))\le6\min(h(t),h(u))+\log2\le3H+\log2.
\]
Thus $H$ is bounded away from the closed subset, leaving finitely
many such pairs by Northcott's theorem.

The remaining locus consists of finitely many curves and points.
Pass to a finite extension defining their geometric components.
Delete the forbidden equal-fifth-power locus, the boundary and
the finitely many singular points on each remaining curve, and
apply the first step to its normalization, including the case of
one constant projection. A constant outside $U(k)$ contributes
no such $k$-points, and a retained constant has full arithmetic
group even after finite extension. This leaves only finitely many
bad pairs. Adjoin both coordinates of these pairs to the discarded
single parameters and take the union over $\ell\in\Lambda$.
All pair projections now have full derived product, which gives
the full derived product for every finite list by the subdirect
argument of Theorem~\ref{hd:all}. The common multiplier proves
part \textup{(ii)}.

\paragraph{Period and cycle consequences.}
At algebraic parameters the de Rham Euler frame and its filtration
are defined over $\overline{\Q}$. For $\ell=2$ the group calculation
above gives $\mathsf A_2$. Assume $\mathsf P$ for the mirror sum
with its Tate line. In the proof of Theorem~\ref{main:field} the
coefficients of the rational functions in the matrix entries now
lie in $\overline{\Q}$, since all $z_i$ are algebraic. This is allowed
by the orbit implication. The same reasoning applies to
Theorem~\ref{main:logs} under the additionally specified
$\mathsf P_{\log}$, with exactly the finite set of surfaces selected
by a putative relation. The period tests of
Section~\ref{hd:comparison} then give full Hodge group. Alternatively,
a rational Hodge tensor of weight zero on a tensor construction
lies in $F^0$, a condition given by algebraic equations in the
comparison matrix after clearing determinants. Its entire real
symplectic orbit therefore lies in $F^0$. Each of these real
vectors also lies in $\overline{F^0}$, so is Hodge. The span of
that orbit is a symplectic submodule fixed by the Hodge circle.
Its kernel contains the normal closure of that circle, which
projects noncentrally to every simple factor and hence is the
whole product. Thus the tensors are exactly the symplectic
invariants. The integral mirror calculation \ref{in:int} and
the rational decomposition \ref{in:geom} with \ref{in:aux}
give the cycle assertions, since the abelian sources have no
common simple quotient with a full mirror factor, as proved in
Section~\ref{sec:inputs}.
\label{idx:en109}\end{proof}

\begin{cor}[The arithmetic input for rational lists]\label{period:lists}
Assume the simultaneous monodromy assertion
\cite[Theorem~A]{Pineda}. For every nonempty finite
$S\subset\Q\setminus\{0,1\}$, every prime $\ell$ and every number
field $k\subset\overline\Q$, the Zariski closure on
$\bigoplus_{t\in S}V_{t,\ell}\oplus\Q_\ell(-1)$ is the connected
group
\[
 \left\{((g_t)_t,m)\in
      \prod_{t\in S}\operatorname{GSp}(V_{t,\ell})\times\mathbf G_m
                  \ \middle|\ \nu(g_t)=m^3\ \text{for every }t\right\},
\]
where $\nu$ is the symplectic multiplier. On omitting the Tate line
one obtains $\mathsf A_\ell$.

Assuming $\mathsf P$ for the augmented system at $\ell=2$
for every finite $S$, the family
\[
 \left(F(t^{-5}),\ (\theta^jY)(t^{-5})\ \big|\ 0\le j\le4\right)
                    _{t\in\Q\setminus\{0,1\}}
\]
is algebraically independent over $\overline{\Q(\tau)}$, with
one fixed continuation path for each label.
\end{cor}
\begin{proof}\label{proof:loc34}\phantomsection\label{idx:st19}
Fix any prime $\ell$. The cited theorem gives the full derived
group at this $\ell$ over every number field. Only the last,
transcendence assertion singles out $\ell=2$. We spell out the multiplier to check
that adding the Tate period is legitimate. On third cohomology it
is $\chi_\ell^{-3}$, with Zariski dense image in the multiplicative
group since the cyclotomic image has finite index in $\Z_\ell^\times$.
The kernel of the common multiplier in the ambient fibre product is
exactly the product of the symplectic groups. A closed subgroup
containing this kernel and surjecting onto the multiplier is therefore
the ambient group, by lifting a multiplier and taking the quotient
of two lifts. Surjectivity here follows from closedness of the image
of an algebraic group homomorphism. The same argument with the Tate
line uses its character $\chi_\ell^{-1}$ as coordinate, with multiplier
its cube. More explicitly the two exact sequences of algebraic
groups for a nonempty list are
\[
 \begin{split}
 1\longrightarrow D_{S,\Q_\ell}
 &\longrightarrow
 \{(g_i)_i\mid g_i\in\operatorname{GSp}(V_{i,\ell}),
                    \ \nu(g_i)=\nu(g_1)\}
 \xrightarrow{\ \nu(g_1)\ }\mathbf G_m\longrightarrow1,\\
 1\longrightarrow D_{S,\Q_\ell}
 &\longrightarrow
 \{((g_i)_i,m)\mid \nu(g_i)=m^3\ \text{for all }i\}
 \xrightarrow{\ m\ }\mathbf G_m\longrightarrow1 .
 \end{split}
\]
Here $\nu$ is the multiplier. In symplectic bases the two last maps
admit sections given in each block by
$\operatorname{diag}(I_2,m I_2)$ and
$\operatorname{diag}(I_2,m^3I_2)$, respectively. Thus the ambient
groups are connected. The derived group of the connected
arithmetic group on the augmented sum projects onto the product
of symplectic groups and acts trivially on the Tate line.
Consequently it contains the kernel in the second sequence. The
Tate character has dense image in $\mathbf G_m$. Since the algebraic
image is closed, it is all of $\mathbf G_m$, even on the identity
component. Given a geometric point of the displayed group, choose
an element of this component with the same last coordinate. The
quotient belongs to the kernel and therefore to the component.
This proves equality with the asserted group over an algebraic
closure and hence over $\Q_\ell$.
Finite extension preserves the connected arithmetic group by
finite-index argument of Proposition~\ref{prop:vg}. This proves
$\mathsf A_\ell$. A polynomial relation involving any collection
of entries uses only finitely many labels, so the last statement
follows from the finite-list case. The group calculation itself
does not establish $\mathsf P$.
\label{idx:en19}\end{proof}

\subsection{Transport of integral pairings to repeated originals}
\label{sec:transport}

We now combine two kinds of information. The specialization arguments
give a dimension over a field of characteristic zero. To control the
integral index we use the graph calculations in \cite{Series03} on
reference fibres. Only the graph tensors themselves and specified
divisions in cohomology will be transported. This step works for
complex parameters and does not assume a period-orbit theorem.

Use the split mirror with the consecutive-sum subdivision throughout
this subsection. Put $U=\mathbb A^1\setminus(\{0\}\cup\mu_5)$.
For a finite list $t_i\in U(\C)$ with distinct fifth powers set
\[
 X=\prod_i(D_{t_i}^{e_i}\times W_{t_i}^{m_i}),\qquad
 J=\{i:e_i>0\},\qquad
 I_*=\{i:e_i=3,\ m_i>0\}.
\]
Say the surfaces are separated on $J$ if the $A_{v,t_i}$ for
$v=3,4$ and $i\in J$ are simple, pairwise nonisogenous and have
endomorphism algebra $\Q(\sqrt5)$ over $\C$.
Write $\xi_{B,i}$ for the quotient of the three-term graph sum
after Corollary~\ref{hd:intorig} by five at $t_i$.
It lives on $D_{t_i}^3\times W_{t_i}$.

\begin{thm}[Transport of the graph lattice]\label{thm:graphtransport}
Assume separation on $J$. Use either of the following hypotheses,
independently of the other.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For Hodge classes, assume
$\operatorname{Hg}(\bigoplus_i V_{t_i})=\prod_i\Sp(V_{t_i})$.
\item For potential Tate classes, take algebraic labels over
a common number field and assume $\mathsf A_\ell$ on the list
at the prime in question.
\end{enumerate}
In case \textup{(i)} let $B^a$ denote the entire integral Hodge
cokernel in codimension $a$. In case \textup{(ii)} take
$B^a=T_\ell/A_\ell$ in the notation of Corollary~\ref{hd:intorig}.
For arbitrary $e_i,m_i\ge0$ these groups are finite, with only
the prime five possible. In particular in \textup{(ii)} they vanish
if $\ell\ne5$. If $e_i\le3$ for all $i$, the classes $\xi_{B,i}$
for $i\in I_*$ are integral and
\[
                  5^{|I_*|} B^a=0 \qquad(0\le a\le\dim X).
\]
In case \textup{(i)} and in case \textup{(ii)} at five, still for
$e_i\le3$, we have
\[
 \bigl(B^a=0\ \text{for every }a\bigr)
 \quad\Longleftrightarrow\quad
 \xi_{B,i}\in\operatorname{cl}\bigl(\CH^6
       (D_{t_i,\C}^3\times W_{t_i,\C})\bigr)
 \quad\text{for every }i\in I_* .
\]
Here $\operatorname{cl}$ on the right takes integral coefficients.
The same equivalence holds with the single test $B^6=0$ on the
left when $I_*\ne\varnothing$.
\end{thm}

\begin{proof}\label{proof:graphtransport}
\emph{Step 1. The columns to be transported.}
By \ref{in:int} and integral K\"unneth we may select degree three
or one even basis class in each slot. The associated projectors are
algebraic and integral, using the dual even cycles and subtracting
their projectors from the diagonal. Multiplication by an even basis
cycle and integration against its dual give inverse maps on its
summand, also on cycle images. For the arithmetic assertion the
finitely many even classes needed here have representatives over a
finite extension by the spreading argument of
Proposition~\ref{hd:absolute}. Thus it suffices to work with the
middle positions. If there are $d$ of them, then $d$ is even and
the twist on their tensor product is $3d/2$.

At a single label let $p$ original and $q$ mirror middle positions
be specified. In their integral Betti tensor product use the following
middle components, allowing both orientations of each pair.
\[
 \begin{array}{c|l}
  \text{pair}&\text{classes}\\ \hline
  D,D & \text{graphs of }h\sigma,\quad h\in H,\ \sigma\in\mathfrak S_5\\
  D,W & \text{quotient graph }Q\\
  W,W & \text{mirror diagonal}
 \end{array}
\]
Here $H$ is the diagonal group of order $125$. Take all products
matching the slots, with the signs from permuting odd degrees.
The empty product is $1$. In the range $p\le3$ enlarge this list
when $p=3$ and $q$ is odd by placing $\xi_{B,i}$ on the three
originals and any one mirror and matching the other mirrors.
Call these the divided columns. At this stage they are defined over
$\Q$ in cohomology. They have Hodge type zero after twisting, and
at algebraic parameters they are potential Tate, since their
numerators are algebraic over finite extensions. The undivided
columns are classes of integral cycles.

\emph{Step 2. Saturation on a reference fibre.}
Fix a prime $\ell$. For calculations in case \textup{(i)} we
will run the argument separately at each prime. Apply
\cite[Corollary~8.1(i)--(ii)]{Series03} to the single affine
function $x$ and the set of primes $\{5,\ell\}$. Choose a rational
parameter $t_*$ outside its exceptional set. Such a choice exists
by the integer count in that corollary. Both surfaces are separated
there and the mirror has full derived group at the primes used.
The even bases are those of the specified resolution. We invoke
the following parts of the proofs in \cite{Series03} before their
fixed-field descent.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item Away from five, the proof of \cite[Theorem~6.8]{Series03}
generates the potential lattice in arbitrary $p,q$ after extension
to $\Z_\ell[\zeta_5]$. Its columns are in the span of the
undivided list. Indeed each character projector is a sum of group
graphs with denominator $125$, a unit. Acting by a projector and
a permutation at either end of a diagonal gives a linear combination
of graphs of $h\sigma$, since permutations normalize $H$.
The invariant original pair of \cite[Theorem~5.2]{Series03}
is itself a subgroup sum. The other two pair types are precisely
$Q$ and the middle mirror diagonal. Thus the list spans over
$\Z_\ell$ by faithful flatness. This argument includes two and
three and uses no division by a permutation group order.
\item At five, the graph minor in \cite[Theorem~6.11]{Series03}
gives the saturated original square of rank $2601$. For $p\le2$,
the mixed matching calculation in \cite[Theorems~5.2 and~6.12]{Series03}
uses this square tensored with mirror matchings and the matchings
with mixed edges. All belong to the displayed list. If $p=3$
and $q$ is even, the odd total gives no invariants by the independent
central signs. For $p=3$ and $q$ odd, the integral basis change in
\cite[Theorem~7.3 and proof of Corollary~7.4]{Series03} adds
precisely columns of the indicated divided form to the pair span.
In particular the numerator for $p=3,q=1$ is divisible by five
in the ambient $\Z_5$ lattice.
\end{enumerate}
Integrality of this last division holds already over $\Z$.
Indeed for a free Betti lattice $M$ the map
$M/5M\to(M\otimes\Z_5)/5(M\otimes\Z_5)$ is an isomorphism.
At each prime and in the indicated range, the list thus spans a
saturated submodule of the reference tensor product over $\Z_\ell$.
This uses that the potential lattice on the reference fibre is the
intersection with its rational invariant space. Equivalently,
if a nonzero scalar multiple is fixed by an open subgroup, so is
the original vector by torsion freeness.

\emph{Step 3. Comparing the ranks.}
Over an algebraically closed coefficient field of characteristic
zero write $V$ for the standard symplectic space of dimension four,
and $U_1,\ldots,U_4$ for standard planes of four independent
$\mathrm{SL}_2$ factors. For the dimension computation one label
has the following representations, suppressing Tate twists:
\[
 W:\ V,\qquad
 D:\ V\oplus U_1^{\oplus20}\oplus U_2^{\oplus20}
       \oplus U_3^{\oplus30}\oplus U_4^{\oplus30}.
\]
Indeed the decomposition in Section~\ref{sec:inputs}\,\ref{in:geom}
doubles the curve multiplicities $10,15$
on passage to the surfaces. Separation and the proof of
input~\ref{in:aux} give two independent planes for each real multiplication
surface. The mirror and surface groups act independently since
$\mathfrak{sp}_4$ and $\mathfrak{sl}_2$ are nonisomorphic simple
Lie algebras. More explicitly the joint derived Lie algebra projects
onto both products. A simple ideal contributing to both would
project isomorphically onto a simple factor of each, which is
impossible. This applies to the target in \textup{(i)} and
to the derived group in \textup{(ii)} by the abelian comparison
in input~\ref{in:aux}. It also applies to the reference by
\cite[\S6, character calculation preceding Theorem~6.8]{Series03}.

Consequently the dimension of the fixed space for the displayed
product of simple groups on any given $p,q$ tensor is the same
at the reference and the target. At the reference it equals the
potential Tate rank. Indeed the derived invariants are spanned by
products of pairings, by the symplectic invariant theorem on the
four-space and on each plane. Each pairing has the weight of
$\Q_\ell(-3)$, since the planes are from abelian first cohomology
twisted by $-1$ and the mirror has weight three. The pairings on
the planes are induced by the polarization on the corresponding
real multiplication eigenspaces, transported between isomorphic
copies over a finite extension. The twist cancels these characters.
Hence the entire connected group fixes the twisted products.
At the target the same dimension is in particular an upper bound
for the classes in either assertion. Odd $p+q$ gives zero by the
product of the five central signs. Across labels the dimension
bound is the product of the individual ones by the two joint
independence assumptions.

\emph{Step 4. Transport of the integral calculation.}
Use the smooth families over the connected complex curve $U$,
with the same fan at every fibre. A path from $t_*$ to $t_i$
induces integral isomorphisms on the middle Betti lattices by
smooth proper local triviality. Use the same path in every position
of that label. The automorphisms $h\sigma$ are relative after
fixing the complex fifth roots, and the diagonal and the quotient
graph commute with transport by the graph argument following
\ref{in:int}. Taking a middle component commutes with transport
by functoriality of the degree decomposition and the torsion-free
K\"unneth formula. In particular we do not need transport of
chosen algebraic representatives for the even bases. The prescribed
three-term numerator also commutes with transport, so its integral
division by five does as well by uniqueness. These statements are
unchanged on pulling back the families, as the local systems and
the graph actions pull back together.

Tensoring this integral isomorphism with $\Z_\ell$ takes the
reference list to the target list. It preserves both the rank
and the direct summand property. At algebraic endpoints integral
Betti--\'etale comparison identifies the lattices and all these
columns, with the indicated twist. No identification of the two
Galois actions is asserted. Each target column belongs to the
required space by Step~1. Tensor products of the direct summands
are direct summands by expansion after choosing complements.
The rank bound of Step~3 therefore forces equality with the
desired integral space. In the Hodge case we use that the integral
preimage of the Hodge subspace is saturated, and hence its extension
to $\Z_\ell$ is saturated as well. In the arithmetic case use the
intersection description of Step~2. Only the particular graph
classes have been moved. A cycle realizing a divided class on one
fibre need not move with it.

\emph{Step 5. The cycle images.}
Away from five all the generators found here are integral cycles
with the permitted coefficients. In case \textup{(i)} the integral
Hodge cokernel is finitely generated and its tensor product with
$\Z_\ell$ vanishes for every $\ell\ne5$. It is therefore finite
of five-power order. In case \textup{(ii)} at five and with no
bound on the multiplicities, rational potential surjectivity follows
from the same independent-group calculation and \ref{in:aux}, as
in the cycle argument of Theorem~\ref{blocks:thm}. Thus the cokernel
is a finitely generated torsion $\Z_5$-module, hence finite.

Now assume $e_i\le3$. Each product column at five uses at most
one division per label in $I_*$. Multiplication by $5^{|I_*|}$
therefore gives a cycle. If every indicated $\xi_{B,i}$ is realized
over $\C$, no multiplication is needed. In \textup{(ii)} these
representatives give potential cycles by the spreading argument
in Proposition~\ref{hd:absolute}. In \textup{(i)} the conclusions
over $\Z_5$ apply to the finite five-primary group itself.
Conversely, pull back an individual $\xi_{B,i}$ to $X$ and use
vanishing in codimension six. Restrict along a section through
points in all the remaining factors. The two operations preserve
cycle classes and compose to the identity. In \textup{(ii)}
one may take the points over a finite extension. The resulting
$\Z_5$-realization gives the integral Betti realization by
Corollary~\ref{hd:intorig}, since the residue of $\xi_{B,i}$
modulo cycles is killed by five. This proves the equivalences.
\end{proof}

The argument uses the single-label lattices in \cite[\S\S5--7]{Series03}
and the existence of reference fibres from \cite[Corollary~8.1]{Series03}.
It is independent of the passage to complex torsion following
\cite[Proposition~7.22]{Series03}, which uses
Corollary~\ref{hd:intorig} here. For the bound in
Theorem~\ref{thm:graphtransport} one can count just the labels
in $I_*$ where $\xi_{B,i}$ is not realized. Indeed at every
other label each divided column already has a representative.
The codimension refinements in \cite[Corollaries~7.23--7.24]{Series03}
apply for the same reason. In a column each remaining division
occupies four distinct middle slots of total codimension six and
complementary codimension six. A nonzero obstruction at one label
survives multiplication by an even basis class in each other slot,
since integration against the dual classes recovers the obstruction.
All codimensions from zero through three occur among even basis
classes of either threefold.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=47mm,y=19mm,every node/.style={font=\footnotesize}]
\node[outside] (a) at (0,0) {Graph lattices\\\cite[\S\S5--7]{Series03}};
\node[outside] (b) at (1,0) {Reference fibre\\\cite[Cor.~8.1]{Series03}};
\node[assume] (c) at (2,0) {Separation and full\\group in one realization};
\node[inside] (g) at (0,-1.2) {Flat graphs\\Section~\ref{sec:inputs}};
\node[inside] (t) at (1,-1.2) {Transport\\Theorem~\ref{thm:graphtransport}};
\node[inside] (h) at (2,-1.2) {Full translates\\Theorem~\ref{hd:gap}};
\node[inside] (f) at (0,-2.4) {Linear forms\\Theorem~\ref{blocks:thm}};
\node[result] (d) at (1,-2.4) {Repeated originals\\Corollary~\ref{intro:transport}};
\node[inside] (s) at (2,-2.4) {Auxiliary surfaces\\Corollary~\ref{linear:curve}};
\draw[arr] (a)--(t);\draw[arr] (b)--(t);\draw[arr] (c)--(t);
\draw[arr] (g)--(t);\draw[arr] (t)--(d);\draw[arr] (h)--(d);
\draw[arr] (f)--(d);\draw[arr] (s)--(d);
\end{tikzpicture}
\caption{The reference fibre provides an integral index. The group
at the target bounds the rational dimension. The two specialization
arguments in the lower rows provide separate applications. For torsion, Corollary~\ref{transport:oneprime} uses only the rank and saturation steps of Theorem~\ref{thm:graphtransport}.}
\figlegend
\end{figure}

\begin{cor}[Specialization with repeated originals]\label{cor:transportapp}
Corollary~\ref{intro:transport} holds. In its two settings, allow
$e_i\le3$ with arbitrary mirror multiplicities, retaining the
exceptional-index restriction in \textup{(i)} and the nonreciprocity
condition in \textup{(ii)}. The integral Hodge assertion is then
equivalent to the tests on $\xi_{B,i}$ of
Theorem~\ref{thm:graphtransport}. The same applies to the potential
Tate assertion in \textup{(ii)} when $5\in\Lambda$.
For bounded-degree points of the curve in Corollary~\ref{linear:tate}
the same potential Tate conclusions hold outside a finite set,
with the originals supported on its set $J$.
\end{cor}
\begin{proof}\label{proof:transportapp}
For linear forms take the density-one set in
Theorem~\ref{blocks:thm}. Its group and separation assertions
precede the restriction on multiplicities in its cycle argument.
Only finitely many sets $J$ occur. Theorem~\ref{thm:graphtransport}
therefore applies to all allowed products simultaneously. For the
arithmetic assertion alone use only the arithmetic and auxiliary
parts of the count, with the finitely many primes fixed first.
On a curve the same two inputs are supplied by
Theorem~\ref{main:nf}\textup{(i)} and Corollary~\ref{linear:curve}.
No simultaneous assertion over an infinite union of exceptional
sets is needed.

For translates apply Corollary~\ref{linear:curve} to $t_i=x+c_i$
on the rational line with degree bound one and all positions
selected. Their fifth powers are distinct and no two are reciprocal.
The other forbidden identity is excluded by that corollary.
Thus the surfaces of both types are separated, also within each
label, for every sufficiently large integer $n$.
Theorem~\ref{hd:gap} supplies the full joint Hodge group on $I_n$.
If an exceptional position occurs, its total multiplicity is at
most one. Its mirror component in degree three cannot contribute
by the single exceptional slot argument of
Corollary~\ref{hd:original}, which allows arbitrarily many
auxiliary positions with endomorphism algebra $E$. Its auxiliary
component, if present, cannot contribute either. After excluding
the exceptional mirror component, the corresponding surface has
no other slot in its isogeny class, so its central sign acts
by $-1$. Consequently every Hodge class has even degree on that
position. This is a statement about the whole middle slot over
$\Q$. Torsion freeness gives the same vanishing over $\Z$, without
an integral splitting of that slot. Use the even bases there and
apply Theorem~\ref{thm:graphtransport} on $I_n$. When $I_n$ is
empty only even classes remain. This proves
Corollary~\ref{intro:transport} and its stated extensions.
\end{proof}

For example, on the density-one set for the three functions
$n_1^2+1$, $n_2+1/n_2$ and $1/(n_1+n_2)$, the pairs of exponents
$(2,m)$, $(3,0)$ and $(2,m')$ are allowed for all $m,m'\ge0$.
No two of the functions have reciprocal fifth powers, since each
product is nonconstant. Changing the second pair to $(3,1)$
leaves just one test on a fourfold product of threefolds.
The calculation does not decide that test.

\subsection{One coefficient prime suffices for geometric torsion}
The geometric torsion calculation needs less information than
integral Tate surjectivity at every prime. In particular the prime
used for a dimension bound need not be five.

\begin{cor}[A single rank test at the target]\label{transport:oneprime}
Keep the split family and list in Section~\ref{sec:transport}.
Suppose the surfaces are separated on $J$ and the parameters
are algebraic. Assume $\mathsf A_{\ell_0}$ on this list at
\emph{one} coefficient prime $\ell_0$. In this corollary put
\[
 D^a(X)=
 \left(\operatorname{Hdg}^a(X_\C,\Z)/
          \operatorname{cl}(\CH^a(X_\C))\right)_{\rm tors}.
\]
These groups are five-primary for arbitrary multiplicities. If
$e_i\le3$, let $U_*$ consist of the indices $i\in I_*$ for which
$\xi_{B,i}$ is not integrally algebraic over $\C$. Put $d=\dim X$.
For $0\le a\le d$ one has
\[
 \begin{aligned}
 5^{\min(|U_*|,\lfloor a/6\rfloor,\lfloor(d-a)/6\rfloor)}D^a(X)&=0,\\
 D^a(X)\ne0&\iff U_*\ne\varnothing\ \text{ and }\ 6\le a\le d-6 .
 \end{aligned}
\]
The end-degree multiplicities of \cite[Corollary~7.24]{Series03}
apply with $M=\sum_i e_i$, $N=\sum_i m_i$. All these conclusions
also hold for complex labels, even without a group hypothesis, if
the undivided columns of Step~1 of Theorem~\ref{thm:graphtransport},
including the even bases, span the rational space of algebraic
classes in each degree on $X$.
\end{cor}

\begin{proof}\label{proof:oneprime}
Let $H$ be the free integral Betti cohomology in degree $2a$
with twist $a$, let $A$ be its cycle image and let $P\subset A$
be the span of the undivided columns with even classes. We first
prove $P_\Q=A_\Q$ in the arithmetic setting. The comparison at
$\ell_0$ places $A\otimes\Q_{\ell_0}$ inside the rational
potential Tate space by spreading as in Corollary~\ref{hd:intorig}.
That space is spanned by $P$ rationally. For $\ell_0\ne5$ this
follows from Steps~2--4 of Theorem~\ref{thm:graphtransport}.
For $\ell_0=5$ in arbitrary multiplicity, use the same reference
rank calculation with a reference fibre chosen for $\{5,7\}$.
The undivided list reaches the full rational invariant dimension
there at seven, so its integral Betti matrix has this rank over
every characteristic-zero field. Rank is unchanged by transport.
Step~3 bounds the target dimension by that same number. Thus the
two inclusions are equalities and faithful scalar extension
gives $P_\Q=A_\Q$.

In both settings the torsion group is now
\[
               D^a(X)=(H\cap P_\Q)/A .
\]
For each prime $p$ the extension of $H\cap P_\Q$ to $\Z_p$
is the saturation of $P\otimes\Z_p$ in $H\otimes\Z_p$.
Indeed diagonalize the integral inclusion by Smith form and
retain the coordinates with nonzero diagonal. At $p\ne5$,
Steps~2 and~4, performed at a reference fibre for $\{5,p\}$,
show the undivided span is saturated. At five for $e_i\le3$
the enlarged span with the divided columns is saturated and
has the same rational span. These assertions concern the matrices
of specified columns and use no group comparison at $p$ on the
target. For several labels the tensor products of these summands
are saturated by choosing module complements and expanding, and
the even projectors split all remaining positions.

Each column requires a factor of five only for a divided generator
at an index in $U_*$. The four middle slots used at such an index
contribute six to both codimensions, giving the stated exponent.
For the converse a nonzero divided class modulo cycles has order
exactly five. Multiplying by the chosen even elements elsewhere
and integrating against their duals gives a split copy of that
group. Distinct choices of obstructed index, mirror slot and even
basis elements lie in orthogonal projector summands. This is the
count of \cite[Corollary~7.24]{Series03}, with the roles of the
exponent symbols changed. For $\min(a,d-a)\le8$ a further pair
of odd slots would cost three more in each codimension, so these
copies exhaust the quotient. All degrees from zero to three are
available in the remaining even slots. This gives the full interval.
\end{proof}
The single prime controls only the rational algebraic rank on
the target. The conclusion neither supplies a fixed-field cycle
at another prime nor rules out a free integral Hodge cokernel.

\subsection{Examples and limits}

For the offsets $0,1$, take $E=\Q$ and $d=1$ in
Theorem~\ref{main:deg}. Since $bH(n)^{1/12}\to\infty$, the twelve
entries and $1$ are linearly independent over $\Q$ for every
sufficiently large $n$.
At least one of $W_n,W_{n+1}$ then has full Hodge group.
Their product satisfies integral Hodge surjectivity
irrespective of which index is exceptional. These statements provide
no explicit numerical threshold. For prescribed $t=2,3$, the field
in Theorem~\ref{main:field} has transcendence degree twelve under
the two stated inputs. For these two labels the ten coupling
values through order four are then independent, adjoining the two
fifth derivatives gives degree nine, and adjoining both fundamental
periods adds two independent transcendental generators. A calculation
with a finite power series cannot certify those hypotheses.

At the limiting point $z=0$ one has $F(0)=1$ and $Y(0)=5$.
The fibre $t=0$ is a different point and is excluded from the
rank-four group tests. The fifth roots of unity give singular fibres.
These results give no independence of the rational coefficients
of the Taylor series. For the exponentiated mirror coordinate,
Theorem~\ref{main:logs} concerns multiplicative relations modulo
algebraic numbers. Theorem~\ref{main:exp} goes further by using the
relative period bound. Obtaining that stronger assertion by the
height argument alone remains open here. So do effective thresholds
in that argument and exclusion of every exceptional positive integer
without the comparison preprints.

\section{The original fibres and the cylinder of lines}\label{sec:incidence}

We finish the proof of \ref{in:geom}. The generic dimension of the
middle cohomology left over from the mirror is two hundred. Point
counts suggest a sum of cohomologies of curves, but they determine
only a semisimplification. To make the passage to algebraic
correspondences we first construct a retraction to a curve without
identifying its Jacobian. Only then can a trace comparison be used
to produce an isogeny.

Let $H$ be the diagonal quotient group of order $125$,
$e_0=125^{-1}\sum_{h\in H}h^*$ and
$M_t=(1-e_0)H^3(D_t)$. The preceding graph calculation proves
$e_0H^3(D_t)\simeq V_t$. We use rational coefficients throughout
this section. Candelas, de la Ossa, van Geemen and van Straten
\cite[\S1.5]{CdOGS} predicted a kernel of dimension four for a
moving line correspondence. For the present application it suffices
to take the full orbit of a generic family and project to $M_t$.
The argument concerns the rational orbit sum. The integral
index and the kernel on a single component are separate questions.

The graph calculation in Section~\ref{sec:inputs} and the orbit
calculation below are shared with \cite[Lemma~3.1 and \S3,
including Theorem~3.3]{Series03}. The same incidence appears
in \cite[Appendix~A]{Series08}. We retain the proof of the
rational retraction needed here. For Betti cohomology we work
over $\C$, and for potential Tate classes at algebraic labels a
finite extension of $\Q(t)$ suffices. The finer descent to the
parameter field for the two unsplit curve terms in
\cite[Theorem~3.3]{Series03} is unnecessary for our applications.

\begin{prop}[The two curve factors]\label{prop:curves}
Let $t\in\C$ with $t(t^5-1)\ne0$ and let $C_{v,t}$ be the
smooth projective model of
\[
 y^5=x^2(1-x)^v(1-x/t^5)^{5-v}\qquad(v=3,4).
\]
Put $B_t=H^1(C_{3,t},\Q)^{\oplus10}\oplus
H^1(C_{4,t},\Q)^{\oplus15}$. There are rational algebraic
correspondences inducing maps
\[
 \begin{gathered}
 j_t:H^3(D_t,\Q)(1)\longrightarrow B_t,\qquad
 r_t:B_t\longrightarrow H^3(D_t,\Q)(1),\\
 r_tj_t=1-e_0,\qquad j_tr_t=\mathrm{id}_{B_t}.
 \end{gathered}
\]
Thus $M_t(1)\simeq B_t$ has rank $200$. For each $v$ there is
an abelian surface $A_{v,t}$ with
\[
 \operatorname{Jac}(C_{v,t})\sim A_{v,t}^2,\qquad
 \Q(\sqrt5)\hookrightarrow\operatorname{End}^0(A_{v,t}).
\]
If $t$ is algebraic, the correspondences and isogenies can be
defined over a finite extension of $\Q(t)$ and induce the stated
cohomological identities in every $\ell$-adic realization.
\end{prop}
\begin{proof}\label{proof:loc35}\phantomsection\label{idx:st21}
\emph{The generic retraction.}
Let $\eta$ be a geometric generic point of the pencil. By the
description of the Hilbert scheme of lines in
\cite[Theorem~5.1]{Mustata}, the generic fibre has a projective
one-dimensional component. Existence over $\overline{\Q(t)}$ follows
also from the complex description since geometric dimension is
unchanged by extension of algebraically closed fields. Choose such a
reduced curve and take the sum of all its translates by
$H\rtimes\mathfrak S_5$, counting repetitions. The curves and their
normalizations descend to a finite extension of $\Q(t)$ containing
$\mu_5$. Denote by $B$ the disjoint union of the normalizations.
For the incidence $p:U\to B$, $q_U:U\to D_\eta$, put
\[
 \alpha=p_*q_U^*: H^3(D_\eta)(1)\longrightarrow H^1(B),\qquad
 \beta=(q_U)_*p^*: H^1(B)\longrightarrow H^3(D_\eta)(1).
\]
Here $p$ is the projectivization of the tautological rank-two bundle.
The cycle inducing $\beta\alpha$ is the proper image, with cycle
multiplicities, of $U\times_B U$ under the two evaluations. Indeed
flat base change for $p$ computes $p^*p_*$ by this fibre product.
The same cycle is obtained by starting with the curve cycle in the
Grassmannian and pulling it back along the twofold relative product
of the universal line. This follows from the projection formula
for the finite normalization maps.

\smallskip
\noindent\emph{The limit of the orbit.}
Use a discrete valuation above $t=0$ in the chosen extension and take
the flat closure of each curve in the Grassmannian. The closure is
flat because the local modules have no torsion over the valuation
ring. Projectivity preserves its positive Pl\"ucker degree. Every
limiting line is on $D_0$ since incidence with the hypersurface is
closed. Its five coordinates are binary linear forms whose fifth
powers sum to zero. The fifth powers of up to five distinct
projective forms are independent by the Vandermonde determinant,
after moving the point at infinity away from them. Each nonzero
proportionality class of coordinates therefore has at least two
members. The line has rank two, so there are two such classes and
one consists of a pair. Hence it joins a vertex $x_i=r x_j$ on the
$ij$ coordinate line, $r^5=-1$, to a point of
\[
 F_{ij}=\{x_i=x_j=0,\ \sum_{k\ne i,j}x_k^5=0\}.
\]
Conversely all these joins are lines on $D_0$. Each family embeds as a
plane quintic in Pl\"ucker coordinates by wedging with the vertex.
The group of translates acts transitively on the fifty curves, since
a change of the ratio $r$ can be compensated in any third coordinate.
The special one-cycle is therefore $d\sum_{i<j,r}[F_{ij,r}]$ with
$d>0$ integral. Embedded points have no effect on this equality.

Specialization commutes with the smooth pullback from the
Grassmannian and the proper pushforward by the evaluation maps
\cite[\S20.3]{Ful}. Equivalently, form the twofold incidence bundle
over the flat closures and restrict its fundamental cycle to the
special fibre. The resulting correspondence on the relative square
acts on the smooth proper local system. Its specialization computes
the action on a nearby fibre by transport, since restriction of the
cycle class commutes with the Gysin map for the fibre
\cite[Chapters~6 and~19]{Ful}. One can work on the smooth base curve
over $\C$ near the chosen place and then use comparison. Only the
threefold family needs smooth proper base change here.

\smallskip
\noindent\emph{Crossings and self-intersections.}
Fix $i,j$ and let $\alpha_r,\beta_r$ be the two maps for the family
of cones just described, identified over the same curve $F_{ij}$.
The cones have equations $x_i=r x_j$ on $D_0$. Distinct cones meet
transversely in their common base away from the vertices, since the
differential of the Fermat equation there involves only the other
coordinates. Each incidence is an isomorphism off the vertex.
Thus the fibre product is the common section mapping identically
to each base and
\[
                      \alpha_r\beta_s=1\qquad(r\ne s).
\]
For the self-pairing blow up the vertex, writing $\rho$ for the
blow-up and $E'$ for its exceptional divisor. In the chart $x_j=1$
the factor $(x_i^5-r^5)/(x_i-r)$ is a unit at the vertex. The
divisor $x_i=r$ thus has multiplicity five in the three remaining
local parameters. In a blow-up chart these parameters become
$z(1,a,b)$ and the strict transform $S$ has equation $1+a^5+b^5=0$.
This identifies it with the incidence resolution, with ruling
$p_r:S\to F_{ij}$ and inclusion $\iota$. Its divisor class is
$\rho^*h-5E'$ for $h$ the hyperplane class. Each ruling meets $E'$
once. Blowing up a point adds no third cohomology by excision and
$H^3(\PP^2)=0$, with the exceptional class surjecting onto
$H^2(\PP^2)$. Consequently $\rho^*\rho_*=1$ in degree three and
self-intersection \cite[\S6.2]{Ful} gives
\[
 \alpha_r\beta_r(z)=(p_r)_*\iota^*\rho^*\rho_*\iota_*p_r^*z
      =(p_r)_*\big(c_1(N_{S/\widehat D_0})p_r^*z\big)=-4z .
\]

\smallskip
\noindent\emph{The resulting projector.}
Write $b=(\beta_r)_r$ as a row and $a=(\alpha_r)_r$ as its transpose.
Then $ab$ is the all-ones matrix minus $5I$ on five copies of
$H^1(F_{ij})(-1)$, of rank $4\cdot12=48$. The image of $b$ is
fixed by simultaneous scaling in positions $i,j$, since scaling
preserves each ruling. To compute the dimension of the fixed space,
let $r_\lambda$ count the diagonal
entries equal to $\lambda\in\mu_5$ for an element $g$ of the full
diagonal group. Its fixed locus is a disjoint union of Fermat
sections in the coordinate eigenspaces. Such a section in $r$
coordinates has Euler characteristic $r+((-4)^r-1)/5$ by expanding
$(1+h)^r/(1+5h)$ and integrating the top term, also giving zero for
$r=0,1$. An equivariant triangulation with barycentric subdivision
identifies the Lefschetz number of $g$ with the fixed-locus Euler
characteristic. The four even classes are fixed, whence
\[
 \operatorname{tr}(g\mid H^3)=
 \frac15\sum_{\lambda\in\mu_5}4^{r_\lambda}(-1)^{5-r_\lambda}
 =\sum_{\substack{a_i\in\{1,2,3,4\}\\ \sum a_i=0\bmod 5}}
          \prod_i g_i^{a_i}.
\]
The last equality follows by averaging
$\prod_i\sum_{a=1}^4(g_i/\lambda)^a$ over $\lambda$.
Thus precisely the displayed tuples occur, once each.
The condition $a_i+a_j=0$ leaves four choices for the
pair and $4\cdot3$ choices for the remaining triple. Indeed the
last residue is determined by the first two of the triple and is
nonzero exactly when those two are not opposite. Hence
\[
 48=\operatorname{rank}(ab)\le\operatorname{rank}(b)
     \le\dim H^3(D_0)^{\mu_5^{(ij)}}=48
\]
for the group $\mu_5^{(ij)}$ scaling positions $i,j$ simultaneously.
Thus $\ker b=\ker(ab)$ is the diagonal, and multiplying the
all-ones matrix by $b$ on the left gives zero. It follows that
$bab=-5b$. The averaging projector $P_{ij}$ is self-adjoint since
inversion permutes the group elements and the cup form is invariant.
Therefore its kernel is the orthogonal complement of $\operatorname{im} b$.
By adjunction $a$ vanishes on that kernel. On $\operatorname{im} b$
the equality $bab=-5b$ gives the action of $ba$, proving
\[
 \sum_r\beta_r\alpha_r=-5P_{ij},
\]
where $P_{ij}$ averages the simultaneous scaling. For a character
tuple $\mathbf a=(a_1,\ldots,a_5)$ let
$k(\mathbf a)=\#\{i<j\mid a_i+a_j=0\bmod 5\}$. The specialized
composition has eigenvalue $-5d\,k(\mathbf a)$. Its multiplicities
can be obtained without a search. The four constant tuples have
$k=0$ and give exactly the $H$-fixed characters, since invariance
under multiplication by $\zeta_5$ in one coordinate and by its
inverse in another forces those two exponents to agree.

Two distinct residues $u,v$ with multiplicities $m,5-m$ would give
the nonzero sum $m(u-v)$ modulo five. Four distinct residues give
a nonzero sum as well, since one occurs twice and the four distinct
residues sum to zero. The remaining tuples use three residues.
If the multiplicities are $(3,1,1)$ and $u$ occurs three times,
the other residues are $-u,-2u$. Indeed the omitted residue must
be $2u$, by summing the four nonzero residues and then adjusting
the multiplicity of $u$. This gives $4\binom53\cdot2=80$ tuples
with $k=3$. For $(2,2,1)$ the two repeated residues cannot be
opposite since the singleton would then be zero. Among three
distinct nonzero residues there is exactly one opposite pair.
It includes the singleton, so $k=2$ on the remaining
$204-4-80=120$ tuples. All these counts are on the Fermat fibre.

Parallel transport preserves the action of the orbit sum and the
projector $e_0$. On $M_\eta(1)$ put
$A_0=(1-e_0)\beta\alpha(1-e_0)$. The preceding character calculation
diagonalizes its specialization, so on the generic fibre one has
\[
 \begin{aligned}
 \det(XI-A_0)&=(X+15d)^{80}(X+10d)^{120},\\
 (A_0+15dI)(A_0+10dI)&=0,\qquad
 A_0^{-1}=-\frac{A_0+25dI}{150d^2}.
 \end{aligned}
\]
In particular
\[
 j=\alpha|_{M_\eta(1)},\qquad
 r=-\frac{A_0+25dI}{150d^2}\,(1-e_0)\beta,\qquad
 rj=\mathrm{id}_{M_\eta(1)} .
\]
The restriction to $M_\eta(1)$ is realized by precomposition with
$1-e_0$. All operations above are rational linear combinations
and compositions of algebraic correspondences. The two eigenspace
dimensions alone do not identify any individual Jacobian factor.

\emph{Passing from the retraction to an abelian variety.}
Take a finite extension $L$ of $k=\Q(\mu_5)(t)$ realizing the
retraction and base points on every component of $B$. The composite
$jr$ acts
idempotently on $H^1(B)$ and has rank $200$. We explain why its
image is the first cohomology of an abelian variety over $L$ up
to rational correspondences. On a product of two curve components
the correspondence $jr$ is a divisor by the codimension formula.
Normalizing its line bundle at the chosen base points removes two
pullbacks, which act trivially on $H^1$. By the universal property
of Jacobians \cite[Corollary~6.3]{MilJ} the normalized divisor
defines a homomorphism between the two Jacobians up to denominators.
We give the inverse on first cohomology explicitly. On a component
$C$ with base point $o$ write $i:C\to J_C$ for $x\mapsto[x-o]$,
and let $\mathcal P$ be the normalized Poincar\'e bundle on
$C\times J_C$, trivial along $\{o\}\times J_C$ and $C\times\{0\}$.
For the two projections $p_1,p_2$ put
\[
 \Psi_C(x)=(p_2)_*\big(p_1^*x\smile c_1(\mathcal P)\big)
                \quad(x\in H^1(C)).
\]
Indeed the restriction of $(1\times i)^*\mathcal P$ to $C\times\{y\}$
represents $[y-o]$. Normalization on the other factor therefore gives
\[
 (1\times i)^*\mathcal P\simeq
 \mathcal O_{C\times C}(\Delta_C-\{o\}\times C-C\times\{o\}).
\]
By base change $i^*\Psi_C$ is the action of this divisor on $H^1(C)$.
Both point terms vanish in degree one and the diagonal acts by the
identity. Since the source and target have dimension $2g(C)$,
$\Psi_C=(i^*)^{-1}$. A normalized divisor between two components
$C,C'$ is obtained by pulling back the same universal bundle along
a pointed map $C'\to J_C$. This map factors through a homomorphism
$J_{C'}\to J_C$ by the universal property. Pullback on $H^1$,
transported using the two displayed inverses, is exactly the
action of the divisor. Clearing denominators extends this argument
to rational divisors.

Homomorphisms of complex abelian varieties are determined by their
actions on the period lattices. Thus the endomorphism obtained on
the product Jacobian is idempotent up to isogeny, even if composition
on cohomology is written in reverse order. Clearing denominators and
taking its image gives an abelian variety $A$ of dimension $100$.
Its sum with the image of the complementary idempotent is isogenous
to the product, since their rational first homologies are complementary.
Using the inverse isogeny up to denominators gives both arrows of
$M_t(1)\simeq H^1(A)$ at the generic point over $L$.

\emph{The two candidate Jacobians.}
Put $s=t^5\notin\{0,1\}$. Recall that $C_{v,t}$ is the smooth projective curve with
function field
\[
 y^5=f_v(x)=x^2(1-x)^v(1-x/s)^{5-v},\qquad v=3,4.
\]
Each cover has four
totally ramified points $0,1,s,\infty$ and genus four. Put
\[
 r_v(x)=-t^{v+2}\frac{(1-x)(1-x/s)}{x},\qquad
 \iota_v(x,y)=(s/x,r_v(x)/y),\qquad
 Z_{v,t}=C_{v,t}/\langle\iota_v\rangle .
\]
Indeed $f_v(x)f_v(s/x)=r_v(x)^5$ and $r_v(s/x)=r_v(x)$.
Over each of the two roots of $x^2=s$ the involution fixes exactly one
point, since it acts on the five sheets by inversion followed by a
translation. There are no other fixed points. Riemann--Hurwitz gives
$g(Z_{v,t})=2$. The deck generator $d:y\mapsto\zeta_5 y$ has no
invariants on $H^1$, since the base is a projective line. The operator
$d^*-(d^{-1})^*$ exchanges the two eigenspaces of $\iota_v^*$ invertibly.
The plus eigenspace is $H^1(Z_{v,t})$ by pullback and half-trace. Hence
over the field containing $\mu_5$ the genus-four Jacobian is isogenous
to the square of the genus-two Jacobian, which carries $E$ via
$d^*+(d^{-1})^*$. Indeed, on any nontrivial deck
character with eigenvalue $\lambda$, the scalar
$\lambda+\lambda^{-1}$ satisfies $X^2+X-1=0$ by the cyclotomic
equation. The polynomial is irreducible over $\Q$, and the sum
operator commutes with the involution. In these formulas the orders at $0,1,s,\infty$ are
$2,v,5-v,-7$, all prime to five, so
$2g(C_{v,t})-2=-10+4\cdot4=6$. The inversion preserves the function
field since
\[
 (1-s/x)^v(1-1/x)^{5-v}
 =-s^v x^{-5}(1-x/s)^v(1-x)^{5-v}.
\]
The plus space has rank four, and the difference operator is an
isomorphism to the minus space because its only possible zero eigenvalue
would belong to $d=1$. Pullback from the quotient and this second
map induce an isogeny since they identify the rational first cohomologies.

\emph{Comparing traces before choosing an isogeny.}
Write $J=\operatorname{Jac}(C_{3,t})^{10}\times
\operatorname{Jac}(C_{4,t})^{15}$. We only need to identify the
entire abelian variety up to isogeny. No identification of separate
fifth-order character spaces is required. First let the parameter be
a point of the smooth punctured line over $\Q(\mu_5)$.
Fix a coefficient prime $\ell$. At good places of this field with
residue cardinality $q$, exclude residue characteristics $5,\ell$
and reductions with $s=0,1$ or a pole. Since $\mu_5$ remains
of order five after reduction, $q\equiv1\pmod5$. By
Goutet \cite[Theorem~4.12 in \S4.4 and Example~6.1]{Gou},
writing $Y_t=D_t/H$ for the singular quotient, one has
\[
 \#D_t(\F_q)-\#Y_t(\F_q)=
 10q\bigl(\#C_{3,t}(\F_q)-q-1\bigr)
 +15q\bigl(\#C_{4,t}(\F_q)-q-1\bigr).
\]

To match conventions in that reference, put $\psi=t$ and
$S(q)=1+q+q^2+q^3$. The three correction terms there are
\[
 N_{\rm mirror}=\#Y_t(\F_q)-S(q),\quad
 N_{A_\psi}=\#C_{3,t}^{\rm aff}(\F_q)-q,\quad
 N_{B_\psi}=\#C_{4,t}^{\rm aff}(\F_q)-q .
\]
The respective exponents of $1-x/\psi^5$ are $2$ and $1$. The quotient
in the first term includes boundary orbits. If $\rho:D_t\to Y_t$
is the finite morphism, then $R^j\rho_*\Q_\ell=0$ for $j>0$, and
the stalk of $(\rho_*\Q_\ell)^H$ consists of constant functions on
the geometric orbit, even when its stabilizer is nontrivial. This
identifies the invariant sheaf with $\Q_\ell$ by the unit map.

The affine counts in that formula gain one point at infinity on
passing to the complete normalization. Each finite branch point still contributes one rational
point by total ramification. For the finite quotient the sheaf identity
above, exactness of averaging over $\Q_\ell$ and Leray give
\[
 H^m(Y_{t,\overline{\F}_q},\Q_\ell)
    \simeq H^m(D_{t,\overline{\F}_q},\Q_\ell)^H
\]
compatibly with Frobenius in every degree. All even cohomology of $D_t$ is invariant.
Consequently the left side is minus the geometric Frobenius trace on
$M_t$. The parentheses on the right are minus the traces on $H^1$.
Twisting $M_t$ by one divides the trace by $q$. Thus $M_t(1)$ and $H^1(J)$ have the same arithmetic
trace on the Galois group of the point, by Chebotarev density
\cite[Theorem~3.23]{Cheb} and continuity.

For the generic point both representations are lisse on
$\mathcal U=\{t:t(t^5-1)\ne0\}$ over $\Q(\mu_5)$. The covers
extend in smooth proper families by normalizing the projective
line along four disjoint branch sections. Locally at each such
section the equation in the normalization, after an \'etale
extension extracting a fifth root of a unit, is $x'=y'^5$ because
the branch exponent is prime to five. Away from the sections the
cover is \'etale. Smooth proper base change therefore applies.
Choose invariant lattices in the two representations. Modulo
$\ell^m$ their direct sum defines a finite quotient of the
arithmetic fundamental group of $\mathcal U$. Its connected
Galois cover has a connected specialization at a
$\Q(\mu_5)$-point by Hilbert irreducibility
\cite[Theorem~3.4.1]{SerH}. Explicitly, let $Q_m$ be the image of
the two representations on the chosen lattices modulo $\ell^m$.
The specialized Galois group acts on the fibre by translations
through a subgroup $H_m\subseteq Q_m$. Its orbits have size
$|H_m|$, so connectedness gives $|H_m|=|Q_m|$. Every element of
the finite image is thus attained by a specialized Galois element.
The specialization traces agree, and their reductions depend only
on that element of $Q_m$. This proves trace equality modulo $\ell^m$
on the entire fundamental group. The chosen point may depend on $m$.
Passing
over all $m$ gives equality of traces on the generic Galois
group and hence on $G_L$.

\emph{Converting traces into correspondences.}
Over $L$ the two modules are $H^1(A)$ and $H^1(J)$.
Both are semisimple by Faltings for finitely generated fields of
characteristic zero \cite[Theorem~2.3(a),(b)]{GP}, so equality of
traces gives an isomorphism. To see the multiplicity step, the
finite-dimensional algebra spanned by the group in the direct sum
acts faithfully and semisimply. After scalar extension to an
algebraic closure it is a product of matrix algebras. Its central
block idempotents test the dimension times the multiplicity of
each simple type. The two trace functions agree on those idempotents
by linearity. The isomorphism can be taken over $\Q_\ell$, since
the intertwining equations are linear over $\Q_\ell$ and a
determinant polynomial nonzero after extension is nonzero at
some point over the infinite field $\Q_\ell$.

By the homomorphism part of the same theorem this invertible
intertwiner is induced by an $\ell$-adic linear combination of
homomorphisms of abelian varieties. The determinant as a polynomial
in their coefficients does not vanish identically. Since rational
tuples are Zariski dense over $\Q_\ell$, a rational combination
is invertible on first cohomology. Clearing denominators yields
an isogeny. Indeed a positive-dimensional connected kernel would
supply a nonzero rational Tate module in the kernel of the dual
cohomological map, and the two dimensions are equal. Its inverse up
to isogeny and the retraction above give the claimed correspondences
at the generic point. The maps are defined by rational cycles, so
the resulting isomorphisms hold in Betti cohomology and for every
coefficient prime by comparison.

\emph{All smooth fibres.}
Normalize $\mathcal U$ in $L$. The normalization is a smooth curve
finite and surjective over $\mathcal U$. Pull back the original
threefold family and the two normalized curve families to this
base. Take closures in their relative products of the two
generic correspondences, after composing them to eliminate the
intermediate Jacobians. The ambient products are smooth. Their
cycle classes restrict to flat sections of the cohomology local
systems, and refined pullback gives algebraic fibre classes
\cite[\S\S6.2,20.3]{Ful}. On degree three we precompose the map
to the curve sum with $1-e_0$ and postcompose the reverse map
with the same projector. Denote the resulting maps of local systems
by $j,r$. On the geometric generic stalk the differences
\[
                 rj-(1-e_0),\qquad jr-\mathrm{id}
\]
vanish by construction. Each is a section of the corresponding
endomorphism local system, so vanishing at that stalk implies
vanishing everywhere on the connected normalization. Applying this
first over the arithmetic base and then using comparison yields
the Betti identities on every complex component. These are
equalities of cohomological actions, with no assertion of rational
equivalence of the composite cycles.
Ramification in the finite map of bases does not affect smoothness
of the pulled-back families. Above any algebraic parameter one
may choose a point over a finite extension. This proves
\ref{in:geom} without an assumption on the periods or the
arithmetic group of a mirror.
\label{idx:en21}\end{proof}

\section{Code and reproducibility}
The computational supplement is identified in \cite{ZenodoCode}. The separate archive contains the source programs, input data and runnable instructions.
Each argument above can be checked directly from the displayed identities.

The supplementary script \texttt{check\_vii.py} uses only the Python
standard library and tests the Picard--Fuchs equation and
\eqref{eq:R1}--\eqref{eq:R2} by rational arithmetic in
$\Q[q]/(q^{31})$. For example the first coefficients are
\[
 M_1=1+1010q+1861650q^2+O(q^3),\qquad
 Y=5+2875q+7090625q^2+O(q^3).
\]
The checks use the variable $q$, before substitution of the inverse
mirror map. They test normalizations. All identities used in the
proofs have been derived symbolically. The supplementary file
\texttt{check\_symbolic.py} (SymPy) checks the matrix identity
$\theta B=E^{\mathsf t}B+BE$, the determinant, the centralizer
calculation, the isotropy equation, the Riccati substitution, both
Jacobians and the conifold residue. Neither computation is a
certificate for arithmetic monodromy or the period hypothesis.

The script \texttt{periodcheck.py} also checks $X,U,P,Q$ through
degree $30$ by exact series. For an independent symbolic check
of the degrees in \eqref{eq:PQ}, the supplementary symbolic certificate uses exact polynomial arithmetic. Its variables $B,C$ stand for
$B_1,B_2$. Keeping $a$ indeterminate checks that specializing
the algebraic coordinate cannot change either leading coefficient.

The complete verification program is \texttt{period\_degrees.py} in the computational supplement \cite{ZenodoCode}.

The calculation verifies the two polynomial degrees. Irreducibility
of the cubic in \eqref{eq:Yresultant} additionally uses independence
of the normalized coordinates and the coprime field degrees proved
in Theorem~\ref{thm:Yonly}.

The two nonzero ranks in Proposition~\ref{prop:curves} admit an
independent finite check.
The complete verification program is \texttt{dwork\_character\_multiplicities.py} in the computational supplement \cite{ZenodoCode}.

This checks the character multiplicities. The geometric
specialization and the identification by isogeny are separate
arguments in the proof.

The supplement includes a further exact check of the invariant in
Proposition~\ref{prop:rigid}. The recurrence computes the normal
form of the scalar operator, with $b_j$ its constant coefficients
after conjugating each power of the derivative separately.
The complete verification program is \texttt{projective\_invariant.py} in the computational supplement \cite{ZenodoCode}.

\section*{Provenance statement}
A colleague commented on the Hodge tests and provided an independent symbolic check for the coupling.
We thank a colleague for discussions of the Yukawa minor and its
values. The colleague disclosed assistance from Claude. OpenAI
Codex assisted with calculations, mathematical review and manuscript
preparation. The author is responsible for the claims and the
identification of the conditional inputs.

\end{document}